\documentclass[10pt,a4paper]{article}
\usepackage[margin=24mm,top=24mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor}
\usepackage{fancyhdr,tikz,pict2e}
\usepackage[hypertexnames=false,bookmarksdepth=2]{hyperref}
\definecolor{ink}{HTML}{174862}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Approximating asymmetric tours and paths},pdfauthor={Klaus Jansen, Tobias Mömke and Corinna Wambsganz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\newtheorem{claim}{Claim}

\allowdisplaybreaks
\newcommand{\LL}{\mathcal L}
\newcommand{\KK}{\mathcal K}
\newcommand{\In}{\delta^-}
\newcommand{\Out}{\delta^+}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\EE}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\avg}[1]{\left\langle #1\right\rangle}
\newcommand{\PP}{\mathsf P}
\newcommand{\QQ}{\mathsf Q}
\newcommand{\SSv}{\mathsf S}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\cov}{\operatorname{cov}}

\title{\textcolor{ink}{\bfseries Approximating asymmetric tours and paths}}
\author{Klaus Jansen\textsuperscript{1}\qquad Tobias M\"omke\textsuperscript{2}\qquad Corinna Wambsganz\textsuperscript{1}\\[4pt]
\normalsize\textsuperscript{1}Universit\"at Kiel \qquad
\textsuperscript{2}Universit\"at Augsburg}
\date{\small 30 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We construct a tour of cost at most $5.664071$ times the circulation
relaxation for metric asymmetric travelling salesman. The basic
construction has factor six. It splits a fractional circulation into
two parts and rounds it in both directions. A compulsory passage
through each deleted walk prevents the rounding from isolating that
walk. The improvement comes from varying the scale of the circulation
and reusing a passage when a cut has little flow in one direction.
The last local inequality uses a finite certificate checked in exact
arithmetic.

With prescribed endpoints we obtain $8.995130$ times the path
relaxation and, separately, $5.664071+\varepsilon$ times the optimum
path cost. All algorithms are deterministic and polynomial for fixed
$\varepsilon>0$. The latter reduction has a doubly exponential
dependence on $1/\varepsilon$ in its exponent. For small errors the
width bound permits exhaustive enumeration on practical input sizes.
\end{abstract}
\section{Problem, result and proof plan}
An instance consists of a finite vertex set $V$ and rational costs
$c_{uv}\ge0$ for ordered pairs. We put $c_{uu}=0$ and assume
$c_{uv}\le c_{uz}+c_{zv}$ for all $u,v,z$. Going from $u$ to $v$
may cost much more than returning. We seek a directed cycle visiting
each vertex exactly once. Write $n=|V|$ and $\mathrm{OPT}$ for the
minimum cost. A one-vertex instance has cost zero. Below $n\ge2$.

Let $E$ be the set of ordered pairs of distinct vertices. For
$S\subseteq V$, write $\In S$ and $\Out S$ for the arcs that enter
and leave $S$. We write $x(F)=\sum_{a\in F}x_a$. The divergence at
a vertex is outflow minus inflow. A nonnegative vector of zero
divergence is a \emph{circulation}. A linear program (LP) relaxes the tour problem by allowing
fractional arc multiplicities. Our benchmark is
\begin{equation}\label{lp}
 P=\min\{c^\top x : x\ge0,\ \dv x=0,\
 x(\In S)\ge1\quad(\emptyset\ne S\subsetneq V)\}.
\end{equation}
Summing divergence over $S$ cancels all internal arcs, so
$x(\Out S)=x(\In S)$. A tour is feasible, hence $P\le\mathrm{OPT}$.
The relaxation allows many visits to one vertex.

\begin{theorem}[Asymmetric tours]\label{main}
There is a deterministic polynomial-time construction of a Hamiltonian
cycle of cost at most $5.664071 P$. If $P=0$ the cycle has cost zero.
More precisely, for every $n\ge2$ the cost is at most
\[
  \min\bigl\{\lfloor\log_2 n\rfloor,\ 5.664071-7.755/n\bigr\}P .
\]
This also bounds the approximation ratio relative to $\mathrm{OPT}$
by the smaller coefficient.
\end{theorem}

\paragraph{The prescribed path problem.}
Fix distinct $s,t\in V$. A Hamiltonian $s$--$t$ path begins at $s$,
ends at $t$ and visits every vertex exactly once. Write $\OPT_{s,t}$
for its minimum cost. The vector $\mathbf1_v$ is one at $v$ and
zero elsewhere.
Write $P_{s,t}$ for the optimum of
\begin{equation}\label{eq:pathlp}
 \min\left\{c^\top x:\ x\ge0,\quad
 \divg x=\mathbf1_s-\mathbf1_t,\quad
 x(\In U)\ge1\quad(\varnothing\ne U\subseteq V\setminus\{s,t\})\right\}.
\end{equation}
A path is feasible because it enters each nonempty set of internal
vertices. Thus $P_{s,t}\le\OPT_{s,t}$. Adding one artificial copy of
$t\to s$ restores balance. It will be removed before costs are
compared. In shortcutting a spanning walk keep the first occurrence
of $s$, the last occurrence of $t$ and one occurrence of every
other vertex in their order along the walk. The triangle inequality
pays for each shortcut.

\begin{theorem}[Path cost compared with an optimal path]\label{pathmain}
For every fixed rational $\varepsilon>0$ there is a deterministic
polynomial-time algorithm returning a Hamiltonian $s$--$t$ path
of cost at most $(5.664071+\varepsilon)\OPT_{s,t}$.

\end{theorem}
\begin{theorem}[Path cost compared with the LP]\label{pathlp}
A deterministic polynomial-time algorithm returns a Hamiltonian
$s$--$t$ path of cost at most $8.995130\,P_{s,t}$.
\end{theorem}

The two path comparisons answer different questions. One can return
the cheaper of their solutions without knowing the optimal ordering.
For tours, the logarithmic term is smaller up to $n=63$ and the
second term is smaller from $n=64$ on. Indeed, the second is already
above $3$ at $n=3$, above $4$ at $16$ and above $5$ at $32$.
At $n=2$ it exceeds one.

\paragraph{Related work.}
Frieze, Galbiati and Maffioli~\cite{FGM} paid for a succession of
cycle covers. Feige and Singh~\cite{FS} studied tours and paths,
and Asadpour et al.~\cite{AGM} achieved $O(\log n/\log\log n)$
by sampling a spanning tree and restoring balance. The difficulty
in that approach is to control the demands for balancing across
many cuts at the same time. Svensson~\cite{Sve} introduced a local
connectivity problem and used it for node-weighted graph instances.
Svensson, Tarnawski and V\'egh~\cite{STV} gave the first constant
approximation for general ATSP. Traub and Vygen obtained
$22+\varepsilon$~\cite{TV} and later $17+\varepsilon$~\cite{TVbook}.
Vygen~\cite{Vy} reported a guarantee below $15$. Hajiaghayi and
Yun~\cite{HY} report $6+\sqrt2+\sqrt{15+6\sqrt2}+\varepsilon$
for tours and paths. Charikar, Goemans and Karloff~\cite{CGK}
give examples with an LP gap approaching two.

Our starting point is the use of laminar cut prices and a split of
the circulation, as in the work on local connectivity. The expense
we seek to avoid is a separate payment for connecting the components
left by rounding. Instead we insert prescribed passages into the
network \emph{before} we round. The only task left after rounding
is to expand the passages and shortcut the resulting closed walk.
The connectivity proof must therefore work for every integral
circulation within the prescribed bounds, including one in which
the two ends chosen at a passage have different locations.

For paths we use the fragment method of Traub, Vygen and
Zenklusen~\cite{TVZ} and its asymmetric development by Li~\cite{Li}.
Appendix~\ref{path} derives the transfer and supplies an
initialization by repeated improvement. The separate LP analysis
starts from the two paths of K\"ohne, Traub and Vygen~\cite{KTV}
and uses the internal connections of the tour algorithm.

\paragraph{Where the constant comes from.}
At scale two we pay twice the LP value for the original arcs.
A walk through a region and two paths joining it to the circulation
cost at most three times the price it visits. Occasionally a cut
also needs a pair of extra paths. Reversing the construction exchanges
the roles of the two parts of the flow, so at most one direction
pays for this pair. Averaging costs at most one more copy of the
price. This gives $2+3+1=6$ in Proposition~\ref{six}.

Raising the scale makes the original arcs more expensive but
reduces the number of cuts requiring extra paths. The two sides
of a cut can also share some of the distance already paid for.
We spend less than $2.079071$ on the original arcs per unit LP
value and reduce the local allowance from $4$ to $3.585$ plus
$10^{-8}$ for truncating the scale distribution. These estimates
apply to the fractional network. Once we sum them, rounding by
minimum-cost circulation preserves the bound on the total cost. The numerical choices give one
feasible tradeoff. We make no optimality claim for them.

\paragraph{Why connectivity needs a proof.}
On four vertices two directed cycles $1,2,1$ and $3,4,3$ have
perfect balance and visit everyone. They give no way of travelling
from $1$ to $3$. Conversely, if all used arcs and all vertices form
one connected graph after directions are ignored, balance gives a
directed Euler tour. To see this, follow unused arcs until returning
to the start. At any vertex other than the start, an extra arrival
leaves an unused departure. Splice in further such circuits at
visited vertices until no unused arc remains. Keeping just the first
visit to each vertex and closing the cycle can only reduce the cost.

\paragraph{Organization.}
Sections~\ref{sec:setup}--\ref{sec:choose} give the construction
and its analysis. Lemma~\ref{account} bounds the fractional charge
of a proposed walk. The six-vertex example on
page~\pageref{sec:reservation-example} illustrates two choices
of distributions in its proof. Lemma~\ref{choice} selects a walk
with enough coverage to pay for that charge.
Appendices~\ref{sec:pivot}--\ref{dictionary} prove
Lemma~\ref{choice} and explain the numerical checks.
Appendix~\ref{seed} proves the finite-size statement.
The two path arguments start on pages~\pageref{path}
and~\pageref{sec:direct}. Reproduction instructions are on
page~\pageref{reproduce}.
\section{Prices, regions and walks}\label{sec:setup}

\begin{center}\small
\begin{tabular}{@{}lp{.69\linewidth}@{}}
\toprule
Tour notation & Meaning\\\midrule
$x,P$ & Fractional arc amounts and LP value.\\
$R,Y_R,w$ & A tight cut shore, its price and the arc toll.\\
$W,S_W,J$ & A region, its seed vertices and a contracted child.\\
$T,H_T,B_T$ & A deletion node, its chosen walk and the images it deletes.\\
$L,A(H)$ & Local directed diameter and price covered by a walk.\\
$\varphi,\gamma$ & Lower and upper portions of $x$.\\
$d_T,e_T$ & Lower amounts entering and leaving $T$.\\
$s,\tau,\mu_{\rm tour}$ & Scale, $1/s$ and the upper bound on the mean scale.\\
$B,K$ & Local allowance $3.585$ and $B-1$.\\
\bottomrule
\end{tabular}
\end{center}

A directed walk may repeat vertices. A path is simple if it does
not repeat a vertex. Throughout the proof a walk may have length
zero and still visit its unique vertex. The support of $x$ is the
graph of its positive arcs. A set is strongly connected if each of
its vertices can reach every other one inside the set. The maximal
such sets form a partition into strong components. Contracting those
components gives an acyclic directed graph, since a cycle would join
several of them into a single strong component.

A family of sets is \emph{laminar} if any two are disjoint or one
contains the other. This nesting is what makes recursion possible.

\paragraph{Cut prices.}
Take an optimal solution $x$ of~\eqref{lp} and write $G$ for its support.
We assume $|V|\ge2$. Every cut has capacity at least one in each direction,
so $G$ is strongly connected. The LP has a polynomial formulation
using a separate unit flow from a fixed root to each other vertex, each
bounded by $x$. This follows from max-flow min-cut and balance.
Decomposing $x$ into at most $|E|$ weighted simple cycles and truncating
each weight at one preserves feasibility and cannot increase the cost.
Thus we may assume that $x$ is rational of polynomial bit length and
$x_e\le |E|$.

We recall the price reduction. There is a laminar family $\LL$ of tight
sets $R$ with positive prices $Y_R$ summing to $P$. Here tight means
$x(\In R)=1$. Every $G[R]$ is strongly connected. On every closed
support walk, the original costs have the same sum as the tolls
\[
         w_e=\frac12\sum_{R\in\LL:e\in\In R\cup\Out R}Y_R .
\]
In particular $w^\top x=P$.

For completeness, fix a root $o$. By LP duality and complementary slackness
there are nonnegative prices on tight sets avoiding $o$, and potentials
$\psi$, satisfying on the support
\[
 c_{uv}=\psi_v-\psi_u+\sum_{R:uv\in\In R}Y_R .
\]
Complementing a set changes its entering indicator by a potential difference.
Multiplying by $x$ shows that the prices sum to $P$. Minimize
$\sum_R|R|Y_R$ over these equations and then maximize
$\sum_R|R|^2Y_R$. If two positive sets cross, their union and intersection
are tight by submodularity. No support arc joins their two differences in
either direction. Transferring the smaller price from the two sets to the
intersection and union preserves the equations and the first objective
and improves the second.

If a positive set $R$ has several strong components, each visit to $R$
on a closed walk enters any particular component $D$ at most once.
A closed walk inside $R$ cannot move between components. The number of
entries into $D$ is therefore at most the number into $R$. On $x$ these
counts are equal by the cut bounds. They are equal on every support cycle,
since a small positive multiple of that cycle can be subtracted and the
remainder decomposed into cycles. Two arc functions agreeing in sum on
every directed cycle differ by potentials, as one sees by appending the
same return to two paths from a root. Moving the price from $R$ to $D$
contradicts the first objective. Finally, counting half of each crossing
gives the same sum as counting entries on closed walks.

To form the price LPs explicitly, give the undirected edge
$\{u,v\}$ capacity $x_{uv}+x_{vu}$. Its contribution is counted
once when $u$ and $v$ are separated. A cut at $R$ has capacity
$x(\In R)+x(\Out R)=2x(\In R)$. In this undirected graph,
the shores avoiding $o$ of cuts of value two are precisely the tight
sets avoiding $o$. Every nontrivial cut has value at least two. There are at most $\binom{|V|}{2}$ cuts of value
two. Indeed, under successive random contractions with probabilities
proportional to capacity, the conditional probability of contracting an
edge of a particular surviving cut of value two at $j$ vertices is at most
$2/j$, by the degree bound. Its survival probability down to two vertices
is at least $1/\binom{|V|}{2}$. To list the sets deterministically, fix
their first vertex and decide subsequent memberships in order. Retain a
partial assignment precisely when contracting the two prescribed sides and
computing a separating minimum cut gives value two. Each retained prefix
has an extension, so the search is polynomial. If $P=0$, all support
cycles cost zero, and walks to and from a fixed vertex give the result by
shortcutting.

\paragraph{Tolls on open and closed walks.}
Suppose $\{a\}$ has price $2$ and $\{a,b\}$ has price $6$.
On a walk $a,b,c,a$ with $c$ outside both sets the contributions
from these prices are $1,3,4$, in order. The sum is $8$. The equality
with the original costs applies to a closed walk. An open part may
have different original cost and toll because potentials need not
cancel on that part.

\paragraph{Regions.}
A region $W$ is $V$ or a contracted priced set. It has a nonempty seed
$S_W$ of true vertices. At $V$ choose a single vertex. Contract the
maximal proper priced subsets of $W$ missing $S_W$, including singletons.
These are the children of $W$. Every other true vertex has its own image.
Keep the identities and true endpoints of all arcs between different
images. For a proper region contract its exterior to $o_W$. Project $x$
onto this quotient. Every quotient cut lifts to a cut of the same capacity.
An image other than the exterior is called real. The images of
the seed are designated. Write $N_W$ for all other real images.
For example, with $W=\{a,b,c,d\}$ and seed $\{a\}$, suppose the
only proper priced sets are $\{a,b\}$, $\{c,d\}$ and $\{c\}$.
Only $\{c,d\}$ is maximal among the sets missing the seed. The
quotient has real vertices $a,b,\{c,d\}$. An arc from $b$ to
$c$ is still distinguished from an arc from $b$ to $d$. When we
open the child we will need to know where each arc ends.

Order the whole quotient first, followed by the proper priced nonsingletons
inside $W$ meeting $S_W$, and also the real set $W$ if $W\ne V$, in
nonincreasing order of quotient size. Break ties consistently. The
\emph{rank} of a vertex is the last index of a set containing it. These
sets are laminar. Vertices of equal rank have the same memberships.
Every set in the order after the first is tight and contains a designated
vertex. The exterior has strictly smaller rank than each real vertex.
Call an arc local if its ends have equal rank.

An arc is increasing if its head has larger rank than its tail,
and decreasing if its head has smaller rank. For disjoint sets
$A,B$ let $x(A,B)$ denote the total amount from $A$ to $B$.
For any arc vector we also use $\dv \varphi(X)=\sum_{v\in X}\dv \varphi(v)$.
Our next task is to partition the flow so that each incoming
increasing portion can continue towards a designated vertex or
leave for a higher rank.

\begin{lemma}\label{initial}
There is a split $x=\varphi+\gamma$ on the quotient into nonnegative parts such that
$\varphi=x$ on increasing arcs, $\varphi=0$ on decreasing arcs, and $\dv \varphi\ge0$ on
$N_W$. On reversing all arcs, the reversal of $\gamma$ can serve as the first part.
\end{lemma}
\begin{proof}
For rank $i$, let $L_i$ be the set at index $i$ and $R_i$ the union
of the sets at indices at least $i$. For a subset $X$ of undesignated real
vertices of rank $i$ we have
\[
       x(V'\setminus R_i,X)\le x(X,R_i\setminus X),
\]
where $V'$ is the quotient. For $i=1$ the left side vanishes. Otherwise
$L_i\setminus X$ contains a designated vertex. Subtract the entering
capacity of $L_i$ from that of $L_i\setminus X$ to obtain
$x(X,L_i\setminus X)\ge x(V'\setminus L_i,X)$.
Since $L_i\subseteq R_i$, this proves the displayed inequality.
To see the flow problem explicitly, connect an artificial source to
each undesignated vertex of this rank with capacity equal to its
increasing inflow. Keep local arcs with their capacities. Designated
vertices can discharge all their arrivals to a sink. Other vertices
have sink capacity equal to their increasing outflow.
A cut whose source side includes precisely the undesignated vertices
$X$ besides the source has to carry the supplied amount at $X$
through local arcs to the rest of the rank or through increasing
exits. These have total capacity $x(X,R_i\setminus X)$. Giving the
designated vertices sink capacity larger than the total supply
handles all other cuts. Max-flow min-cut now routes all supplies.
Use the routed amounts on local arcs.
Unused increasing exits create nonnegative divergence. The last statement
follows from $\dv \gamma=-\dv \varphi$.
\end{proof}

We call $\varphi$ lower and $\gamma$ upper. In each region we use one split
and its complementary reversal. Reversing is only a way of specifying
the second network. We reverse its realized walks back before measuring
their original cost.

\paragraph{Two different recursions.}
The region hierarchy follows containment of priced sets. At a fixed
region we also form a \emph{deletion forest}, whose children are
components left after deleting a walk. A child region is a single
image in the current quotient. A child in the forest can contain
many such images. We write $\widehat T$ for the union of the original
vertex sets represented by the images in $T$. A true vertex means a
vertex of the original instance.

The roots are the strong components of the local graph induced by $N_W$.
At a node $T$ choose a nonempty walk $H_T$ in the subgraph induced by its
true preimage $\widehat T$. Delete the images $B_T$ visited by this walk.
Recurse on the strong components of the local graph on $T\setminus B_T$.
The preimage of every node is strongly connected, by expansion of the
contracted children. Its internal arcs pay only for members of
\[
 \KK_T=\{R\in\LL:R\subseteq J\text{ for some child }J
                       \text{ whose image lies in }T\}.
\]
Indeed they cross no retained set. A priced singleton meeting the seed
cannot lie in $T$. For a walk $H$ in this block put
\[
 A(H)=\sum_{R\in\KK_T:R\cap V(H)\ne\emptyset}Y_R .
\]
The walk may consist of a single vertex. Each deleted child $J$ receives
the seed $V(H_T)\cap J$. In the second orientation use the same walks
reversed. In particular the seeds and forests are fixed before the
scale is chosen.

Let $A_W$ sum the prices of proper subsets of $W$ meeting $S_W$. Each
deletion counts precisely $Y_J+A_J$ for each child $J$ it deletes.
Every proper priced subset missing $S_W$ is a child or lies in one.
Consequently
\begin{equation}\label{mass}
       \sum_{W,T} A(H_T)=P-A_V\le P .
\end{equation}

Write $\ell(i,j)$ for the shortest toll inside $\widehat T$ and $L$ for
its directed diameter. For every ordered pair there is also a simple
path meeting each local priced set in at most one interval of the path.
We call this the interval property. Contract the maximal proper priced
sets, find a simple path between the images and expand the visits
recursively at their true endpoints. If the endpoint images agree,
stay inside that image. A price of the whole block imposes no restriction.
Fix one such \emph{table path} for each pair. Its toll is at most its
coverage. Our ordinary choice of $H_T$ is a table path for a pair at
distance $L$, so $A(H_T)\ge L$ and $w(H_T)\le A(H_T)$.

\section{Joining the regions}\label{sec:gates}

We describe the network at a fixed scale $2\le s\le3$.
Amounts are given before multiplication by $s$. Put $\tau=1/s$.
Call a directed connection carrying part of an original arc a wire.
Each quotient arc carries its original identity, its two true endpoints
and its split into lower and upper copies. The two labels stay separate on the physical
arc in this quotient. Its exterior incidence in a proper region is an open port for that arc. The names lower and upper refer throughout to
$\varphi$ and $\gamma$ in this quotient. At a deletion node $T$ let
\[
          d_T=\varphi(\In T),\qquad e_T=\varphi(\Out T).
\]
These are full quotient cuts, including arcs to images already deleted.
Every image of $T$ is undesignated. Summing the lower divergences
over $T$ therefore gives $e_T-d_T\ge0$.

\paragraph{Gates.}
A gate has a single central arc, with its input wires meeting the tail
and its output wires leaving the head. A compulsory gate has amount $\tau$
and integral bounds $[1,1]$ after scaling. To place it on inputs, select
portions of entering arcs of total amount $\tau$ and cut them at their
true heads. Connect the outside halves to the entrance and the inside
halves to the exit. For a gate on outputs cut at the true tails and use
the inside halves first. Each half retains its former fractional amount.
The used locations after rounding need not coincide. With locations
$z,z'$ in the direction of travel and middle walk $H_T$ from $i$ to $j$,
the realization is
\begin{equation}\label{through}
             z\longrightarrow i\quad H_T\quad j\longrightarrow z'
\end{equation}
using shortest paths inside $\widehat T$ for the two arms. The charge
is additive on the incoming wire, the central arc and the outgoing wire.

\paragraph{Example of a gate.}
At $s=5/2$ one needs $\tau=2/5$ before scaling. Two portions of
sizes $1/10$ and $3/10$ suffice. After scaling their sizes are
$1/4$ and $3/4$. The central arc has integral flow one. The entrance
may use the first location while the departure uses the second.
For this reason we pay separately for the path to $i$ and the path
from $j$. Requiring the two chosen locations to coincide would change
the feasible integral circulations.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,baseline=(current bounding box.center)]
\tikzset{pt/.style={circle,fill=ink,inner sep=1.7pt},ar/.style={->,ink,thick}}
\node[anchor=east,font=\small] at (-.2,0){Network};
\node[pt,label=left:$z_1$] (a) at (.6,.54){};
\node[pt,label=left:$z_2$] (b) at (.6,-.54){};
\node[pt] (c) at (3,0){};
\node[pt] (d) at (6,0){};
\node[pt,label=right:$z_1$] (e) at (8.4,.54){};
\node[pt,label=right:$z_2$] (wireF) at (8.4,-.54){};
\draw[ar] (a)--(c);
\draw[->,dashed,gray] (b)--(c);
\draw[ar] (c)--node[above,font=\small]{one unit}(d);
\draw[->,dashed,gray] (d)--(e);
\draw[ar] (d)--(wireF);
\node[anchor=east,font=\small] at (-.2,-1.62){Walk};
\node[pt,label=left:$z_1$] (wireG) at (.6,-1.62){};
\node[pt,label=below:$i$] (h) at (3,-1.62){};
\node[pt,label=below:$j$] (k) at (6,-1.62){};
\node[pt,label=right:$z_2$] (l) at (8.4,-1.62){};
\draw[ar] (wireG)--node[above,font=\small]{$\ell(z_1,i)$}(h);
\draw[ar] (h)--node[above,font=\small]{$H_T$}(k);
\draw[ar] (k)--node[above,font=\small]{$\ell(j,z_2)$}(l);
\end{tikzpicture}
\caption{A gate may change location. Solid wires carry the chosen
integral unit. The dashed wires carry zero. The lower drawing gives
the actual walk and shows which arm is charged to each used wire.}
\end{figure}

\paragraph{Processing the forest.}
Start with the roots active and proceed down the forest.
\begin{enumerate}
\item If $e_T\ge\tau$, place the compulsory gate on $\tau$ lower
outputs. Call this case high. At deleted images drop the distinction
between the two labels.
Process the children in the deletion forest as active.
\item If $e_T<\tau$, call the active node low. Select all its lower
inputs. If $e_T>0$ and a lower output label $k$ has mass $q_k$,
reserve precisely $d_T q_k/e_T$ on that label. If $e_T=0$
then $d_T=0$ and nothing is reserved. Connect the outside halves of
the inputs to the outside halves of the outputs by an optional passage.
Return the inside halves of the outputs to the inside halves of the
inputs by a private passage. These passages have equal fractional
amounts, but their integral uses are independent. Omit both at $d_T=0$.

Place a compulsory gate at $T$ and at every proper forest descendant.
At $T$ use upper inputs or upper outputs. At descendants use entering
arcs, excluding both reserved inside ends from later selections. More
precisely, an eligible input at $D\subseteq T$ is an original internal
arc of $T$ entering $D$ or a surviving input of $T$ entering $D$.
The eligible amount is at least $1-d_T>1-\tau\ge\tau$.
At $T$ the upper inputs and upper outputs have masses at least
$1-d_T$ and $1-e_T$, respectively, both sufficient. Forget the two labels at the
images in this subtree and stop active processing on the branch.
\end{enumerate}

A reservation is ineligible even if another portion of the same original
arc remains eligible. Keep these portions separate until all selections on
that end are finished. An entering wire passes through successive gates
from the outside in, a leaving wire from the inside out. This is obtained
by always cutting the remaining inside half. The same eligible amount may
witness several nested cuts since each gate restores the inside amount.
For example, after $\tau$ units have entered a compulsory gate,
its fractional departures restore $\tau$ units. The next selection
is made from those departures and the bypassing portions. It
creates another passage in series and does not subtract a second
$\tau$ from the original capacity.

For ordinary low nodes, make each optional passage a separate gate of
bounds $[0,1]$, realized by a shortest path between the used locations.
Charge the central arc the diameter $L$, an upper bound valid
for every pair of locations, and both of its arms zero. This
gives a linear objective even if the distance is smaller.
We also use two variants.
\begin{itemize}
\item \emph{Fixed pairs.} Use the product coupling of the selected lower measures.
If $d_T>0$ and an input label $h$ has lower mass $p_h$, the
amount on the pair of labels $(h,k)$ is $p_h q_k/e_T$.
The row sums are $p_h$ and the column sums are $d_T q_k/e_T$.
Construct transitions on labels before summing costs at equal
locations. The private coupling for the moved walk in row
$\mathrm a$ will be specified separately.
For each positive pair $(u,t)$ of input head and output tail, provide
one outside transition $u\to t$ and one private transition $t\to u$,
each with that pair's amount and integral bounds $[0,1]$. Realize each
by its own shortest path. Several transitions can be used after rounding.
\item \emph{Moving the walk.} Keep one optional outside gate and use an
entering compulsory gate at $T$. If the outside gate is used, place
$H_T$ on it according to~\eqref{through}. Use a direct shortest path at
the compulsory gate of $T$. Otherwise keep $H_T$ at the compulsory gate.
For the ordinary private return we use separate fixed transitions
with the product amounts as in the first variant. The outside gate
is still a single gate. Each private transition uses a shortest path. Section~\ref{sec:cost}
specifies linear costs for this rule.
\end{itemize}

\paragraph{Rerouting the inside halves.}
There are two more versions for a low node. In both, keep the outside
transitions $u\to t$ fixed, pairing independently in proportion to mass.
Write $d=d_T$. The following operations describe fractional amounts
before scaling.
\begin{enumerate}
\item Choose $\tau$ upper inputs, with head distribution $Z$.
Use their outside halves as all the arrivals at the compulsory gate.
Its departures restore the $d$ inside lower input halves and
$\tau-d$ of the selected inside upper input halves, taking the latter
proportionally. Pair the $d$ inside lower output halves with the remaining
$d$ inside upper input halves by fixed private transitions $t\to Z$.
Use the product of their normalized distributions, multiplied by $d$.
Thus every half is restored at its own location.

For every proper deletion descendant choose compulsory gates on
\emph{outputs}, excluding the reserved lower output portions of $T$.
At least $1-d\ge\tau$ is eligible at each descendant.
\item Choose $\tau$ upper outputs with tail distribution $W'$.
All their outside halves leave the compulsory gate. Its arrivals
are the $d$ inside lower output halves and $\tau-d$ of the selected
inside upper output halves, taken proportionally.
Use fixed private transitions $W'\to u$ from the remaining $d$ inside
upper outputs to the inside lower inputs, again with product amounts.
Descendants use inputs, excluding the reserved lower inputs.
\end{enumerate}
In both cases the compulsory gate carries $H_T$. Each private transition
has scaled bounds $[0,1]$ and is charged its own shortest distance.
The asymmetry between inputs and outputs ensures that neither end
of such a transition can supply a compulsory witness at a proper
descendant. For example, in the first version the only output end
of a private transition belongs to the excluded lower portion.
An upper input of $T$ is never an internal arc of $T$.

\paragraph{Moving the walk after rerouting.}
We may use one optional outside gate instead of the fixed outside
transitions in either rerouting. Place the walk at this gate when used,
and otherwise at the compulsory gate as above. In the first rerouting
we also allow a joint distribution on private transitions with given
marginals in place of the product. Code $\mathrm a$ in the proof
of Lemma~\ref{account} uses this freedom to choose the return
conditional on the output tail. This only splits wires further
and leaves all eligibility rules unchanged. The compulsory gate
has the same guaranteed boundary incidence whether or not its
walk moves.

\paragraph{The interfaces.}
At an uncontracted real vertex use ordinary conservation. At a child image
$J$ keep the remaining halves at their true locations. Continue each on
the exterior port of the network in $J$ for that very original arc.
An arc is physically present and charged just once, where its endpoints
first have different images in a common region. Its occurrences at smaller
regions continue its ends at zero cost. At an interface, use a separate
conservation vertex for each original arc. Lower and upper are local to
one quotient. At this interface the sum on a given original arc
is its $x$ amount before scaling. After rounding only conservation
of the integral total across the interface is required.
Thus one may subdivide the next end independently. Consequently flow can change its local label across the
interface but cannot change its true location there.
Singleton children need only ordinary conservation.

These rules give a feasible fractional circulation. Each gate balances
its two sides, and each true location receives and sends the prescribed
amounts. On ordinary wires take lower bound zero and upper bound the
ceiling of the scaled amount. Integral min-cost circulation gives an
integral solution of no greater linear cost than the scaled fractional
one. Costs may be negative since all bounds are finite. Each used gate
joins the same true endpoints as its two incident halves. Substitution
along closed walks therefore gives a balanced multiset of support arcs.

\section{Connectivity after rounding}\label{sec:conn}

\subsection{The boundary of a block}
Fix a region $W$ and for now treat its child regions as single
vertices. We call the part of a wire incident to one of its endpoints
an \emph{end}. At this level the following order is part of the network
construction.

\begin{enumerate}
\item Keep the physical arc between its original tail and head.
At its head, list the selections on that end in order from larger
to smaller deletion nodes. When a selection uses only part of the
wire, send the rest straight through that stage. At its tail, list
the stages in the opposite order in the direction of travel.
Thus walking \emph{outwards} from either endpoint encounters smaller
nodes first. The list is ordered because all nodes containing that
endpoint are nested. A stage may be empty.
\item On a fixed end the unselected part and the restored part of
a particular label can rejoin at the same true location if they
have the same eligibility for all subsequent selections. In
particular, separate the private reservations. A gate can receive
a unit from one end and restore it to another. Its two arms use
the actual locations of those two ends. No change of location
is possible between stages.
\item There are four types of ordinary boundary ends in a quotient,
lower or upper and entering or leaving. Across the interface to a
child region retain the original arc and its true endpoint, summing
the two labels on that arc only. The new labels are assigned on the
other side of this interface. The child boundary does not identify
two arcs that happen to have the same contracted image.
\end{enumerate}

For an active deletion node $T$ cut each crossing wire immediately
outside the stage for $T$, including the wires that pass straight
through that stage. Count a used half at this cut as a \emph{stub},
directed into or out of the block. The stub carries its label on
the exterior side of the stage. Its vertex in the block is the
image of the true endpoint on that side. The block contains all
images of $T$, its internal physical arcs and the realized connections
at $T$ and its deletion descendants. It excludes the paths used
to realize gates of strict ancestors, even if they visit $T$.
All the paths included stay in $\widehat T$.

\begin{claim}\label{balanceblock}
After projection to the quotient the block is balanced at each
image when stubs are counted. The same holds after removing any
complete outside passage at $T$ together with its incoming and
outgoing stub.
\end{claim}
\begin{proof}
Sum conservation over the network of each child image. Every
internal wire cancels, leaving the counts at the interfaces just
described. A connection from $z$ to $z'$ contributes a departure
at $z$ and an arrival at $z'$. The realized path contributes exactly
the same two terms since its intermediate arrivals and departures
cancel. This also covers a path of length zero. Between stages of
a wire, the two contributions at a common endpoint cancel with
equal multiplicity. On cutting the wire only the contribution of
the stub remains. Finally an outside passage, including both
stubs, has zero divergence at every image, so deleting it preserves
all these equalities.
\end{proof}

\subsection{The possible selections at a low node}
Call a component \emph{attached} if it contains a lower output
stub or an upper input stub. All connections in this section use
the underlying undirected graph. At a low node $T$ every used
lower input goes through a complete outside passage to a lower
output. This follows from conservation at the two ends of the
optional gate, or at the two ends of each fixed transition. It
requires no relation between uses of outside and private passages.

\begin{table}[htbp]\centering\small
\caption{At a low node $T$, the last column specifies the outward
end used to trace a compulsory gate at a proper descendant.
A reserved portion is excluded only on the indicated side.}
\label{cases}
\begin{tabular}{@{}p{.225\linewidth}p{.185\linewidth}p{.23\linewidth}p{.275\linewidth}@{}}
\toprule
Construction & Exterior end of compulsory gate at $T$ &
Private return at $T$ & Compulsory choice below $T$\\\midrule
Ordinary or fixed pairs & Upper input or upper output &
Lower output to lower input & Inputs excluding reserved lower inputs\\
Moving the walk, usual return & Upper input &
Lower output to lower input & Inputs excluding reserved lower inputs\\
First rerouting, with or without a move & Upper input &
Lower output to upper input & Outputs excluding reserved lower outputs\\
Second rerouting, with or without a move & Upper output &
Upper output to lower input & Inputs excluding reserved lower inputs\\
\bottomrule
\end{tabular}
\end{table}

The last column has at least $1-d_T\ge\tau$ units available.
Indeed at most $d_T$ of the relevant end of a descendant cut is
reserved. No internal arc of $T$ is reserved. In the first
rerouting the upper input at the other end of the private
transition cannot be an output of a subset of $T$. In the second,
the upper output cannot be an input of such a subset. This is the
reason for changing the side used below the first rerouting.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=.73cm,>=stealth,font=\small]
\tikzset{flow/.style={->,ink,thick},box/.style={draw=ink,rounded corners,fill=ink!6,minimum width=2.2cm,minimum height=.56cm}}
\node[box] (a) at (0,2){outside};
\node[box] (b) at (0,0){compulsory};
\node[box] (c) at (0,-2){private};
\draw[flow] (-5.6,2) node[above right]{lower input} --node[below]{$d$} (a);
\draw[flow] (a)--node[below]{$d$} (5.6,2) node[above left]{lower output};
\draw[flow] (-5.6,0) node[above right]{upper inputs}--node[below]{$\tau$} (b);
\draw[flow] (b.east)--(2,.65)--node[above]{$d$}(5.6,.65) node[below left]{lower inside};
\draw[flow] (b.east)--(2,-.68)--node[above]{$\tau-d$}(5.6,-.68) node[below left]{upper inside};
\draw[flow] (-5.6,-2) node[above right]{lower inside output}--node[below]{$d$}(c);
\draw[flow] (c)--node[below]{$d$}(5.6,-2) node[above left]{upper inside};
\end{tikzpicture}
\caption{First rerouting. The two rightmost upper portions together
restore the selected $\tau$ units. The amounts shown are fractional,
before scaling. Only the middle passage is compulsory.}
\label{lowpic}
\end{figure}

For example, let $s=2$, $e_T=2/5$ and $d_T=1/4$. Choose two upper
inputs of mass $1/4$ each in Figure~\ref{lowpic}. The compulsory
gate restores $1/4$ of lower inputs and $1/8$ at each upper input.
The private transitions supply the other $1/8$ at each of these
locations. After scaling, the outside and private totals are both
$1/2$. Integrality need not round them in the same direction.
The proof below still works when either total rounds to zero.

\subsection{Two invariants and the lifting argument}
\begin{lemma}\label{connect}
In every region each image connects internally to a designated
image. After expansion every true vertex connects to a seed of
its region. In particular the realized multiset is connected on
$V$ when the root has one seed.
\end{lemma}
\begin{proof}
For each active node we prove the following properties in its block.
\begin{description}
\item[(L)] Every used lower input connects to a lower output.
\item[(A)] Every vertex and every used end lies in an attached component.
\end{description}
Both conclusions are about undirected connectivity.
They hold simultaneously for all the vertices in a component.
In particular, when a lower input reaches a child, (L) allows us
to continue from a lower output in that same component. We never
claim that the two units form a prescribed pair in an Euler tour.

The induction is over active deletion nodes. An entire stopped
subtree is treated at its first low node.

\paragraph{Low node.}
The outside passages prove (L). Remove them together with their
stubs. By Claim~\ref{balanceblock} any remaining component with a
stub has an entering stub. This stub is upper since all lower inputs
were removed. Such a component is attached. We show that every
component without a stub acquires an attachment upon restoration.

Let $C$ be such a component. It is strongly connected. Indeed it
is weakly connected and balanced without stubs, so its acyclic graph
of strong components has no arc leaving any source. This includes
an isolated vertex. If $C$ meets $B_T$, the walk $H_T$ joins
all of $B_T$. When kept at the compulsory gate it touches the
guaranteed boundary end in Table~\ref{cases}, contrary to the
absence of stubs. When moved it joins $C$ to the lower output
of its outside passage upon restoration. Even if the walk moves,
the compulsory connection itself still touches its boundary end.

Suppose then that $C$ misses $B_T$. Choose a deletion node $D$
of smallest depth with $C\cap B_D\ne\varnothing$. Such a node
exists because the deletion sets partition $T$. We claim $C\subseteq D$.
All arcs of $C$ project to local support arcs or to trivial
steps at an image. Its directed paths avoid the shallower deleted
images. Starting at $T$ and following the ancestors of $D$, the
strongly connected set $C$ must stay in the unique remaining
strong component containing its chosen image of $B_D$.
This proves the claim. The compulsory gate at $D$ realizes $H_D$,
so its two used ends lie in $C$, including when $H_D$ is a
one-vertex walk.

Follow the outward end of this gate towards the physical arc,
backwards for an input and forwards for an output. The order of
stages gives the following exhaustive alternatives.
\begin{enumerate}
\item A used gate on that end intervenes. Before the physical arc
only a strict ancestor of $D$ can intervene, since the traversal
is outwards on a single end. A private transition is excluded by
Table~\ref{cases}, and the outside passage uses only the exterior
halves at $T$. A compulsory gate strictly below $T$ contains a
shallower deleted image. The compulsory gate at $T$ has a stub,
also when its walk moves. Both conclusions contradict the choice
of $C$.
\item The trace reaches the cut of $T$ without using another gate.
It then gives a stub in $C$.
\item The trace reaches a physical arc internal to $T$. This arc
crosses $D$. Its other endpoint is already incident to the arc
in the projected graph, before any stage on that other end can
change location. Thus $C$ contains an image outside $D$.
\end{enumerate}
These alternatives exclude $C$ disjoint from $B_T$. Restoring
the passages therefore proves (A) as well.

\paragraph{High node.}
Here the lower output of the compulsory gate attaches all of
$B_T$ to a lower output of $T$. Contract the strong components
of the local graph on $T\setminus B_T$ for the purpose of ordering
them only. Each is an active child and their directed graph is
acyclic. A lower input of $T$ reaches $B_T$ or a lower input of
a child. At that child use (L) to reach a lower output. Follow
its wire forward. It reaches $B_T$, the gate of $T$, a lower
output of $T$, or a later child through a lower input. The first
three alternatives give the required connection. In the case
of a wire that feeds the inside of the gate of $T$, traverse the
realization of that gate. It reaches $B_T$ and the actual exterior
lower output, even when the locations differ. In the fourth,
the strictly increasing topological index forces termination.
Labels are preserved between these child boundaries since no
stage there changes the label. This proves (L).

For (A), start in a child and use its (A). A lower output starts
the forward argument. From an upper input follow its wire
backwards. One reaches $B_T$, an upper input of $T$, or the upper
output of an earlier child. In that child apply (A) to this end.
It either permits another backward step or switches to the
forward argument. There can be at most one switch. A boundary
end of $T$ itself is incident to $B_T$, its own gate, or a child
end, so the same reasoning covers the boundary.

\paragraph{Roots and regions.}
At a root apply (A). A forward lower step cannot decrease rank
and a backward upper step cannot decrease rank, by
Lemma~\ref{initial}. At equal rank they advance or retreat,
respectively, in the acyclic graph on the roots of that rank.
A precise termination order uses a topological index $j$
of the roots of each rank. In the backward phase the pair
$(\text{rank},-j)$ increases lexicographically, and in the forward
phase $(\text{rank},j)$ does. A backward sequence can switch to a
forward sequence only once, since after the switch the next child
is entered through a lower input and (L) applies again.
Thus the trace is finite. It cannot reach the exterior, whose
rank is strictly smaller, so it reaches a designated image
using only internal connections.

Finally expand child regions from the bottom up. By induction
every vertex of a child $J$ connects internally to a member of
$S_J$. The parent walk that deleted the image of $J$ visits every
member of $S_J$ by its definition. This walk is realized even
when moved and stays in the parent. It therefore connects all
the vertices represented by $J$ within the parent. Each projected
connection now lifts, since every interface has retained the
actual endpoint. At the root all vertices reach the same seed.
\end{proof}

\begin{proposition}[Scale two]\label{six}
The construction with ordinary diameter walks gives a deterministic
polynomial-time tour of cost at most $6P$ without a numerical certificate.
\end{proposition}
\begin{proof}
Use the initial split and its complementary reversal and take $s=2$.
The two lower exit masses at any node sum to
$e_T+x(\In T)-d_T\ge1$. Consequently at most one orientation
uses optional passages at that node. In each orientation the
compulsory walk and both arms cost at most
$w(H_T)+2L\le3A(H_T)$. Two optional passages have total
fractional charge at most $2sd_TL\le2L$ when present. Averaging
the two networks therefore costs at most $4A(H_T)$ at this node.
By~\eqref{mass} the sum of these bounds is at most $4P$. The
original arcs cost $2P$. Round the cheaper network, apply
Lemma~\ref{connect} and shortcut. The size argument in
Section~\ref{sec:choose} applies already to this simpler construction.
\end{proof}
\section{A split for the whole deletion subtree}\label{sec:split}

Call $T$ \emph{potentially low} if the lower exit amount in one orientation
is below $1/2$. The two exit amounts sum to $e_T+x(\In T)-d_T\ge1$.
Thus at most one orientation qualifies. A \emph{first} such node has
no potentially low proper ancestor in its deletion forest. We start
this definition afresh in each region.

The reason for adjusting the split is that the two orientations
use the same walks. A single cut can be low in at most one direction,
but two successive cuts could in principle be low in opposite
directions. The following lemma removes this possibility throughout
one subtree while keeping the original flow at its boundary.

\begin{lemma}\label{residual}
At a first potentially low node $T$ work in the qualifying orientation,
and write $d=d_T$, $e=e_T$. By changing only $\varphi$ on arcs internal to
$T$, preserving every divergence and $0\le \varphi\le x$, one can achieve
\begin{equation}\label{res}
             (x-\varphi)(\In D)\ge1-e\qquad(\emptyset\ne D\subseteq T).
\end{equation}
The change can be computed in polynomial time.
\end{lemma}
\begin{proof}
Identify the exterior of $T$ to one vertex $o$. Maximize the minimum
entering capacity of a nonempty subset of $T$ for $\gamma=x-\varphi$, with all
boundary values and divergences of $\varphi$ fixed. The bound $b$ on this
minimum is equivalent to a separate $o$--$v$ flow of value $b$ under
capacities $\gamma$ for each $v\in T$. This is a polynomial-size LP. The
capacities $\gamma$ need not be balanced.

Suppose the optimum $b$ is less than $1-e$. Take a relative-interior
optimum and an inclusion-minimal nonempty tight set $D$ for $\gamma$.
Every other tight set meeting $D$ contains it, by submodularity of
entering capacity and minimality. The support of $\gamma[D]$ is strongly
connected, since otherwise a source strong component would be a proper
nonempty subset with entering capacity at most $b$.

Split $o$ into a source for the incoming boundary wires and a sink for
the outgoing wires. The source supplies $d$ and the nonnegative
divergences in $T$ supply $e-d$. Decompose $\varphi$ into paths of total
weight $e$ ending at the sink and internal cycles. Since
\[
              \varphi(\In D)=x(\In D)-b\ge1-b>e ,
\]
an internal cycle enters $D$ or some path enters $D$ twice. Subtract
a small positive amount of that cycle, or replace a small amount of
the excursion out of $D$ and back by a path with the same endpoints
in the support of $\gamma[D]$. The excursion is internal to $T$. All bounds
and divergences are preserved. The entering capacity of $D$ in $\gamma$
strictly increases. The only possible decreases occur on arcs inside
$D$, so no other tight cut decreases. A sufficiently small change
preserves the finitely many slack inequalities. This contradicts
tightness at a relative-interior optimum, where every tight inequality
is tight on the entire optimal face. Any feasible solution for
$b=1-e$ now suffices.
\end{proof}

Apply Lemma~\ref{residual} as the forest is constructed, including at a
first node with $d=0$ or $L=0$. All changed arcs are local. In the
opposite orientation use the reversal of the new $\gamma$. No ancestor
cut changes and different first nodes are disjoint. The lower exit
amount in the opposite orientation is now at least $1-e>1/2$ at
\emph{every} descendant, regardless of which images are deleted at $T$.
At a contracted child the total on each original port is still $x$.
This last equality is why the argument is independent of the depth of
the region recursion.

\section{A distribution of scales}\label{scales}
One common scale must serve the entire network. An active node uses optional passages precisely when
$se<1$ and $d>0$. For $e>0$ the threshold is $1/e$. If $e=0$
then $d=0$ and we skip the optional passages. The event probability controls the savings on its
compulsory arms, whereas the amount on a private return is
proportional to $s$. We choose a distribution for which the
truncated first moment is linear between consecutive breakpoints.
The analysis uses that distribution only to prove the existence of
a cheap scale. The algorithm tests finitely many endpoints.

Use the constants $B=3.585$, $K=B-1$, $\eta=B-3$ and $\epsilon_0=10^{-8}$.
There are $m=279$ rows $(\lambda_i,\alpha_i,\beta_i,E_i,R_i)$
in the certificate. Start at $t_1=2$ and let $t_{i+1}=t_iR_i$.
Set $\lambda_0=0$. Place mass $\lambda_i-\lambda_{i-1}$ at $t_i$
and density $\lambda_i/s$ between $t_i$ and $t_{i+1}$.
Let $Q_i=\sum_{j\le i}\lambda_j\log R_j$ and $Q_0=0$.
The verifier checks
\begin{gather}
0<\lambda_1\le\cdots\le\lambda_m<1,\quad R_i>1,\quad t_{m+1}\le2.7,
\quad 1\le \lambda_m+Q_m\le1+\epsilon_0, \notag\\
\lambda_i\le\alpha_i\le\beta_i\le1,\quad
\alpha_i\le\lambda_i+Q_{i-1},\quad
\beta_i\ge\min(1,\lambda_i+Q_i),\quad \beta_m=1,\quad
1/t_i\le E_i\le1/2. \label{ranges}
\end{gather}
Keep just the first unit of mass in increasing order of $s$.
Choose each orientation with probability $1/2$ independently of $s$.

For $t_i<r\le t_{i+1}$, the untrimmed first moment strictly
below $r$ is $\lambda_i r$. Indeed the first atom contributes
$2\lambda_1$, each interval has constant moment density $\lambda_i$,
and the next jump adds $t_{i+1}(\lambda_{i+1}-\lambda_i)$.
Thus the mean scale is at most $\mu_{\rm tour}=\lambda_m t_{m+1}$.

At each node other than a first
potentially low node, take the ordinary walk. Its compulsory gate
costs at most $w(H_T)+2L\le3A(H_T)$. Before the first such node
there are no optional charges. At a strict descendant the opposite
orientation is high by~\eqref{res}. In the qualifying orientation
processing stops at the first node when $s=2$. At any other scale
the optional charge, if present, is at most $2sd_D L\le 2L$ with
$L$ now the descendant diameter. The expected total at the descendant
is therefore at most
\begin{equation}\label{ordinary}
                (4-\lambda_1)A(H_D)\le B A(H_D).
\end{equation}
A first node with $d=0$ has no optional charge, and if $L=0$ a
one-vertex walk and all its connections have toll zero. These cases
also use the ordinary bound.

It is useful to distinguish the two conclusions of Lemma~\ref{residual}.
The cut bound applies to all later components of this deletion forest.
For a region inside a contracted image we need only the other conclusion,
the equality of the total amounts on the original ports. The new region
chooses its own split by Lemma~\ref{initial}. In particular we never
subtract the demands of several ancestor regions from one cut.

\section{The cost at the first potentially low node}\label{sec:cost}

Fix such a node $T$ with $0<d\le e<1/2$ and $L>0$. Use the qualifying
orientation for all notation in this section. Both runs reach this node
as active at \emph{every} scale, since each ancestor has at least half
a unit of lower exits in both directions. Normalize all local prices
and tolls by $L$, so the diameter is now one.

For a true vertex $v$ let
\[
 I(v)=\max_z\ell(z,v),\quad O(v)=\max_z\ell(v,z),\qquad
 a_v=1-I(v),\quad b_v=1-O(v).
\]
Write $r_v(z)=I(v)-\ell(z,v)$ and $s_v(z)=O(v)-\ell(v,z)$.
The letters $u,t$ denote independent random locations, respectively
the true head of an original lower input and the true tail of an original
lower output, sampled proportionally to their masses. Define
\[
 f_v=\EE r_v(u),\qquad k_v=\EE r_v(t),\qquad
 g_v=\EE s_v(t),\qquad l_v=\EE s_v(u).
\]
These subscripted quantities are arm savings. Use the following five maxima. A selection
of mass $m$ may use a fraction of a port. Its average is divided by $m$.
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
Symbol & Eligible ports & Mass & Quantity averaged\\
\midrule
$F_v$ & all inputs & $1$ & $r_v$\\
$J_v$ & all outputs & $1$ & $s_v$\\
$\PP_v$ & upper inputs & $1/2$ & $r_v$\\
$\QQ_v$ & upper outputs & $1/2$ & $s_v$\\
$\SSv_v$ & upper inputs & $1/2$ & $s_v$\\
\bottomrule
\end{tabular}
\end{center}
All maxima can be found by sorting. Each upper side has mass at least
$1/2$. For a unit attaining $F_v$ at least half is upper. Its upper
average cannot exceed $\PP_v$, and the total lower contribution is at
most $df_v$. Thus
\begin{equation}\label{cap}
              F_v\le\PP_v+d f_v,\qquad J_v\le\QQ_v+e g_v .
\end{equation}
Set
\[
 \Delta=2-\EE\ell(u,t)-\EE\ell(t,u),\quad
 \pi=\Pr(se<1),\quad \rho=\EE[se\,\one_{\{se<1\}}].
\]
For $r=1/e$ take the row with $t_i<r\le t_{i+1}$, using row $m$
also for $r>t_{m+1}$. Omit the row index and put
\[
  \nu=\EE[sd\one_{\{se<1\}}],\qquad
  \nu_0=d\lambda\min(r,t_{m+1}).
\]
The strict inequality in the event assigns a threshold atom to the
high case. From~\eqref{ranges} and the moment computation,
\begin{equation}\label{law}
 \alpha\le\pi\le\beta,\quad e\le E,\quad
 \nu_0-\epsilon_0\le \nu\le \nu_0\le\lambda.
\end{equation}
The removed mass contributes at most $\epsilon_0$ since $sd\le1$
on this event. If $\nu_0\le\eta+\epsilon_0$, take the ordinary
diameter walk. Its compulsory cost is at most three times its coverage.
The optional cost averaged over both orientations is at most $\nu$,
and its coverage is at least one. This proves the desired
$B+\epsilon_0$ bound here. Henceforth $\nu\ge\eta$.

Consider any normalized half unit $z$ of upper inputs
and a normalized half unit $w'$ of upper outputs. The prime distinguishes
the port from the toll function $w$. Put
\[
 c_v=\EE r_v(z),\quad d_v'=\EE s_v(z),\quad
 o_v=\EE r_v(w'),\quad r_v'=\EE s_v(w').
\]
Thus $c_v\le\PP_v$, $d_v'\le\SSv_v$, $r_v'\le\QQ_v$.
An average over a random subscript uses fresh draws for
the arguments of each arm. A farthest neighbour of a vertex
will instead be chosen conditional on that vertex. Define
\[
 D_1=a_t+f_t,\quad D_2=a_u+k_u,\quad \Delta=D_1+D_2.
\]
These are the two directed savings $1-\EE\ell(u,t)$ and
$1-\EE\ell(t,u)$ and their sum. Write $p_*=\nu_0$ and $h_*=3+p_*-B+\epsilon_0$. We distinguish
$p_*$ from the local visit probabilities used later. Define
\begin{align}
 U_{ij}&=a_i+b_j+\tfrac12\bigl(R_{ij}+(1-\beta)(k_i+g_j)+D_{ij}\bigr),
 \label{uij}\\
 R_{ij}&=\max\{\PP_i,\SSv_j,c_i+d_j'\}.\notag
\end{align}
For any fixed $z,w'$, $D_{ij}$ is the largest of the entries
$p_*X+\alpha Y+Z$ in Table~\ref{tab:savings}. Here $Z$ is zero
except for rows $\mathrm h,\mathrm b$, where it equals
$(\alpha-\lambda)d_j'$ and $(\alpha-\lambda)o_i$, respectively.
The distribution also satisfies $\alpha\ge\lambda$ in every row.
In the table put
\[
  N=f_i+g_j,\qquad V_z=b_t+d_t',\qquad V_w=a_u+o_u .
\]
For the first rerouting let $V_*=b_t+\SSv_t$, where we
average over $t$ after taking the maximum. We have
$V_z\le V_*\le1$. Thus $1-V_z$ is the expected distance from $t$ to $z$ and
$1-V_w$ that from $w'$ to $u$. In particular $0\le V_z,V_w\le1$.

\begin{table}[htbp]\centering
\caption{Savings on low scales before averaging the two orientations.
The code is the second letter in a pair of certificate choices.}
\label{tab:savings}
\begin{tabular}{@{}cll@{}}
\toprule
Code & $X$ & $Y$\\\midrule
$\mathrm{P,Q,v,w}$ & $\Delta$ &
$\PP_i,\QQ_j,c_i+d_j',o_i+r_j'$ respectively\\
$\mathrm r$ & $D_1+l_j+b_t$ & $\PP_i$\\
$\mathrm s$ & $D_1+k_i+a_u$ & $\QQ_j$\\
$\mathrm h$ & $D_1+l_j+V_z$ & $c_i$\\
$\mathrm b$ & $D_1+k_i+V_w$ & $r_j'$\\\midrule
$\mathrm m$ & $N+D_2$ & $0$\\
$\mathrm a$ & $N+V_*$ & $0$\\
$\mathrm c$ & $N+V_w$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

Maximize the whole right side of~\eqref{uij} over the two normalized
half units. This makes the minimizing pair below independent of
the fixed distributions used in the certificate. For each combination
of entries the objective is linear in both distributions, so sorting
computes the maximum. All quantities in this calculation are rational.

\subsection{The fractional gate charge before rounding}\label{sec:gatecharge}

Fix a proposed walk $H$ from $i$ to $j$ in $\widehat T$.
For a scale $s$ and an orientation $\sigma$, let
$\mathcal C_T(s,\sigma;H)$ be the sum of the linear charges of
the gates and transitions at $T$, including their arms, evaluated
on the \emph{scaled fractional circulation before rounding}.
In the opposite orientation we use the reversal of $H$.
We count the physical arcs and the gates of other nodes separately.

\begin{lemma}[Fractional charge before rounding]\label{account}
Let $T$ be a first potentially low node with $0<d\le e<1/2$,
positive diameter normalized to one, and
$\nu_0>\eta+\epsilon_0$. For each proposed walk $H$ from $i$ to $j$
one can choose the gates and transitions so that
\[
  \EE_{s,\sigma}\bigl[\mathcal C_T(s,\sigma;H)\bigr]
       \le w(H)+2+p_*+\epsilon_0-U_{ij}.
\]
The expectation uses the scale distribution of Section~\ref{scales}
and the two equally likely orientations.
\end{lemma}

The order of the operations matters. We first sum the fractional
charges over all nodes. The minimum-cost circulation argument then
bounds the \emph{total} integral charge. Individual nodes may pay
more after rounding. For example, several fixed transitions at one
node can carry a unit each even when their fractional total was less
than one.

\begin{proof}
Put $G=I(i)+O(j)=2-a_i-b_j$. We start with the allowance $w(H)+G$.
For an ordinary compulsory gate the two fractional location
distributions agree. An arm starting at $v$ saves $r_i(v)$ and an
arm ending at $v'$ saves $s_j(v')$. The charges are linear on the
two wires separately. Thus we can add the mean savings even when
the two locations chosen later by rounding differ.

\paragraph{Step 1. Reserve the lower outputs on individual labels.}
In the qualifying orientation at a low scale we have
$0<d\le e<\tau=1/s$. Let $p_h$ be the lower input amount at label
$h$, with true head $u_h$, and $q_k$ the lower output amount at
label $k$, with true tail $t_k$. Thus $\sum_h p_h=d$ and
$\sum_k q_k=e$. Write $\zeta_h=p_h/d$ and $\kappa_k=q_k/e$.
The random locations $u,t$ in Table~\ref{tab:savings} have these
laws on labels, followed by the map to true locations.

All amounts in this step are given before scaling. Reserve all
lower inputs and exactly $d\kappa_k$ of output $k$. For fixed
outside transitions use
\[
   M_{hk}=d\zeta_h\kappa_k=\frac{p_hq_k}{e},\qquad
   \sum_k M_{hk}=p_h,\qquad
   \sum_h M_{hk}=d\kappa_k\le q_k .
\]
The unused amount $(1-d/e)q_k$ stays on its label. An ordinary
fixed private return uses $M_{hk}$ in the reverse direction.
Every transition has scaled amount at most $sd\le1$.
For any function $c$ of the tail location,
\[
   \sum_k d\kappa_k c(t_k)=d\,\EE c(t).
\]
In particular, the reservation keeps the full lower output law.
Using the product in $M$ gives the two distinct costs
\[
  \sum_{h,k}M_{hk}\ell(u_h,t_k)=d(1-D_1),\qquad
  \sum_{h,k}M_{hk}\ell(t_k,u_h)=d(1-D_2).
\]
A single outside gate needs only the two marginals because its
two arm charges are separate. If several labels share a location,
a choice made at that location can be distributed among those
labels in proportion to their available masses. Labels of zero
capacity receive zero.

\paragraph{Step 2. Account for the high gates.}
Fix the normalized halves $z,w'$ for the moment.
The opposite orientation is high at every scale. Its lower exits
are the original upper inputs. An upper input half unit scaled by
$2\tau$ gives the required amount $\tau$. Reversal interchanges
the two arms. We may choose a half attaining $\PP_i$ or $\SSv_j$,
or choose $z$ and receive both $c_i$ and $d'_j$. The saving is
therefore at least $R_{ij}$.

At a high scale in the qualifying orientation, $e\ge\tau$.
Selecting $\tau q_k/e$ on each lower output gives the saving
$k_i+g_j$. Since this case has probability $1-\pi\ge1-\beta$,
its contribution to the mean saving in this orientation is at
least $(1-\beta)(k_i+g_j)$.

\paragraph{Step 3. Price a single low scale.}
Write $\theta=sd$. The scaled compulsory amount is one and
the two optional totals are each $\theta$. Let $S$ denote a
guaranteed deduction from the compulsory arm allowance.
Write the outside and private charges as at most
$\theta(1-D_{\rm out})$ and $\theta(1-D_{\rm priv})$.
For a moved walk the outside charge includes a change to the
central arc, explained below. The excess over $w(H)+G$ is at most
\[
              \theta(2-D_{\rm out}-D_{\rm priv})-S .
\]
The following table gives all eleven choices at this scale.
It separates the terms that will be averaged with different weights.
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
Code & Compulsory deduction $S$ & $D_{\rm out}$ & $D_{\rm priv}$\\
\midrule
$\mathrm P$ & $\PP_i$ & $D_1$ & $D_2$\\
$\mathrm Q$ & $\QQ_j$ & $D_1$ & $D_2$\\
$\mathrm v$ & $c_i+d'_j$ & $D_1$ & $D_2$\\
$\mathrm w$ & $o_i+r'_j$ & $D_1$ & $D_2$\\
\midrule
$\mathrm r$ & $\PP_i+\theta l_j$ & $D_1$ & $b_t$\\
$\mathrm s$ & $\QQ_j+\theta k_i$ & $D_1$ & $a_u$\\
$\mathrm h$ & $c_i+\theta l_j+(1-\theta)d'_j$ & $D_1$ & $V_z$\\
$\mathrm b$ & $r'_j+\theta k_i+(1-\theta)o_i$ & $D_1$ & $V_w$\\
\midrule
$\mathrm m$ & $0$ & $N$ & $D_2$\\
$\mathrm a$ & $0$ & $N$ & $V_*$\\
$\mathrm c$ & $0$ & $N$ & $V_w$\\
\bottomrule
\end{tabular}
\end{center}

\emph{Ordinary fixed pairs.}
The first four codes use the two costs from Step 1. At the
compulsory gate select a half unit attaining $\PP_i$ or $\QQ_j$,
or the prescribed half $z$ or $w'$. Scale the selected half by
$2\tau$ before multiplying the network by $s$. In the last two
cases the two arms together save $c_i+d'_j$ or $o_i+r'_j$.

\emph{First rerouting, codes $\mathrm r,\mathrm h$.}
Let $A_l$ be the amount on upper input label $l$ and let $Z_l$
be its probability under a chosen normalized upper input half.
Then $Z_l\le2A_l$, so the compulsory selection $\tau Z_l$ fits.
The gate receives these upper inputs. It restores all $p_h$
and $(\tau-d)Z_l$ on each selected upper label. Pair the reserved
inside lower outputs to the remaining upper inputs using
$d\kappa_k Z_l$. This restores $dZ_l$ at label $l$.

After scaling, the restored lower inputs have mass $\theta$ and
save $\theta l_j$ on the second arm. For $\mathrm r$ choose the
half attaining $\PP_i$ on the first arm. Every private transition
from $t$ has distance at most $O(t)$ and so saves at least $b_t$
on average per unit. For $\mathrm h$ use $z$. The first arm saves
$c_i$, the restored upper part saves $(1-\theta)d'_j$ on the
second arm, and the private saving per unit is
$1-\EE\ell(t,z)=b_t+d'_t=V_z$.

\emph{Second rerouting, codes $\mathrm s,\mathrm b$.}
Choose a normalized upper output half with probabilities $W_l$.
The compulsory gate receives $d\kappa_k$ from lower outputs and
$(\tau-d)W_l$ from upper outputs. It sends $\tau W_l$ to the
exterior. The private amounts $W_l p_h$ use the other $dW_l$
on each selected upper output and restore every lower input.
The first arm saves $\theta k_i$ from the lower outputs.
For $\mathrm s$ the second arm saves $\QQ_j$ and the private
distance to $u$ is at most $I(u)$. For $\mathrm b$ choose $w'$.
The second arm saves $r'_j$, the upper part of the first arm
saves $(1-\theta)o_i$, and the private saving per unit is
$1-\EE\ell(w',u)=a_u+o_u=V_w$.

\emph{Moving the walk, codes $\mathrm m,\mathrm a,\mathrm c$.}
Use one optional outside gate. Put $w(H)+G$ on the compulsory
central arc, zero on its two arms, $1-G$ on the outside central
arc and the actual arm costs on the outside wires. To see why
this is a valid linear charge, consider both integral outcomes.
If the outside gate is unused, the compulsory allowance pays for
$H$ and its arms. If it is used, place $H$ on the outside gate.
The central charges sum to $w(H)+1$. This pays for $H$ and a
direct shortest connection between the two compulsory locations,
which costs at most one by the diameter bound. The outside arms
are already paid for. This reasoning also applies when $1-G<0$.

Returning to the fractional comparison, the outside charge equals
\[
  \theta\bigl(1-G+I(i)-f_i+O(j)-g_j\bigr)=\theta(1-N).
\]
There is no compulsory arm deduction. Code $\mathrm m$ uses the
ordinary private return, giving $D_2$. Code $\mathrm c$ uses the
second rerouting with $w'$, giving $V_w$. The remaining code
requires a conditional choice.

\paragraph{Step 4. Construct the private return for code $\mathrm a$.}
For each lower output $k$ choose a normalized upper input half
$z^{(k)}$ attaining $\SSv_{t_k}$. This minimizes the mean distance
from $t_k$ to that half. Define the mixture and the private amounts
on the original labels by
\[
   \bar z_l=\sum_k\kappa_k z^{(k)}_l,\qquad
   M^{\rm priv}_{kl}=d\kappa_k z^{(k)}_l .
\]
Each $z^{(k)}_l$ is at most $2A_l$, so $\tau\bar z_l\le A_l$.
Use $\bar z$ for the compulsory selection in the first rerouting.
The following equalities check every reserved and restored label.
\begin{align*}
 \sum_l M^{\rm priv}_{kl}&=d\kappa_k,\\
 \sum_k M^{\rm priv}_{kl}&=d\bar z_l,\\
 (\tau-d)\bar z_l+\sum_k M^{\rm priv}_{kl}&=\tau\bar z_l .
\end{align*}
The first equality uses the proportional reservation at each
output. The last equality restores the compulsory selection on
each upper input. For an upper input with true head $v_l$ the
private distance is $\ell(t_k,v_l)$. The saving per unit is
\[
 \frac{1}{d}\sum_{k,l}M^{\rm priv}_{kl}
         \bigl(1-\ell(t_k,v_l)\bigr)
   =\sum_k\kappa_k\bigl(b_{t_k}+\SSv_{t_k}\bigr)=V_* .
\]
The maximization takes place separately at each tail before we
average. The example in Section~\ref{sec:reservation-example}
shows why a product with the same marginals can lose this saving.

The reverse orientation is a separate network. It may use the
upper input half attaining $R_{ij}$ in Step 2 even if that half
differs from $\bar z$. The two networks share the original flow,
the middle walk up to reversal and the seeds. Their gate selections
are made separately.

\paragraph{Step 5. Check the hypotheses of the connectivity proof.}
For each code the entire lower input passes through outside
transitions or through the single outside gate. Every used lower
input stub therefore connects to a lower output stub, giving
property (L) of Lemma~\ref{connect}.

For property (A), the side used at proper descendants is crucial.
For $\mathrm{P,Q,v,w,m,s,b,c}$ use inputs excluding reserved
lower inputs. For $\mathrm{r,h,a}$ use outputs excluding reserved
lower outputs. In either rerouting the opposite end of the private
transition is on the wrong side of the cut to be selected by a
descendant. For example, an upper input of $T$ cannot be an output
of a subset of $T$. In the ordinary return the same reasoning
applies to the lower output. Keep reserved portions separate from
eligible portions of the same original arc until the last selection
on that end.

No internal arc of $T$ is reserved. At any proper descendant cut
the total loss on the chosen side is therefore at most $d$, even
if it contains many of the affected labels. The remaining mass is
at least $1-d\ge1-\tau\ge\tau$. Each compulsory gate restores the
fractional amount for the next selection in series. Consequently
the outward trace in Lemma~\ref{connect} cannot enter a private
transition. The compulsory gate still has a boundary end when
$H$ moves. These are precisely the requirements of
Table~\ref{cases}. No equality of the integral counts on outside
and private transitions is used.

\paragraph{Step 6. Average the charges.}
Choose a single code for all low scales. Write the deduction in
Step 3 as $S=Y+\theta A_1+(1-\theta)A_2$.
Here $A_2=d'_j$ for $\mathrm h$, $A_2=o_i$ for $\mathrm b$, and
$A_2=0$ otherwise. Set
\[
      X=D_{\rm out}+D_{\rm priv}+A_1,\qquad
      Z=(\alpha-\lambda)A_2 .
\]
These are exactly the entries of Table~\ref{tab:savings}.
For example, $\mathrm h$ gives $X=D_1+V_z+l_j$, $Y=c_i$
and $Z=(\alpha-\lambda)d'_j$.

The low event has probability $\pi$ and
$\EE[\theta\one_{\{se<1\}}]=\nu$. Its contribution to the mean
excess in the qualifying orientation, with its probability
included, is at most
\begin{align*}
 \nu(2-X)-\pi Y-(\pi-\nu)A_2
   &\le \nu(2-X)-\pi Y-Z\\
   &\le 2p_*-(p_*X+\alpha Y+Z)+\epsilon_0 .
\end{align*}
For the first inequality use $\pi-\nu\ge\alpha-\lambda$.
For the second, $Y\ge0$ and $\pi\ge\alpha$. Also $0\le X\le3$.
Indeed $D_1,D_2$ and the private savings are at most one, the
extra arm term $A_1$ is at most one, and in the moved cases
$N\le2$ and $A_1=0$. Thus if $X>2$, replacing $\nu$ by $p_*$
introduces an error of at most $(p_*-\nu)(X-2)\le\epsilon_0$.
For $X\le2$ the replacement is an upper bound without error.

For fixed $z,w'$ take the code maximizing $p_*X+\alpha Y+Z$.
Its value is $D_{ij}$. Add the high-scale and opposite-orientation
deductions of Step 2 and average the two orientations. We obtain
\begin{align*}
 \EE_{s,\sigma}\bigl[\mathcal C_T(s,\sigma;H)\bigr]
 &\le w(H)+G+p_*+\frac{\epsilon_0}{2}\\
 &\quad-\frac12\bigl(R_{ij}+(1-\beta)(k_i+g_j)+D_{ij}\bigr).
\end{align*}
Now choose the two halves maximizing the whole expression
in~\eqref{uij}. Substitution of $G=2-a_i-b_j$ gives the asserted
bound, with error at most $\epsilon_0/2$.
\end{proof}

\paragraph{Boundary cases.}
If $d=0$, omit both optional passages, also when $e=0$.
The zero-diameter and small-moment cases use the ordinary argument
above. If $d=e>0$, all lower outputs are reserved on low scales.
At $se=1$ the algorithm uses the high rule. For the additional
left-limit test of Section~\ref{sec:choose}, the low construction
also works at equality. Even when $d=e=\tau$, the restored upper
portion of the rerouted compulsory gate simply has amount zero
and $1-d\ge\tau$ still holds.

\subsection{A six-vertex example of the two pairing choices}
\label{sec:reservation-example}

Two different decisions enter Lemma~\ref{account}. First we decide
how much to reserve at each output. Then we decide which private
transition uses each reserved portion. The following example isolates
the second decision. A small change to the same circulation then
isolates the first.

\paragraph{A feasible circulation and tight prices.}
Let $V=\{o,a,b,r,c,h\}$. Entry $(v,w)$ of the matrix is $100x_{vw}$.
\[
\begin{array}{c|rrrrrr}
 &o&a&b&r&c&h\\\hline
 o&0&16&16&16&0&52\\
 a&46&0&34&0&0&20\\
 b&46&34&0&0&0&20\\
 r&8&50&34&0&0&8\\
 c&0&0&0&0&0&100\\
 h&0&0&16&84&100&0
\end{array}
\]
Every row sum equals the corresponding column sum. By balance it
suffices to check nonempty cut shores missing $h$. If the shore
contains $c$, the arc $h\to c$ alone supplies one entering unit.
Otherwise the shore $S$ lies in $\{o,a,b,r\}$. Each of these four
vertices has total inflow one. Thus $x(\In S)$ equals $|S|$ minus
the mass of arcs internal to $S$. For $|S|=1,2,3,4$ the maximum
internal masses, read from the matrix, are $0,0.68,1.92,3$,
respectively. This proves every cut bound.

Give unit price to each of the five tight sets
\[
 V\setminus\{o\},\qquad \{c,h\},\qquad \{a\},\qquad
 \{b\},\qquad \{c\}.
\]
Define the cost of each ordered pair to be half the number of these
cuts it crosses. Each cut separately satisfies the triangle inequality.
A feasible circulation pays at least one per cut and the displayed
circulation pays exactly five, so it is optimal.

Use the designated vertices $r,h$, joined by the support walk
$r,h,r$, as in the larger-seed construction of Appendix~\ref{seed}.
Indeed Lemma~\ref{connect} connects each vertex to a seed, and the
walk joins the two seeds. The retained proper sets are $V\setminus\{o\}$ and $\{c,h\}$.
Take precisely the increasing arcs as lower. The undesignated
images have nonnegative lower divergence and the images of $a,b$
form a deletion root $T$. The upper entering amounts for
$\{a\},\{b\},T$ are $0.84,0.84,1.00$. These satisfy~\eqref{res}
since $e=0.40$. The internal distance between $a$ and $b$ is one
in either direction.

\paragraph{Why code $\mathrm a$ conditions on the tail.}
The lower inputs at $a,b$ have mass $0.16$ each. The two lower
outputs $a\to h,b\to h$ have mass $0.20$ each. Thus $d=0.32$
and the reservation takes $0.16$ on each output. The threshold
$1/e=2.5$ lies in scale row 213, giving
$p_*=0.32\cdot0.772733\cdot2.5=0.6181864>\eta+\epsilon_0$.

At $s=2$ we have $\tau=0.50$. Each location has exactly half a unit
of upper inputs. An optimal half for a private return from $a$
is concentrated at $a$, and the corresponding half for $b$ is
concentrated at $b$. At $b$ the half uses two different labels.
The following table shows the amounts \emph{before scaling}.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Upper input & Available & Selected & Restored by gate & Private return\\
& $A_l$ & $\tau\bar z_l$ & $(\tau-d)\bar z_l$ & $d\bar z_l$\\
\midrule
$r\to a$ & $0.50$ & $0.25$ & $0.0900$ & $0.1600$\\
$r\to b$ & $0.34$ & $0.17$ & $0.0612$ & $0.1088$\\
$h\to b$ & $0.16$ & $0.08$ & $0.0288$ & $0.0512$\\
\midrule
Total & $1.00$ & $0.50$ & $0.1800$ & $0.3200$\\
\bottomrule
\end{tabular}
\end{center}
The private return from $a$ supplies $0.16$ to $r\to a$.
The return from $b$ supplies $0.16\cdot0.68=0.1088$ to $r\to b$
and $0.16\cdot0.32=0.0512$ to $h\to b$. Each transition stays
at its own location and has cost zero. Thus $V_*=1$.
If instead we paired the two marginals independently, the two
locations would differ with probability $1/2$. The scaled
fractional private charge would increase from zero to
\[
                    sd/2=2\cdot0.32/2=0.32 .
\]
This comparison explains the conditional choice in Step 4.
It concerns the cost of an available code, independently of
whether that code maximizes the total saving.

\paragraph{Why the output reservation must preserve the law.}
Keep the same prices and change only four entries of the matrix.
Move $0.16$ from $o\to b$ to $o\to a$ and $0.16$ from $r\to a$
to $r\to b$. The largest internal mass of a two-vertex shore
in $\{o,a,b,r\}$ increases from $0.68$ to $0.78$, attained by
$\{o,a\}$. The other three maxima are unchanged. Thus all cut bounds
still hold. Balance and tightness of the five priced cuts are
preserved as well. Take the increasing arcs and $0.12$ of $a\to b$ as lower. The lower
divergences at $a,b$ are now $0,0.08$. The three upper entering
amounts are $0.68,0.88,1.00$, still at least $1-e$.

We still have $d=0.32$, $e=0.40$, but now every lower input
is at $a$. For ordinary fixed pairs the round trip costs zero
at tail $a$ and two at tail $b$. Under the full lower output law
the tails are equally likely, so $\Delta=1$. At $s=2$ the budget
for the two optional passages is $sd(2-\Delta)=0.64$.
Reserving $0.12$ at $a$ and $0.20$ at $b$ respects both capacities
but costs $2\cdot0.20\cdot2=0.80$. The proportional choice reserves
$0.16$ at each tail and costs $2\cdot0.16\cdot2=0.64$, as required.

\subsection{Choosing the middle walk}

\begin{lemma}[Choice of the walk]\label{choice}
At a first potentially low node with $d,L>0$ and
$\nu_0>\eta+\epsilon_0$, a polynomial list of walks contains a
walk $H$ with endpoints $i,j$ satisfying
\begin{equation}\label{target}
                  BA(H)-w(H)\ge 2+p_*+\epsilon_0-U_{ij}.
\end{equation}
\end{lemma}
The proof in Appendices~\ref{sec:pivot}--\ref{sec:cert} uses
three types of walks. The first is a table path between any two
vertices. The second joins two paths at a common vertex. The third
fixes one of those paths and minimizes an upper bound on the price
a second path shares with it. If the first two types fail, the arms and the
possible overlap satisfy simultaneous bounds. The third type
tightens the bounds on the overlap. We show that the resulting
inequalities cannot all hold, by summing them with nonnegative
rational multipliers. This last calculation is the part of the
tour proof that requires the numerical certificate.
\section{Choosing the scale and constructing the tour}\label{sec:choose}

\begin{center}
\begin{minipage}{.94\linewidth}
\hrule\smallskip
\textbf{Algorithm 1. Rounding a circulation on a directed metric}
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item Compute $x$, the cut prices and a root seed. If $P=0$,
return a shortcut of a spanning closed support walk.
\item In each region contract the maximal priced sets missing
its seed. Compute the split of Lemma~\ref{initial}.
\item Process deletion nodes from their roots. At a first
potentially low node apply Lemma~\ref{residual}. Use
Lemma~\ref{choice} when its hypotheses hold, and a diameter
walk otherwise. Delete its visited images, record the child
seeds and continue in the remaining strong components.
\item Repeat Steps 2 and 3 inside the child regions. Keep the
chosen walks and their reversals fixed.
\item For each orientation and each scale endpoint described
below, build the network of Section~\ref{sec:gates} with the
choices priced in Section~\ref{sec:cost}. Round by minimum-cost
circulation and expand all used connections.
\item Reverse the second orientation back. Shortcut Euler tours
and return the cheapest cycle found.
\end{enumerate}
\hrule
\end{minipage}
\end{center}
\begin{proof}[Proof of the uniform bound in Theorem~\ref{main}]
All row choices use rational comparisons with $1/e$.
At a first potentially low node of positive diameter and $d>0$,
use the ordinary diameter walk for the small $\nu_0$ case.
Otherwise test the list for~\eqref{target} and take the corresponding
maximizing entries in~\eqref{uij}. These tests too are rational.
Multiply normalized costs and coverages by the diameter.
The resulting walks determine the rest of each forest and all
child seeds before the common scale is chosen.

For a fixed scale and orientation, the fractional linear cost
equals the scaled physical toll $sP$ plus the sum of all gate
charges. Each charge is evaluated before rounding. We use a
common scale and orientation for the whole network, so the node
charges can be dependent. Linearity of expectation still allows us
to sum their bounds. By~\eqref{mass},~\eqref{ordinary} and
Lemmas~\ref{account} and~\ref{choice}, the mean fractional
linear cost is at most
\[
 \mu_{\rm tour} P+(B+\epsilon_0)\sum_{W,T}A(H_T)
 \le (\mu_{\rm tour}+B+\epsilon_0)P\le 5.664071 P .
\]
The last comparison uses the rational product $\mu_{\rm tour}=2\lambda_m\prod_i R_i$.

To choose deterministically, test $2$, $3$ and all thresholds
$1/e_T\in(2,3]$ from both orientations, skipping zero exit amounts.
At each threshold also test the low decisions immediately to its left
with all amounts evaluated at equality. These are feasible since
$d\le e=\tau\le1/2$ gives $1-d\ge\tau$ and $sd\le1$.
For simultaneous thresholds use the entire left or right pattern,
including which descendants are active. On each open interval we minimize an
affine upper bound on the fractional linear cost. For ordinary
nodes take the constant bound $w(H_T)+2L$ for the compulsory
charge, and at most $2sd_TL$ for the two optional passages
when present. No regularity of an arbitrary eligible selection
at such a node is needed. At a node using Lemma~\ref{account},
fix the selected row and its normalized measures throughout
the interval. The compulsory distributions are scaled
proportionally, the rerouted fractions are
$sd$ and $1-sd$, and all optional amounts are linear in $s$.
One of the endpoint values is at most the interval average even if the slope
is negative. Atoms use the specified decisions at equality.
Thus one tested network has total fractional linear cost at most
the mean bound. Its minimum-cost integral circulation has no greater
total linear cost. The realization of the gates respects that total
charge and Lemma~\ref{connect} gives connectivity. The balanced
connected multiset
has an Euler tour. Its original cost agrees with its toll. Shortcutting
to first visits cannot increase cost by the triangle inequality.

Finally, there are polynomially many regions by laminarity, and in
each forest every deletion removes an image. The flow LPs have
polynomial size. The relabellings use disjoint interiors in a quotient
and each new region starts from the original $x$. The lists, their
products, the auxiliary shortest paths, and all candidate tests have
polynomial size. For the network keep a separate stage on a wire for
each successive gate selection, splitting only the amount needed at
that stage. Portions with the same label, location and remaining
eligibility can rejoin. There is no need to enumerate joint histories
on the two ends of a wire. The fixed pair transitions use at most
the product of the two numbers of ports. All bounds and charges have
polynomial bit length. Since the original amounts are bounded by $|E|$,
the scaled integral capacities, the expanded multiset and the Euler
tour are polynomial in size as well.
\end{proof}

\paragraph{Consequences for the path problem.}
For a known path $Q$ and $D=\OPT_{s,t}$, the transfer in
Appendix~\ref{path} finds a new path of cost at most
$\alpha D+\delta(D+c(Q))$, with $\alpha=5.664071$.
Repeated application decreases the dependence on the initial
path geometrically. The number of fragments allowed in a state,
however, grows doubly exponentially with $1/\delta$.
The direct comparison to $P_{s,t}$ in Appendix~\ref{sec:direct}
uses a different construction. A second traversal inside each
strong component returns from an exit to an entry. We can make
that return visit a seed, and thereby pay for part of the
connection within the component. Choosing the entry and exit
portions jointly also accounts for the cost between components.

\medskip\appendix
\phantomsection\pdfbookmark[1]{Guide to the appendices}{appguide}
\noindent{\large\bfseries\color{ink}Guide to the appendices}\par\medskip
\begin{center}\small
\begin{tabular}{@{}clrl@{}}
\toprule
& Argument & Page & Conclusion\\\midrule
\ref{sec:pivot}--\ref{sec:intervals} & Paths through a vertex and common prices & \pageref{sec:pivot} & Inequalities for each price\\
\ref{sec:cert}--\ref{dictionary} & Rational proof and row definitions & \pageref{sec:cert} & Lemma~\ref{choice}\\
\ref{seed} & Larger seed and cycle covers & \pageref{seed} & Theorem~\ref{main}\\
\ref{path} & Reduction of paths to tours & \pageref{path} & Theorem~\ref{pathmain}\\
\ref{sec:direct}--\ref{sec:coupling} & Returns and boundary assignments & \pageref{sec:direct} & Theorem~\ref{pathlp}\\
\ref{sec:savings}--\ref{app:extra} & Local estimates for paths & \pageref{sec:savings} & Internal charge in Theorem~\ref{pathlp}\\
\ref{reproduce} & Reproduction & \pageref{reproduce} & Exact checks\\
\bottomrule
\end{tabular}
\end{center}
\section{Paths through a vertex}\label{sec:pivot}
We now prove Lemma~\ref{choice}. All distances and prices in
Appendices~\ref{sec:pivot}--\ref{dictionary} are normalized by
the local diameter, as in Section~\ref{sec:cost}.
All data in this test are rational. We include all table paths.
For the remainder of the local proof assume that every candidate fails.
Table paths have $A\ge w\ge\ell(i,j)$, so
\begin{equation}\label{arc}
                   U_{ij}\le h_*+K(1-\ell(i,j)).
\end{equation}
Let $(x_0,y_0)$ minimize $U_{ij}$ over all true pairs and set
$\xi=h_*-U_{x_0y_0}$. A diameter pair gives $0\le\xi\le h_*$.
Every candidate, including the additional ones below, satisfies
\begin{equation}\label{fail}
                         BA(H)-w(H)\le K+\xi.
\end{equation}
We will derive a contradiction even with these weak inequalities.

Fix any true vertex $v$ of $\widehat T$ and identify its exterior
to a single vertex $o$. Here the capacities are the original $x$ on
true arcs, with the input and output portions labelled at the cut.
The priced family is $\KK_T$. We need the following path lists.
\begin{lemma}\label{lists}
There are unit-weight lists of simple paths from $o$ to $v$ and from
$v$ to $o$ respecting the port capacities. After removing the ports,
each path has the interval property. For every priced set missing $v$,
the two weights of paths visiting it sum to at most one. The lists are
computable in polynomial time.
\end{lemma}
\begin{proof}
Omit a price of the whole real block if present. Contract the maximal
proper priced sets. Send a unit from $o$ to the image of $v$ under
the projected capacities. Every relevant cut has capacity at least one.
Subtract the flow from the projected circulation. The remainder sends
one unit back. Decompose both flows into simple paths and cycles and
discard cycles. Each priced image different from that of $v$ has
entering capacity one, so the two lists together visit it with weight
at most one. Expand each such occurrence by an interval path at its
true endpoints. The same visit bound holds for every descendant.

If the image containing $v$ was contracted, the lists saturate its
entering and leaving ports, each of total capacity one. Recurse inside
it, with its complement as the exterior, and match the pieces by
port label in each direction. This saturates the ports there as well.
Only the chain containing $v$ needs recursive flow computations.
Greedy matching splits a piece only when it exhausts a piece on the
other list, so the list sizes add at each step. Capacities can retain
a common denominator of polynomial bit length.
\end{proof}

Call the paths with ports removed prefixes and suffixes. Let $H^-$ be
a table path from a farthest predecessor to $v$ and $H^+$ one from $v$
to a farthest successor. Include as candidates every concatenation of
a prefix or $H^-$ with a suffix or $H^+$. We also use the extra paths
specified in the next section.

Call a priced set central if it contains $v$, and let $C$ be the sum of
the central prices. On each noncentral set $R$, let $p_R,q_R$ be its
prefix and suffix visit probabilities. On a central set put $p_R=q_R=1/2$.
For all sets let $i_R,j_R$ be the visit indicators of $H^+,H^-$,
respectively. Thus $p_R+q_R\le1$. Use $\avg{z}=\sum_R Y_R z_R$.
For this pivot suppress the subscript $v$ on the arm quantities.

\paragraph{Why the one-half convention matters.}
For a set containing $v$, a prefix that ends at $v$ crosses its cut
at most once. The toll is therefore at most half the price, even
though the prefix visits the set with probability one. Assigning
$1/2$ to each side gives the appropriate upper bounds on the two
tolls and puts the pair in the same triangle $p+q\le1$ as all other
sets. We handle the coverage of these central sets separately.

The following four expressions are nonpositive.
\begin{equation}\label{lengths}
 1-a-F-\avg{p},\qquad 1-b-J-\avg{q},\qquad
 1-b-\avg{i},\qquad 1-a-\avg{j}.
\end{equation}
For instance, the expected prefix toll is at least $1-a-F$ by port
feasibility and at most $\avg{p}$ by the interval property, since
each central price contributes at most half. The last two inequalities
use the endpoint distances of the table paths.

For $(r,s)=(p,q),(p,i),(j,q),(j,i)$ we also have
\begin{equation}\label{concats}
                \avg{K(r+s)-B rs}-K-\xi\le0.
\end{equation}
Use independent draws when both paths are random. For a noncentral
set, the probability of coverage is $r+s-rs$ and the expected toll
fraction is at most $r+s$. Each central set contributes at least $K$
per unit price to the actual score. Its four coefficients in the bracket
are $K-B/4,K-1/2,K-1/2,K-1$, respectively. Apply~\eqref{fail}.

\section{Intervals for the common prices}\label{sec:intervals}

A prefix of large toll must share much of its price with any long
suffix, since otherwise their concatenation would satisfy~\eqref{target}.
We use this observation also for prefixes outside the flow list.
Fix a suffix $H$, or take $H=H^+$. We measure the minimum price of
the sets of $H$ that a path must visit on its way to $v$.

\subsection{Savings on a selected portion of the list}\label{tails}
At $v$ sort all upper input portions by nonincreasing $r_v$, breaking
ties arbitrarily and allowing a portion to be split. Write $r$ for the
last value in the best half unit. Throughout this interval argument $r$ denotes this last saving.
Clearly $0\le r\le\PP_v$.
Define
\[
  H_v=f_v(1-r),\qquad C_v=\PP_v/2+E H_v .
\]
On outputs use the upper half unit attaining $\QQ_v$ in the same way.
Write $\bar r$ for its last $s_v$ value and set $G_v=g_v(1-\bar r)$.

\begin{lemma}\label{ranktail}
For inputs one has
\[
 F_v\le C_v+r/2\le\PP_v+E H_v .
\]
For $0<\gamma\le 1/2$, the total $r_v$ value of any $\gamma$ mass
of inputs is bounded by each of
\[
       F_v,\qquad C_v,\qquad C_v+(1-2\gamma)(C_v-F_v).
\]
The corresponding output bounds use $J_v,\QQ_v,G_v,\bar r$.
\end{lemma}
\begin{proof}
For any selection of mass $a$, subtract $r$ from every selected
value. All upper portions together have positive excess at most
$\PP_v/2-r/2$, because every value above $r$ is in the first
half unit. On a lower portion with value $z\in[0,1]$ one has
$(z-r)_+\le z(1-r)$. Thus the total on the selection is at most
\[
   ar+\PP_v/2-r/2+d f_v(1-r)
        \le C_v+(a-1/2)r.
\]
Set $a=1$ for the first assertion. In particular $r\ge2(F_v-C_v)$.
With $a=\gamma$ the coefficient of $r$ is nonpositive. Substituting
either zero or $2(F_v-C_v)$ gives the last two bounds. The bound
$F_v$ follows by extending the selection to a full unit. For outputs
the same argument uses $e$ in place of $d$, also at most $E$.
\end{proof}
This estimate uses the same ordering for two purposes. When the best
unit has a large total saving, the last upper value of
the best half unit cannot be too small. Concentrating the savings
on a smaller portion then becomes harder.

\subsection{The interval bound}
\begin{lemma}\label{interval}
With the additional candidates constructed in the proof, for $c\ge1$,
$\varphi_c(t)=\min\{1/2,ct\}$ and $\sigma\in\{i,q\}$, we have
\begin{equation}\label{int}
   \avg{(B\varphi_c(q)-1)\sigma}-K a-\xi-Kc D_0\le0,
          \qquad D_0\in\{F,C_v,C_v+(1-1/c)(C_v-F)\}.
\end{equation}
The reversed inequalities hold with $(a,F,\PP,f_v,p,i)$ and
$(b,J,\QQ,g_v,q,j)$ interchanged, using $\QQ_v/2+E G_v$
in place of $C_v$.
\end{lemma}
\begin{proof}
For a true vertex $z$ let $D_z=I(v)-\ell(z,v)$.
Consider a prefix $L_z$ from $z$ to $v$ with the interval property.
Write $J_z$ for the total noncentral price common to $L_z$ and $H$.
Each path has toll at most its coverage minus $C/2$. Consequently
\begin{align*}
 BA(L_z H)-w(L_z H)
 &\ge K(A(L_z)+A(H)-C)-B J_z\\
 &\ge K(\ell(z,v)+A(H)-C/2)-B J_z.
\end{align*}
If $L_zH$ belongs to our list of candidates,~\eqref{fail} implies
\begin{equation}\label{overlap}
 J_z\ge G_H-\frac K B D_z,\qquad
           G_H=\frac{K(A(H)-C/2-a)-\xi}{B}.
\end{equation}

Contract the maximal noncentral priced sets $M$ and delete the arcs
leaving any central set. By laminarity each central set is a union of
images. Every image can still reach $v$. Indeed a table path to $v$
cannot leave any central set it meets. The same holds for all the
prefixes in Lemma~\ref{lists}. Give an image $M$ the auxiliary weight
\[
           W_M=\sum_{R\subseteq M}Y_R\,\one_{\{H\text{ meets }R\}}
\]
including $R=M$, and all other images weight zero. Let $d(y)$ be the
minimum sum of image weights on a path from $y$ to the image of $v$,
including the weight of $y$. The target has distance zero.

For every true $z$, take a simple minimizing quotient path from its
image $[z]$. Expand at the true endpoints by interval paths, starting
at $z$. The resulting $L_z$ has the interval property also for the
central sets, since we disallowed exits. Add $L_zH$ to the candidates.
Its common noncentral price $J_z$ is at most $d([z])$ because each
visited image pays in full for all prices of $H$ in that image. Hence
\begin{equation}\label{dist}
                   d([z])\ge G_H-\frac K B D_z .
\end{equation}
In particular the image of a farthest predecessor of $v$ has distance
at least $G_H$. This is where we use the entire block. A farthest
predecessor need not occur as an input head.

Assign to each image $M$ of positive weight the interval
\[
                     (d(M)-W_M,d(M)].
\]
Every path starting at distance at least $r>0$ and ending at $v$
meets an image whose interval covers $r$. On the first step
$y\to y'$ dropping below $r$, we have $d(y)\le W_y+d(y')$ and so
$d(y)-W_y<r\le d(y)$. The distances need not be monotone on the path.

Write $n(r)$ for the number of intervals covering $r$. On
$0<r\le G_H$ we have $n(r)\ge1$ by the farthest predecessor.
If $n(r)\ge2$, the sum of $\varphi_c(q_M)$ over these images is
at most $n(r)/2\le n(r)-1$. Suppose $n(r)=1$, with sole image $M$.
For a random prefix let $Z$ be its initial head. Every prefix with
$D_Z\le(G_H-r)B/K$ visits $M$ by~\eqref{dist}. Since $p_M+q_M\le1$,
\begin{equation}\label{tail}
 \varphi_c(q_M)\le c\min\left\{\frac1{2c},
             \Pr\bigl(D_Z>(G_H-r)B/K\bigr)\right\}.
\end{equation}
This bounds the loss in subtracting one from $n(r)$ also at a height
with a unique covering interval.

For $\gamma=1/(2c)$, the integral of
$\min\{\gamma,\Pr(D_Z>t)\}$ over $t\ge0$ is the total, without
normalization, of the largest $\gamma$ mass of deficiencies $D_Z$.
This follows by sorting, splitting a tie if necessary, and integrating
the tail of the selected portion. Apply Lemma~\ref{ranktail} to this selection, since the prefix
list respects the input port amounts. All three choices of $D_0$
therefore bound the integral.

Integrate over the heights, bounding the sum above $G_H$ by $n(r)$,
and substitute $t=(G_H-r)B/K$ in~\eqref{tail}. For each $D_0$,
\[
           \sum_M W_M\varphi_c(q_M)
             \le\sum_M W_M-G_H+\frac K B c D_0.
\]
If $G_H\le0$ this inequality follows directly from $\varphi_c\le1$.
Now $q_R\le q_M$ whenever $R\subseteq M$ is noncentral, and
$\sum_M W_M=A(H)-C$. Substitution of $G_H$ gives
\[
 \sum_{R\text{ noncentral}}Y_R\,\one_{\{H\text{ meets }R\}}
               (B\varphi_c(q_R)-1)+\frac K2 C
                    \le K a+\xi+Kc D_0 .
\]
Take $H=H^+$ or average over the suffix list. On noncentral sets
the indicators become $i$ and $q$, respectively. For central sets
the virtual coefficients in~\eqref{int} are $B/2-1$ and
$(B/2-1)/2$, each at most $K/2$. This proves~\eqref{int}.

For the reversed inequalities reverse the two lists and interchange
the two sides, taking the original lower outputs as the distinguished
small portion on the new input side. This uses only their mass bound
$e\le1/2$. Add the reversals of the resulting candidate walks to the
original list. 
\end{proof}

All these candidates are polynomial in number. For each fixed partner
and pivot the auxiliary weights are independent of $c$. A single
shortest-path computation with these weights suffices for all true
starts, followed by expansion. All interval paths use actual support
arcs. Contracted images enter the estimate only through upper bounds
on common price.

\section{The rational certificate}\label{sec:cert}

The supplement supplies the multipliers in \texttt{tour/data.json}.
The programs \texttt{tour/check.py} and \texttt{tour/audit.cpp}
evaluate the inequalities in rational arithmetic. The multipliers are fixed constants,
independent of the graph. The algorithm itself only tests
the candidate walks against~\eqref{target}.

\paragraph{What a certificate proves.}
Suppose every candidate had failed. Then each derived inequality,
with its right side moved to the left, would have value at most
zero. A sum of these expressions with nonnegative multipliers must
also be at most zero. If the sum is positive for every allowed
assignment, failure is impossible. For instance, $t\le1/3$ and
$1-t\le1/2$ yield $0\ge(t-1/3)+(1/2-t)=1/6$.
Here the same argument takes two steps. The first removes the
contribution of each individual price. The second removes the
remaining variables, all bounded between zero and one.

\subsection{Eliminating the individual prices}

Take a nonnegative linear combination of~\eqref{lengths},
\eqref{concats} and~\eqref{int} in a single direction. For a particular
price, its coefficient depends only on
\[
        0\le q\le1,\quad 0\le p\le1-q,\quad i,j\in\{0,1\}.
\]
It is affine in $p$ for fixed $q,i,j$. At $p=0,1-q$ it is piecewise
quadratic in $q$, with breakpoints $1/(2c)$ from the interval inequalities.
To check that the coefficient is nonnegative, test each piece at its
endpoints and at its interior minimum, if any. In detail, rescale a
piece to $[0,1]$ and let its values at $0,1/2,1$ be $a',b',d'$.
Its polynomial is $a'+A_1 t+A_2 t^2$ with
\[
 A_2=2(a'+d'-2b'),\qquad A_1=d'-a'-A_2 .
\]
Besides $a',d'\ge0$, one needs $4A_2 a'\ge A_1^2$ when
$A_2>0$ and $-2A_2<A_1<0$. These checks apply on the whole triangle.

There are 49 combinations.
The keys
\texttt{U,V,I,J} refer to~\eqref{lengths} in order, and
\texttt{pq}, \texttt{pi}, \texttt{jq}, \texttt{ji} to~\eqref{concats} in order. For example, the key
\texttt{iP200} uses $\sigma=i$, $D_0=C_v$ and $c=500/200$
in~\eqref{int}. The alternative letters are \texttt{q} for $\sigma=q$
and \texttt{F} for $D_0=F$. The letter \texttt{T} selects the third bound from Lemma~\ref{ranktail}. After dropping all nonnegative price terms
divide by $10^9$. The resulting affine inequality is valid at any
pivot and also in reverse, swapping $a,b$ and $F,J$ and $\PP,\QQ$
and $H_v,G_v$.

\subsection{Combining endpoints}
For the comparison with the code we use $x,y$ as the short
names of $x_0,y_0$ throughout the certificate. Now fix $z$ to attain $\PP_y$
and $w'$ to attain $\QQ_x$. Thus $c_y=\PP_y$ and $r'_x=\QQ_x$.
These particular choices are available in the definition of $U$
for every ordered pair. For each of $x,y,u,t,z,w'$ also
use a farthest predecessor and a farthest successor, chosen
deterministically conditional on that vertex. We thus have eighteen
names, each with coordinates
\[
  (a,b,F,J,\PP,\QQ,\SSv,f,k,g,l,c,d',o,r')
\]
averaged at that name. All these coordinates and $\xi$ lie in $[0,1]$.
For $\xi$ use $0\le\xi\le h_*\le 3+1-B+\epsilon_0<1$.
Two further coordinates for each name, $H$ and $G$, are
introduced below. Thus each name has seventeen coordinates.
Each pivot inequality remains valid for averages. The last four
coordinates have keys \texttt{c,d,o,r} and $w'$ has name \texttt{w}.

For two independently drawn endpoints let $d_{ij}=1-\EE\ell(i,j)$.
Even two occurrences of the same name are sampled independently.
For each name $n$ we have
\begin{align*}
 d_{un}=a_n+f_n,\quad &d_{tn}=a_n+k_n,&
 d_{nt}=b_n+g_n,\quad &d_{nu}=b_n+l_n,\\
 d_{zn}=a_n+c_n,\quad &d_{nz}=b_n+d_n',&
 d_{nw'}=b_n+r_n',\quad &d_{w'n}=a_n+o_n .
\end{align*}
For example, condition on the realized vertex $v$ of $n$.
The fresh draw of $u$ gives
\[
 1-\EE_{u}\ell(u,v)=1-I(v)+\EE_u[I(v)-\ell(u,v)]=a_v+f_v.
\]
Averaging over $v$ gives the first identity. Replacing the first
draw by $t,z,w'$ gives the other three incoming identities.
Conditioning on the first endpoint and using $O(v)$ gives the
four outgoing identities. For $n=u$ this calculation explicitly
uses $\sum_{v,h}\Pr(u=v)\Pr(u=h)[1-\ell(h,v)]$, which need
not equal one. This is a choice of product measure for averaging
pointwise inequalities. No independence of wires in a rounded
circulation is asserted. Nor is the private coupling in
Lemma~\ref{account} used in these distance identities. Whenever both expressions for
a distance are available they agree. For example
$a_z+k_z=b_t+d_t'$. Both signs of the equalities among the four
names $u,t,z,w'$ are available as rows. This includes, for instance,
$a_z+c_z=b_z+d_z'$ from two independent copies of $z$.
The verifier includes the three upper bounds on $c_n,d_n',r_n'$.

\paragraph{Threshold cases.}
At each name include two more coordinates $H_v,G_v$, averaged after
taking the products in Section~\ref{tails}. The verifier uses
\[
 H_v\le f_v,\quad G_v\le g_v,\quad
 F_v\le\PP_v+E H_v,\qquad J_v\le\QQ_v+E G_v .
\]
The best unit also satisfies the lower bounds
\[
  F_v\ge\PP_v/2+0.27 f_v,\qquad J_v\ge\QQ_v/2+0.27 g_v.
\]
Indeed $\nu\ge\eta=0.585$ and $\nu\le d\mu_{\rm tour}$ with $\mu_{\rm tour}<2.1$,
so $e\ge d>0.27$. A best upper half unit fits with all
$d$ lower inputs, since $d<1/2$. Complete this selection to
one unit, using nonnegative savings. The output version uses $e$.
These inequalities are used only in the large $\nu$ case.
For the deterministic vertex $x$, split $\bar r$ at $0.24,0.29,0.33,0.37$.
At $y$, split $r$ at $0.16,0.21,0.25,0.29$. Use closed bands, assigning a
shared endpoint to either band. For a band $[l,h']$ at $y$, impose
\[
  l\le\PP_y,\qquad H_y\le(1-l)f_y,\qquad
  F_y\le\PP_y/2+h'/2+E(1-h')f_y .
\]
The last bound follows from Lemma~\ref{ranktail} since the coefficient
$1/2-E f_y$ of $r$ is nonnegative. At $x$ use $\QQ_x,G_x,g_x,J_x$
instead of $\PP_y,H_y,f_y,F_y$.

\paragraph{Retaining the same threshold in both estimates.}
For a threshold $r$ in a band $[l,h']$, the two bounds
$H_y\le (1-l)f_y$ and the displayed bound on $F_y$ separately
use opposite ends of the band. To retain information linking
them observe that
\[
 2F_y\le\PP_y+2E H_y+r,\qquad
 r+H_y=f_y+r(1-f_y)\le h'+(1-h')f_y .
\]
Addition after eliminating $r$ gives
\[
 2F_y+(1-2E)H_y\le\PP_y+h'+(1-h')f_y .
\]
This is the row called \texttt{joiny}. Apply the same argument
for \texttt{joinx} using $J_x,G_x,\QQ_x,g_x$.
The new inequality strengthens the upper bound on $F_y$
when $E<1/2$ and $H_y>(1-h')f_y$.
The twenty-five cases are numbered from
zero by adding the band index at $x$ to five times the band index
at $y$, taking indices $0,1,2,3,4$ in increasing order.

\paragraph{Using the same moment in all rows.}
The table has coefficients $p_*$, whereas a single certificate must
work throughout a scale interval. Write
\[
  \omega=B-3-\epsilon_0,\qquad h=\lambda-\omega,\qquad
  \delta=\lambda-p_*,\qquad \chi=1-\omega/\lambda.
\]
We have $0<\omega<p_*\le\lambda$ and $0\le\delta\le1$.
For a row of Table~\ref{tab:savings} and any one choice $R$ in
$R_{ij}$ put
\[
 C_{ij}(v)=a_i+b_j+
       \tfrac12\bigl(R+vX+\alpha Y+Z+(1-\beta)(k_i+g_j)\bigr).
\]
Here the entry, and hence $X$, may depend on the pair. Every
term is nonnegative. At $(x,y)$ we have
$C_{xy}(p_*)\le p_*-\omega-\xi$.
In particular, for every row at this pair,
\[
 X/2\le 1-\omega/p_*\le\chi .
\]
This gives a second consequence valid for all other pairs. The
quantities $D_1,D_2,V_*,V_w$ do not depend on $i,j$ once the
two normalized half units are fixed. Each is bounded by an $X$
at $(x,y)$, using $\Delta$ and rows $\mathrm a,\mathrm c$.
So each is at most $2\chi$. For any pair, we can write each $X$
as one such quantity plus at most two, by inspection of the table.
For example $D_1+l_j+V_z\le D_1+2$ since $V_z\le V_*\le1$.
Thus $X/2\le1+\chi$ in general.

Using $C_{ij}(\lambda)=C_{ij}(p_*)+\delta X/2$ and
$h_*=h-\delta$, we obtain
\begin{align}
 C_{xy}(\lambda)+(1-\chi)\delta &\le h-\xi,\label{goodrow}\\
 C_{ij}(\lambda)-\chi\delta &\le h+K d_{ij}.\label{otherrow}
\end{align}
The second inequality follows first for deterministic endpoints
from~\eqref{arc}, and then for random pairs using their actual
joint distribution. This use of one common $\delta$ is important.
The first row becomes stronger precisely when the second loses
accuracy. The verifier calls this variable \texttt{slack}.

For each of the eight ordered pairs displayed earlier, apply
\eqref{otherrow} for a fixed choice $R,X,Y$ before averaging.
For a farthest predecessor paired with its own vertex $n$ or a
vertex $n$ paired with its own farthest successor, use their actual
coupling, giving $d_{ij}=a_n$ or $b_n$. For $(x,y)$
use~\eqref{goodrow}. In the verifier the three terms $R$ are
labelled \texttt{P,S,Z} and the second letter denotes the table row.

Subtract the right sides. For each of the twenty-five cases in every scale row take the nonnegative
integer combination specified in the verifier. A tag starting with
\texttt{@} specifies a vertex name, direction bit and zero-based
pivot index. If the combined expression is $A_0+\sum_j A_j X_j$,
its minimum on the unit box equals
\[
             A_0+\sum_j\min(0,A_j).
\]
The verifier computes this rational number and checks strict positivity
for every row. In all twenty-five cases on each of the 279 intervals the minimum is strictly positive.
A failing graph would supply a point of the box satisfying
all the inequalities of its case. At that point the same sum would
be nonpositive. This contradiction proves Lemma~\ref{choice}.

For the scale checks, set $v=(R_i-1)/(R_i+1)$.
A lower bound on $\log R_i$ is $2\sum_{j=0}^5 v^{2j+1}/(2j+1)$.
Integrating the geometric series for $2/(1-v^2)$ gives the series
and bounds its omitted tail by $2v^{13}/(13(1-v^2))$.
The two rational bounds suffice for~\eqref{ranges}.

\section{From a failing graph to the verifier rows}\label{dictionary}
This appendix fixes the signs of the rows and the meaning of
each name. In the description below a row written as $L\le R$
represents the expression $L-R$. All rows have upper bound zero.

\begin{proposition}[Scope of the numerical proof]\label{scope}
For the supplied rational constants, the scale bounds
\eqref{ranges} and $\mu_{\rm tour}+B+4\epsilon_0<5.664071$ hold.
For each of the $279$ scale intervals and each of the $25$
band pairs the affine inequalities below have no simultaneous
solution in the unit box.
\end{proposition}
\begin{proof}
The programs first check the two bounds for each logarithm in
Appendix~\ref{sec:cert}. They verify nonnegativity of the
price coefficients for all 49 pivot combinations on the entire
triangle $p,q\ge0$, $p+q\le1$. After price elimination each
case has $18\cdot17+2=308$ available coordinates, including
$\xi$ and $\delta$. Unused coordinates have coefficient zero.
For each case, form the indicated integer sum of rows and minimize
it over this box as in Appendix~\ref{sec:cert}. The least of
the $6975$ rational minima has floor $2038315$ with the supplied
scaling of the multipliers. In particular every minimum is positive.
The two programs give identical rational values in every case.
Appendix~\ref{reproduce} specifies how to repeat the computations.
\end{proof}

The remaining implication is mathematical. A failing graph fixes
the first node, its qualifying orientation, the row selected by
$1/e$ and the thresholds at $x,y$. The corresponding intervals
contain these thresholds even in a tie. Its coordinates are
expectations of the quantities in Sections~\ref{sec:cost}
and~\ref{tails}. Each row below follows for this \emph{same}
choice of coordinates. Relaxing to the whole unit box may lose
relations, but every point supplied by a failing graph still
belongs to it.

\subsection{Single vertices and pivot rows}
In keys, \texttt{P,Q,S} mean $\PP,\QQ,\SSv$.
A name $n$ ranges over \texttt{x,y,u,t,z,w} and their versions
prefixed by \texttt{i} or \texttt{o}. The prefixes select a farthest
predecessor or successor, respectively. All coordinates at a
random name are expectations of the vertex quantities. In
particular $H$ and $G$ are averages of products, with the
threshold chosen at the realized vertex.

\begin{center}\small
\begin{tabular}{@{}p{.225\linewidth}p{.35\linewidth}p{.37\linewidth}@{}}
\toprule
Key followed by $n$ & Inequality at $n$ & Justification\\\midrule
\texttt{c,d,r} & $c\le\PP,\ d'\le\SSv,\ r'\le\QQ$ &
The selected half is feasible for each maximum in Section~\ref{sec:cost}.\\
\texttt{H,G} & $H\le f,\ G\le g$ &
The factors $1-r,1-\bar r$ lie in $[0,1]$ in Section~\ref{tails}.\\
\texttt{F,J} & $F\le\PP+EH,\ J\le\QQ+EG$ &
Lemma~\ref{ranktail} and $e\le E$.\\
\texttt{meanF,meanJ} & $\PP/2+0.27 f\le F$, $\QQ/2+0.27 g\le J$ &
Complete the half unit and all lower mass to a unit, using
$d,e>0.27$ in Appendix~\ref{sec:cert}.\\
\texttt{fixz,fixw} (no suffix) & $\PP_y\le c_y,\ \QQ_x\le r'_x$ &
Fix maximizers at the two deterministic endpoints.\\
\bottomrule
\end{tabular}
\end{center}

For the band $[l,h']$ use $(A,C,v,U)=(F,\PP,f,H)$ at $y$,
and $(J,\QQ,g,G)$ at $x$. Append \texttt{x} or \texttt{y}
to each key.
\begin{center}\small
\begin{tabular}{@{}llp{.41\linewidth}@{}}
\toprule
Key & Inequality & Justification\\\midrule
\texttt{branch} & $l\le C$ & The last value is at most the average.\\
\texttt{trim} & $U\le(1-l)v$ & Definition of $H,G$.\\
\texttt{top} & $A\le C/2+h'/2+E(1-h')v$ &
Lemma~\ref{ranktail}, using $1/2-Ev\ge0$.\\
\texttt{join} & $2A+(1-2E)U\le C+h'+(1-h')v$ &
Eliminate the common threshold in Appendix~\ref{sec:cert}.\\
\bottomrule
\end{tabular}
\end{center}

A key such as \texttt{@x 0 48} evaluates pivot combination 48
(zero based) at $x$ in the forward direction. Bit 1 reverses
the lists, as at the end of Lemma~\ref{interval}. Below we give
the constant or affine part and the coefficient of a single price.
The weighted sum of the latter is nonnegative, so discarding it
preserves the upper bound. The resulting row is divided by $10^9$.
\begin{center}\small
\begin{tabular}{@{}lllp{.19\linewidth}@{}}
\toprule
Key & Affine part & Price coefficient & Source\\\midrule
\texttt{U,V} & $1-a-F,\ 1-b-J$ & $-p,-q$ & \eqref{lengths}\\
\texttt{I,J} & $1-b,\ 1-a$ & $-i,-j$ & \eqref{lengths}\\
\texttt{pq,pi,jq,ji} & $-K-\xi$ & $K(r+s)-Brs$ for key $rs$ & \eqref{concats}\\
$\sigma$\,\texttt{F/P/T}\,$t$ & $-Ka-\xi-KcD_0$ &
$\sigma(B\min\{1/2,cq\}-1)$ & \eqref{int}\\
\bottomrule
\end{tabular}
\end{center}
In the last line $\sigma$ is \texttt{i} or \texttt{q}, $c=500/t$
and the three choices for $D_0$ are $F,C_v,C_v+(1-1/c)(C_v-F)$,
respectively. These are precisely the three bounds in
Lemma~\ref{ranktail} at $\gamma=1/(2c)$.

\subsection{Distance identities}
For $i,j$ drawn independently from $u,t,z,w'$ define
\[
  E(i,j)=
  \underbrace{a_j+\text{incoming saving from }i}_{1-\EE\ell(i,j)}
   -\underbrace{(b_i+\text{outgoing saving to }j)}_{1-\EE\ell(i,j)}.
\]
Use the incoming list $(f,k,c,o)$ and outgoing list $(l,g,d',r')$
in that order. The conditioning argument of
Appendix~\ref{sec:cert} proves $E(i,j)=0$. Both signs occur.
The table lists the expression for the first sign in each key,
and the other sign negates it. Here $v\in\{z,w'\}$, with $w'$
encoded as \texttt{w}, and $i,j\in\{u,t\}$ in the key patterns.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Key pattern & First sign & Example\\\midrule
\texttt{+}$ij$, \texttt{-}$ij$ & $E(i,j)$ &
\texttt{+uu} gives $a_u+f_u-b_u-l_u$\\
$vv$\texttt{1}, $vv$\texttt{-1} & $E(v,v)$ &
\texttt{zz1} gives $a_z+c_z-b_z-d'_z$\\
\texttt{zwp,zwn} & $E(w',z)$ & $a_z+o_z-b_{w'}-d'_{w'}$\\
\texttt{wzp,wzn} & $E(z,w')$ & $a_{w'}+c_{w'}-b_z-r'_z$\\
$v$\texttt{m}$j$\texttt{1} or \texttt{-1} & $E(j,v)$ &
\texttt{zmt1} gives $a_z+k_z-b_t-d'_t$\\
$v$\texttt{n}$j$\texttt{1} or \texttt{-1} & $-E(v,j)$ &
\texttt{wnu1} gives $b_{w'}+l_{w'}-a_u-o_u$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Ordered pairs}
Each key gives a family, its two endpoints and two letters.
The first letter \texttt{P,S,Z} selects $\PP_i,\SSv_j,c_i+d'_j$,
respectively. The second selects one of the eleven codes of
Table~\ref{tab:savings}. Insert those choices into
$C_{ij}(\lambda)$ in Appendix~\ref{sec:cert}. The code name
\texttt{slack} means $\delta=\lambda-p_*$. Use~\eqref{goodrow}
for \texttt{min x y}. All other rows use~\eqref{otherrow} with
the following right-hand distance saving.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Family & Ordered pair & $d_{ij}$ in \eqref{otherrow}\\\midrule
\texttt{in,out} & $(\texttt{i}n,n),(n,\texttt{o}n)$ &
$a_n,b_n$ by the conditional farthest choice\\
\texttt{f,k} & $(u,n),(t,n)$ & $a_n+f_n,\ a_n+k_n$\\
\texttt{g,l} & $(n,t),(n,u)$ & $b_n+g_n,\ b_n+l_n$\\
\texttt{P,S} & $(z,n),(n,z)$ & $a_n+c_n,\ b_n+d_n'$\\
\texttt{Q,O} & $(n,w'),(w',n)$ & $b_n+r_n',\ a_n+o_n$\\
\bottomrule
\end{tabular}
\end{center}
For \texttt{in,out} use the six base names only. For the other
eight families $n$ ranges over all eighteen names. For example,
\texttt{in ix x Pa} takes a farthest predecessor of $x$,
the opposite-direction saving $\PP_{\texttt{ix}}$, and row
$\mathrm a$ in the qualifying direction. The draw of the
predecessor is coupled with $x$. The bound on its two arms uses
fresh port averages at the realized predecessor. Thus coupling
the endpoints changes $d_{ij}$ but leaves each individual arm
average valid.
\section{A finite-size refinement}\label{seed}
The following refinement uses a larger seed. For a closed support
walk $Z$ let $S=V(Z)$ and let $A$ be the sum of prices meeting $S$.
Let $R$ be the maximum toll of a circulation bounded by $x$ supported
on arcs with both ends in $S$. This is a linear program.
\begin{proposition}
A tour can be constructed at cost at most
\begin{equation}\label{root}
 w(Z)+\mu_{\rm tour}(P-R)+(B+\epsilon_0)(P-A).
\end{equation}
In particular the uniform bound can be reduced to
$(5.664071-7.755/n)P$ for $n=|V|\ge14$.
\end{proposition}
\begin{proof}
Use all of $S$ as designated vertices at the root and append $Z$.
Build the splits with the original $x$. No arc internal to $S$
is selected for a gate, since every deletion node misses the seed.
Remove the maximizing circulation only from these physical wires,
before scaling. This preserves conservation at designated vertices,
where the two labels may mix freely. No child port is affected.
The connectivity proof joins every vertex to a seed and $Z$ connects
the seeds. The physical toll is now $P-R$ before scaling, which gives
\eqref{root} by the same averaging argument.

Here is a four-vertex choice that gives the claimed deduction.
Distribute each price equally among its vertices as follows.
\[
      p(v)=\sum_{R\ni v}Y_R/|R|,\qquad \sum_v p(v)=P .
\]
First suppose $n\ge14$. Let $\mathcal M=\{1,2,3,4\}$ denote four vertices
of largest shares, indexed in nonincreasing order, and write $p_i=p(i)$.
Start with one interval path for each of the twelve ordered pairs of distinct marked vertices. Call an ordered pair clean if
its chosen path avoids the other two vertices. Whenever a subpath
between two members of $\mathcal M$ contains no further member, we may
use that subpath to make its ordered pair clean. Subpaths inherit
the interval property. Perform each replacement only for a pair
that was not clean. At most twelve changes are needed. We use
only this procedure in what follows.

If some path visits all four, close it by a return interval path.
A met price pays at most twice its value in toll, less one copy
for each endpoint inside it. Thus the saving $BA-w(Z)$ is at least
\[
          (B-2)\sum_{i=1}^4 p_i+p_3+p_4 .
\]
Otherwise every nonclean pair $a\to b$ passes through exactly one
other marked vertex $c$. Both pairs $a\to c$ and $c\to b$ are clean.

Call a cyclically ordered triple admissible if none of its three
paths contains the opposite vertex of the triple. We claim that
there is an admissible triple either containing vertex $1$ as an
endpoint or visiting all four vertices on its paths.
There are eight cyclically ordered triples up to rotation. Each
nonclean pair excludes just one triple. The graph of clean pairs
is strongly connected and has directed diameter at most two,
since each missing pair has a two-step replacement. It has at
least five arcs. Indeed four would force a directed four-cycle,
of diameter three. Thus at most seven triples are excluded.

Suppose the admissible triple found this way fails both desired
properties. Write it as $a,b,c$ in cyclic order. Its three pairs
are clean. Suppose no admissible triple uses vertex $1$.
For each clean forward edge $a\to b$ of this triangle, the triple
$1,a,b$ must be excluded. Either $1\to a$ passes through $b$ or
$b\to1$ passes through $a$. In both cases $b\to a$ is clean.
The same reasoning around the triangle makes all six directed
pairs among $a,b,c$ clean. All six oriented triples containing
$1$ must then be excluded by pairs incident with $1$. There are
only six such pairs and at least one entering and one leaving
$1$ are clean. This is impossible.

Take the three paths of a triple with the desired property.
For a met price $R$, let $k$ count the three chosen endpoints in
$R$ and $l$ indicate whether the fourth vertex is both visited and
in $R$. We claim that the contribution to $BA-w(Z)$ is at least
\[
       \frac{(B-1)k+(B-3)l}{|R|}Y_R .
\]
Indeed the total toll on $R$ is at most $(3-k)Y_R$. For $k=0$
this suffices. For $k=1$ and $|R|=1$ admissibility improves the
toll to $Y_R$. For $k=1$ and $|R|\ge2$ use
$B-2=((B-1)+(B-3))/2$. For $k\ge2$ use $B-3+k\ge B-1$
and $k+l\le|R|$. Thus the saving is at least one of
\[
 (B-1)(p_1+p_3+p_4),\qquad
 (B-3)p_1+(B-1)(p_2+p_3+p_4).
\]
The first bound applies if the triple contains vertex $1$, and the
second suffices if all four vertices are visited.

For clarity, the following are the prefix sums of the coefficients
in our three lower bounds, with zeros appended after the fourth
position.
\[
\begin{array}{c|rrrr}
 &1&2&3&4\\\hline
 \text{two paths}&1.585&3.170&5.755&8.340\\
 \text{triple containing 1}&2.585&2.585&5.170&7.755\\
 \text{four visited}&0.585&3.170&5.755&8.340
\end{array}
\]
For $n\ge14$ every prefix of length $j$ has sum at least
$7.755j/n$. Multiply by $p_j-p_{j+1}$ and sum, taking $p_{n+1}=0$.
This proves in all three cases
\begin{equation}\label{threeseed}
                    BA-w(Z)\ge 7.755P/n .
\end{equation}
Substitution in~\eqref{root} proves the assertion in this range.

\end{proof}

\subsection*{The LP comparison for small instances}
To complete Theorem~\ref{main} we give the cycle cover argument
of Frieze, Galbiati and Maffioli~\cite{FGM} with the comparison to
$P$ made explicit. This also explains why the finite-size statement
holds even when $n<14$.

\begin{lemma}
For every subset $U$ of at least two vertices there is a directed
cycle cover of $U$, without loops, of cost at most $P$.
\end{lemma}
\begin{proof}
A cycle cover is a collection of disjoint directed cycles in which
each vertex occurs exactly once. Clear denominators in $x$ by a
common integer $k$. The resulting directed multigraph is balanced
and every nontrivial cut has at least $k$ outgoing copies. A split
replaces copies $uz,zv$ by $uv$, discarding the new arc when
$u=v$. It preserves balance and cannot increase cost. For a set
avoiding $z$, its outgoing cut drops by one exactly when it contains
both $u$ and $v$. By balance this also identifies the changes
to cuts containing $z$, by taking complements.

\smallskip\noindent\emph{Step 1. Reduce all degrees to $k$.}
Fix $z$ with outdegree greater than $k$ and a copy $uz$. A partner
$zv$ is forbidden only if a tight set avoiding $z$ contains both
$u$ and $v$, where tight now means having $k$ outgoing copies.
The union of two tight sets containing $u$ and avoiding $z$ is
tight by submodularity, since their intersection is nonempty
and their union is proper. If every partner were forbidden, their
tight union would receive more than $k$ copies from $z$, impossible
by balance. Make an allowed split and repeat. All degrees stay
at least $k$ by the singleton cuts. The number of copies decreases.

\smallskip\noindent\emph{Step 2. Remove an unwanted vertex.}
Write $W$ for the current vertices other than $z$, with $|W|\ge2$.
Protect just the cuts of the nonempty proper subsets of $W$.
When the remaining degree at $z$ is $d>0$, fix a copy $uz$.
For any inclusion-maximal protected tight set $S$ containing $u$,
put $C=W\setminus S$. Write $g(A,B)$ for the number of copies
from $A$ to $B$ and $g^+(A)$ for the outgoing cut size. Then
$g^+(C\cup\{z\})=k$ by balance and $g^+(C)\ge k$, so
\[
 g(C,\{z\})+g(\{z\},C)=g^+(C)+d-k\ge d .
\]
Two distinct maximal sets must have union $W$ by submodularity.
Their two disjoint complements would use at least $2d$ copies at
$z$ while missing the fixed copy $uz$. Only $2d$ copies exist.
Thus there is at most one maximal set. If it exists, at most
$d-1$ copies from its complement enter $z$, so some copy goes
from $z$ to that complement. Use it as partner. If no such set
exists, any partner works. The split preserves every protected cut.
A loop cannot arise because every singleton in $W$ still has
degree $k$. Continue until $z$ disappears, and repeat until the
remaining set is $U$.

\smallskip\noindent\emph{Step 3. Obtain a cover.}
Divide by $k$. The resulting loopless vector has row and column
sums one and cost at most $P$. In the bipartite graph of tails
and heads this is a fractional perfect matching. Minimum-cost
bipartite matching is integral, so a cheapest cover costs at most
$P$. The argument with $k$ copies proves existence only. The
algorithm computes the matching directly on $U$.
\end{proof}

Start with $U=V$ and take a cheapest cover. Keep one representative
per cycle and repeat until only one remains. Each new cycle connects
all the earlier pieces represented on it. The union is balanced
and connected at termination. Each step at least halves the number
of representatives because loops are forbidden. There are at most
$\lfloor\log_2 n\rfloor$ steps. For $n=2$ this gives $P$, and for
$3\le n\le13$ it gives at most $3P$. In the latter range
$5.664071-7.755/n\ge5.664071-7.755/3=3.079071$.
For $n\ge14$ run both constructions and retain the cheaper tour.
This proves all parts of Theorem~\ref{main}.
\clearpage
\section{From tours to prescribed paths}\label{path}

We derive the asymmetric transfer of Li~\cite{Li},
which builds on the path fragment method of Traub, Vygen and
Zenklusen~\cite{TVZ}. We use the same local repair, partition by directed
distance, and dynamic programming over path fragments. We change
the starting step. The loss of one application will be proportional
to the sum of the costs of an optimum path and a known path. Repeating
this step lets us start with a very crude path. There is no need to
import a separate constant-factor approximation for paths.

Only in this section let $\alpha\ge1$ be any fixed rational tour
guarantee relative to the optimal tour. Put $D=\OPT_{s,t}$ and let
$P^*$ be one optimal Hamiltonian path. The algorithm never sees $P^*$.
Let $Q$ be a Hamiltonian $s$--$t$ path available to the algorithm,
and write $H=D+c(Q)$.

\begin{lemma}[One improvement]\label{improve}
For every fixed rational $0<\delta\le1$, given $Q$ we can compute a
Hamiltonian $s$--$t$ path $Q'$ such that
\[
             c(Q')\le\alpha D+\delta(D+c(Q)).
\]
The algorithm uses $n^{O(B_*)}$ operations and tour calls, where
$B_*=\exp(\exp(O((\alpha+1)/\delta)))$ is independent of $n$.
\end{lemma}

\paragraph{Fragments of the unknown path.}
Imagine cutting the optimal path into several pieces. If the pieces
have small diameter, closing a piece to form a tour is inexpensive.
The obstacle is that the algorithm does not know which vertices are
in each piece. We use $Q$ as a second ordering. We prove that the
desired sets can be represented by a bounded number of intervals
in $Q$, so that we can enumerate them. The optimal path is used
only to certify that one of the enumerated choices works.

\subsection{How to use a tour on part of a path}

A \emph{fragment} of an ordering in $U\subseteq V$ is a maximal
nonempty consecutive run in $U$. Let $r(U),q(U)$ count the fragments
of $P^*,Q$, respectively. Call $r(U)+q(U)$ the width of $U$. For example,
in the order $s,1,2,3,4,5,t$, the set $\{1,2,4\}$ has two fragments,
$(1,2)$ and $(4)$. Its entries are $1,4$ and its exits are $2,4$.
A singleton fragment has the same entry and exit.

A \emph{profile} on a nonempty $U$ is a pair of subsets $S,T$ of $U$
with $|S|=|T|\ge1$. The vertices of $S\cup T$ are the ports.
For the reference profile take the starts and ends of the $P^*$
fragments. A local solution is a multiset of arcs within $U$ of
divergence $\mathbf1_S-\mathbf1_T$, in which every weak component
contains a port. Record the partition of the ports into the components
of this multiset. The internal arcs $P^*[U]$ of $P^*$ form such a
solution for the reference profile.

\begin{lemma}[Cost within a part]\label{partcost}
For every profile there is a computable connected local solution.
For the reference profile its cost is at most
\[
        \alpha c(P^*[U])+(\alpha+1)r(U)d_U,\qquad
        d_U=\max_{v,w\in U}c_{vw}.
\]
\end{lemma}
\begin{proof}
On a singleton use no arcs. Otherwise compute an $\alpha$-approximate
tour of $U$. Fix any bijection $\beta:S\to T$ and add $v\beta(v)$
for every $v\in S$ with $\beta(v)\ne v$. These arcs have exactly
the required divergence. The tour ensures connectivity.
To analyze its cost for the reference profile, join the $r(U)$
optimal-path fragments in any cyclic order using one additional arc
per fragment. This exhibits a tour costing at most
$c(P^*[U])+r(U)d_U$. The algorithm pays at most $\alpha$ times that
amount plus at most $r(U)d_U$ for the bijection.
\end{proof}

If we use this construction on a partition of $V$ and restore the
arcs of $P^*$ between its parts, the divergences sum to the required
one. Connectivity follows since every fragment is contained in a
connected local solution. The interpart arcs cost at most $\alpha$
times their original cost. Thus it suffices to find a partition with
\begin{equation}\label{diamgoal}
          \sum_U r(U)d_U\le\frac{\delta H}{\alpha+1}.
\end{equation}
Singletons always meet this target. The difficulty is to discover
the interpart arcs without guessing an entire optimum path. For this
we need a binary tree of subdivisions of bounded width.

\subsection{Existence of a tree of bounded width}

\begin{lemma}\label{refine}
There exists a binary tree rooted at $V$, in which each internal
node is the disjoint union of its two nonempty children, the leaves
satisfy~\eqref{diamgoal} and every node has width at most $B_*$.
\end{lemma}
\begin{proof}
We construct a tree using $P^*$ only for analysis. Start with one
part and a width bound $b=2$. All current parts are leaves. Stop
as soon as~\eqref{diamgoal} holds. Otherwise
\begin{equation}\label{diamfail}
       \sum_U d_U>\frac{\delta H}{(\alpha+1)b}
\end{equation}
since $r(U)\le b$. If $H=0$, $Q$ is already optimal and the
improvement lemma is trivial. For this partition lemma when $H=0$,
the free splits below suffice. We may assume $H>0$ whenever dividing by it.

\paragraph{Count only upward crossings.}
For each $U$ choose $a,z\in U$ with $c_{az}=d_U$ and set $f(v)=c_{av}$
on $U$. At a level $0\le h<d_U$ let $u_U(h)$ count the arcs $xy$
of $P^*[U]$ and $Q[U]$ with $f(x)\le h<f(y)$, counting multiplicity.
Each arc contributes over a length of at most $c_{xy}$ by the triangle
inequality, so
\begin{equation}\label{totalup}
           \sum_U\int_0^{d_U}u_U(h)\,dh\le H.
\end{equation}

A slab is the set of vertices satisfying $l<f(v)\le h$ for fixed levels $l,h$. In one old fragment
the first new run, if present, costs one in the run count. For each
later run, the gap since the preceding run goes above $h$ or below
or down to $l$. In the first case it crosses upward through $h$ on
the way out. Otherwise it crosses upward through $l$ on the way back.
Different gaps use different arcs. Thus the new width is at most
$b+u_U(l)+u_U(h)$. For an unbounded end the corresponding term is
zero. Any chain of level cuts can be made into a binary tree by peeling
off consecutive slabs from one end. Every intermediate union is itself
a slab, so the same bound applies at its two boundaries.

\paragraph{A free division.}
If any level has $u_U(h)=0$, cut that part at this level. Both sides
are nonempty since they separate $a$ and $z$. The width bound stays
$b$. Restart the stopping test. This also handles $H=0$ because the
level counts are constant on the intervals between successive distinct
heights, including each left endpoint.

\paragraph{A division paid for by cut arcs.}
Otherwise put $A=\lceil4(\alpha+1)/\delta\rceil$.
The total length of levels with more than $Ab$ upward crossings
is at most $H/(Ab)$ by~\eqref{totalup}. Hence by~\eqref{diamfail}
the remaining levels have total length at least $3H/(Ab)$.
Group them by
\[
 j\le u_U(h)<2j,\qquad
 j=1,2,4,\ldots,2^{\lfloor\log_2(Ab)\rfloor}.
\]
There are $k=1+\lfloor\log_2(Ab)\rfloor$ groups. Some group has
total length at least $3H/(Abk)$. Use every distinct cut of this
group in every part where it occurs. There are finitely many distinct
cuts since the sublevel sets form chains. At least one part splits.
The slab argument gives the new bound $b'=b+4j$.

Let $C$ be the cost of the arcs of the two paths separated for the
first time in this round. Every upward crossing at a selected level
is on such an arc. Although the same arc can cross many levels,
the total length for which it contributes is at most its cost.
Integration over this group therefore gives
\[
                        C\ge\frac{3jH}{Abk}.
\]
To see how this limits the growth of $b$, put
$\phi(b)=\ln(1+\ln(Ab))$. Its derivative is decreasing. Since
$k\le(1+\ln(Ab))/\ln2$ and $\ln2>2/3$,
\[
 \phi(b')-\phi(b)
 \le \frac{4j}{b(1+\ln(Ab))}
 \le \frac{2AC}{H}.
\]
Each occurrence of a path arc can be separated for the first time
only once. The sum of the $C$ values is therefore at most $H$.
There are at most $n-1$ rounds, since the number of parts increases.
At termination $\phi(b)\le\phi(2)+2A$, so
\[
 \ln b\le(1+\ln(2A))e^{2A}\le 2A e^{2A}<3^{3A}.
\]
We may take $B_*=3^{\,3^{3A}}$. In any implementation cap this
integer at $2n$, the trivial width bound. Capped exponentiation
avoids constructing a huge constant.
\end{proof}

\subsection{Finding a solution without the optimal path}

\begin{proof}[Proof of Lemma~\ref{improve}]
If $c(Q)=0$, return $Q$. Otherwise enumerate all nonempty sets
that are unions of at most $B_*$ intervals of the known ordering
$Q$. This takes $(n+1)^{O(B_*)}$ choices of interval endpoints.
The list includes every set in Lemma~\ref{refine}.
Process sets in order of increasing cardinality. For each set $U$,
profile $(S,T)$ with $|S|\le B_*$ and partition of its ports,
store a cheapest local solution found with that partition, leaving
the entry empty if no candidate has been found.

\paragraph{Candidates.}
First use Lemma~\ref{partcost} on $U$ for each profile.
Also try every disjoint split $U=U_1\mathbin{\dot\cup}U_2$ with both
children on the list. Guess a set $L$ of at most $2B_*$ directed arcs
between the children. Reject repeated heads, repeated tails, heads
already in $S$ or tails already in $T$. For $i=1,2$ form
\[
 S_i=(S\cap U_i)\cup\{v\in U_i:uv\in L\},\qquad
 T_i=(T\cap U_i)\cup\{u\in U_i:uv\in L\}.
\]
Skip invalid or oversized profiles. For every choice of a stored
solution of each child with these profiles, take their multiset
union and add $L$. Reject a component without a parent port.
Record the resulting partition and minimize cost within its entry.

\paragraph{A merge with two crossing arcs.}
Suppose a parent fragment is $(1,2,3,4,5)$ and its children
are $U_1=\{1,2,5\}$ and $U_2=\{3,4\}$. For this example take
$S=\{1\}$, $T=\{5\}$ and $L=\{23,45\}$, writing $ij$ for $i\to j$.
The formulas yield
\[
  (S_1,T_1)=(\{1,5\},\{2,5\}),\qquad
  (S_2,T_2)=(\{3\},\{4\}).
\]
In the first child the vertex $5$ has divergence zero, yet it must
be recorded as a port. It is the entire second fragment there.
Adding $45$ gives $5$ its required divergence $-1$ in the parent.
If we store the two components $\{1,2\}$ and $\{5\}$ separately in
the first child, a connected second child and the two crossing arcs
join them into a single component.

\paragraph{Why discarding other solutions is safe.}
In each formula defining $S_i$ and $T_i$, the two sets in
the union are disjoint.
An entry can also be an exit. To account for this, let $h_L(v)$
and $t_L(v)$ be the numbers of arcs in $L$ with head and tail $v$,
respectively. For $v\in U_i$ we have
\[
 (\mathbf1_{S_i}-\mathbf1_{T_i})(v)
   =(\mathbf1_S-\mathbf1_T)(v)+h_L(v)-t_L(v).
\]
Adding $L$ contributes $t_L(v)-h_L(v)$, so the parent divergence
is correct even when a new head is also an exit or a new tail.
In the example, vertex $5$ belongs to both child port sets. For connectivity,
contract each child component to one vertex bearing its set of ports.
The arcs in $L$ touch only those ports, and every parent port is
among them. Thus the two partitions determine all connectivity
between parent ports and whether any component loses its last port.
Replacing a child by a cheaper entry with the same partition is safe.

\paragraph{Why one sequence of guesses suffices.}
Follow the tree of Lemma~\ref{refine} and use the reference profiles.
At each leaf take the connected candidate. At a split take the actual
arcs of $P^*$ between the children. Each such arc starts a child fragment
at its head, so there are at most $r(U_1)+r(U_2)\le2B_*$ of them.
The formulas give precisely the reference profiles of the children.
Every original fragment in the parent stays connected because its
successive pieces are connected within the children and joined by
these arcs. Every vertex therefore reaches a parent port. For a precise induction, first fix the multiset constructed on
this reference tree by the leaf tours and the true crossing arcs.
At each node remember the partition induced by that multiset. The
partition can join more ports than the fragments alone would join.
The table contains the leaf candidate or a cheaper one with the same
partition. At an internal node the two retained partitions and the
guessed crossing arcs reproduce the reference partition exactly,
and the cost does not increase. This proves the induction. At the root
the unique reference fragment connects $s$ and $t$. Read the entry
with profile $(\{s\},\{t\})$ and a single port class.
The cost bound from Lemma~\ref{partcost} summed over leaves, with each
interpart arc paid once, is at most $\alpha D+\delta H$.
The Euler walk and shortcut argument in the introduction gives $Q'$.

There are at most $2B_*$ ports and hence at most
$(2B_*)^{2B_*}$ partitions per profile. There are $n^{O(B_*)}$
profiles and choices of crossing arcs. Each recorded solution can be
expanded using a binary tree with at most $n$ leaves and polynomially
many arcs. All costs are sums of polynomially many input costs.
This proves the claimed running time.
\end{proof}

\subsection{Obtaining and improving the first path}\label{pathinit}

\begin{proof}[Proof of Theorem~\ref{pathmain}]
Consider the digraph of arcs of cost at most a threshold $b$.
Contract its strongly connected components. The resulting acyclic
graph admits a directed path through every component from the component
of $s$ to that of $t$ precisely when it admits a spanning walk with
the required endpoints before contraction. Necessity follows because
a walk cannot leave a component and return to it. For sufficiency,
choose actual connecting arcs along such a path. Inside each component
go from the entry through its remaining vertices in any order to the
exit using simple connecting paths. In a component of size $m$ this
requires at most $m(m-1)$ arcs. Including the connecting arcs the
walk has at most $n^2$ arcs. For the acyclic path test, assign the starting component
value one. In topological order give every other reachable component
one plus the maximum value of a reachable predecessor. The value
at the target must equal the number of components. Predecessors
attaining the maxima recover a path.

Use the smallest successful input threshold, testing in sorted order.
It is at most $D$, since every individual arc of $P^*$ costs at most
$D$. Shortcut the resulting spanning walk to obtain $Q_0$ with
$c(Q_0)\le n^2D$. If $D=0$, this already returns an optimum.
Otherwise take a fixed rational $0<\varepsilon\le1$ (decrease the
requested error if necessary) and set
$\delta=\varepsilon/(4(\alpha+1))$. Apply Lemma~\ref{improve}
repeatedly. For $z_i=c(Q_i)/D$ we obtain
\[
 z_{i+1}\le\alpha+\delta+\delta z_i,\qquad
 z_i\le\frac{\alpha+\delta}{1-\delta}+\delta^i n^2
       \le \alpha+\varepsilon/2+\delta^i n^2.
\]
Here $(\alpha+1)\delta/(1-\delta)\le\varepsilon/2$.
Stop after the first integer $i$ with $\delta^i n^2\le\varepsilon/2$.
This uses $O(\log n+\log(1/\varepsilon))$ iterations. Neither $D$ nor
the tree of the unknown path is needed. With
$\alpha=5.664071$ from Theorem~\ref{main} and
$\varepsilon=10^{-6}$ we obtain the bound $5.664072$.
\end{proof}

For example, the initialization just used with
$\varepsilon=10^{-6}$ gives
$A=\lceil16(\alpha+1)^2/\varepsilon\rceil>7\cdot10^8$.
Although $B_*$ is a constant for this accuracy, the cap $2n$
then applies throughout any practical range of instance sizes.
It permits every subset in the interval enumeration and can
therefore lead to exponential work in this range. The path factor
is an asymptotic guarantee for each fixed error.

\section{A direct bound for the path relaxation}\label{sec:direct}

The analysis in Section~\ref{path} used an optimal ordering. We now
work directly with~\eqref{eq:pathlp}. First we explain how to
open the tour network in each strong component. We then choose
the walks through the components and the endpoints at which they
join. The basic calculation needs only the price and connectivity
arguments. The last estimate uses the bound proved in Appendix~\ref{sec:local}. Here $M$ denotes
total path price, $\mu$ bounds the mean scale and $D$ sums the
local coverage bounds.

Here $s$ is the start vertex. Until Section~\ref{sec:ports} we
use scale two.
The main idea is to send two units through each strong component of
the support but to keep just one unit between successive components.
The second unit has to return from an exit to an entry. We make this
return compulsory and use it to visit the seed of the component.

\paragraph{A guide to the calculation.}
There are three choices, each addressing a different cost.
First choose a walk that meets many priced sets, using one return
per strong component. Next charge the two paths leading to and
from this walk at their actual average cost
(Section~\ref{sec:ports}). Finally decide which portion of each
boundary arc continues to the next component and which portion
pays for the return (Section~\ref{sec:coupling}). The first two
estimates will also be used inside the last step.

\subsection{Prices and two paths}

We give the normalization and two-path argument of
K\"ohne, Traub and Vygen~\cite[Lemmas 9--11]{KTV} in the notation
used here. It is convenient to optimize the potentials on the
positive support alone.

\begin{lemma}\label{lem:pathprice}
Let $G$ be the support of a bounded optimum $x$ of~\eqref{eq:pathlp}.
There is a laminar family of nonempty subsets of $V\setminus\{s,t\}$
with positive prices $Y_L$. Each set is tight and induces a strongly
connected subgraph. Let $w$ charge half the price per crossing,
$M=\sum_LY_L$. There are potentials $\psi$ such that
\[
 c_{uv}=w_{uv}+\psi_v-\psi_u\quad(uv\in G),\qquad
 p=\psi_s-\psi_t,\qquad P_{s,t}=M-p .
\]
Two support paths $P_1,P_2$ from $s$ to $t$ can be found such that
each priced set is visited by at most one of them and in at most one
interval. For the total price $Z$ met by the two paths,
\begin{equation}\label{eq:zp}
              2p\le Z=w(P_1)+w(P_2)\le M .
\end{equation}
\end{lemma}

\begin{proof}
Add a distinct auxiliary arc $e_0=ts$ of amount one to obtain a
circulation $\bar x$. Every cut has at least one unit entering it.
For a set containing $s$ alone among the terminals this follows
from $e_0$, and for a set containing $t$ alone it follows by balance
and complementation. A set containing both terminals has an
interior complement. The converse follows by deleting $e_0$.
This also gives the polynomial flow formulation of
Section~\ref{sec:setup}, with the auxiliary amount fixed.
In a cycle decomposition the cycles containing $e_0$ have total weight
one. Truncating other cycle weights at one gives a bounded optimum,
as in Section~\ref{sec:setup}. The augmented support is strongly connected.

List the tight interior shores by the minimum-cut enumeration in
Section~\ref{sec:setup}, excluding both terminals. By duality for the original
path program and complementary slackness, nonnegative prices on these
shores and potentials satisfy on the support
\[
 c_{uv}=\varphi_v-\varphi_u+\sum_{L:\,uv\in\In L}Y_L .
\]
Testing on $x$ gives $P_{s,t}=M-(\varphi_s-\varphi_t)$.
Minimize $\varphi_s-\varphi_t$ over these support equations. This is
bounded below by $-P_{s,t}$. As secondary objectives minimize
$\sum_L |L|Y_L$ and then maximize $\sum_L|L|^2Y_L$. The uncrossing of
Section~\ref{sec:setup} preserves the potential difference. If a positive set
has several strong components, the entry counts of the set and each
component agree on every cycle of the augmented support by the same
argument as there. Their difference is a potential difference which
vanishes on $e_0$. Thus replacement by a component preserves the
primary objective, contradicting the second. Passing to the symmetric
half-tolls changes potentials by a linear combination of the shore
indicators. These vanish at both terminals, giving the displayed
$\psi$ and $p$.

Suppose every support path from $s$ to $t$ meets some fixed positive
set $L$. On every simple cycle of the augmented support the sum of
$\mathbf1_{\In L}-\mathbf1_{\{e_0\}}$ is nonnegative. It is zero on
$\bar x$ by tightness. Subtracting a sufficiently small positive
multiple of any particular cycle and decomposing the remainder shows
that the sum vanishes on that cycle. Hence on augmented support arcs
this difference is $h_v-h_u$ for a potential $h$. On $e_0$ this gives
$h_s-h_t=-1$. On original support arcs the entering indicator equals
$h_v-h_u$. Deleting the price of $L$ and adding $Y_L h$ to $\varphi$
therefore lowers the primary objective by $Y_L$, a contradiction.

Contract the maximal positive sets in $G$. Give each contracted vertex
capacity one and all remaining vertices and arcs capacity two. Every
contracted vertex can be avoided by an $s$--$t$ path. To see the cut
test, split each capacitated vertex into an entrance and an exit.
A cut of capacity less than two would either exclude every path or
force all paths through one contracted vertex. Both are impossible.
Take two integral paths, discard cycles, and expand each visited set
by the one-interval construction of Section~\ref{sec:setup}. This proves
the visit assertion. All positive sets avoid both terminals, so a
visit pays the whole price. Finally
$0\le c(P_1)+c(P_2)=Z-2p$, proving~\eqref{eq:zp}.
\end{proof}

\subsection{Internal cost at scale two}\label{simple}
For a region $W$ let $\cov_W(H)$ be the sum of prices of proper
priced subsets of $W$ met by the walk $H$. Even if $H$ visits a
set several times only its first visit contributes to coverage.

\begin{lemma}\label{plain}
Suppose a strong region has one unit entering and one leaving in
the augmented fractional circulation and a nonempty seed $S$.
Let $m$ be its total proper price and $a$ the part meeting $S$.
At scale two the average of the two fractional charges for its
internal gates, including the gates of all its child regions, is at
most $4(m-a)$. This excludes physical arcs and the connection of
the seed to the exterior.
\end{lemma}
\begin{proof}
Use the deletion forests of Section~\ref{sec:setup}. At each node
choose a table path of greatest coverage $m_T$. The diameter
is at most $m_T$, since every ordered pair has such a table path
of toll at most $m_T$. Thus the compulsory gate costs at most
$3m_T$, including the two arms. The lower exit amounts sum to at
least one in the two orientations. At scale two at most one
orientation can be low. There its two optional passages add at most
$2m_T$ because each carries at most one scaled unit. Processing
below a stopped node uses only compulsory gates in that orientation.
Averaging therefore gives $(3+2/2)m_T=4m_T$.
The counting argument of~\eqref{mass} gives $\sum_T m_T=m-a$,
with the sum extending through the child regions. This proves the
claim.
\end{proof}
\subsection{One compulsory return per component}

The strong components $W_1,\ldots,W_k$ of $G$ occur in this order on
every support $s$--$t$ path. Indeed, decompose $x$ into paths of total
weight one and cycles. Each component other than those containing
$s,t$ has incoming value at least one. A path can visit a component
only once and a cycle cannot cross between components, so each path
of the decomposition visits them all. The acyclic component graph
therefore has a spanning path, and no positive arc can skip a
component, since every such arc occurs on a path of the decomposition.
This also proves the statement when $s,t$ are in the same component,
in which case $k=1$.

Each priced set lies strictly inside one $W_i$. Containment follows
from strong connectivity and equality would contradict the two paths
of Lemma~\ref{lem:pathprice}. Write $M_i$ for the total price there.
For each ordered vertex pair in $W_i$ take one simple path inside
$W_i$ visiting each priced set in at most one interval. Let $D_i$
be the largest coverage of a path in this table and $D=\sum_iD_i$.
Every table path has toll at most $D_i$. An external label of $W_i$
is an arc entering or leaving the component, including $e_0$ when
applicable. Its true location is the endpoint in $W_i$. Even if
$k=1$, treat the head and tail of $e_0$ as separate external labels
at $s$ and $t$. Both external distributions have mass one.

\begin{lemma}\label{lem:return}
For any nonempty support walk $H_i$ inside each $W_i$ (possibly one
vertex), put $A_i=\cov_{W_i}(H_i)$. A spanning $s$--$t$ walk can be
constructed with toll at most
\begin{equation}\label{eq:returncost}
      2M+\sum_i\big(w(H_i)+2D_i\big)+4\sum_i(M_i-A_i).
\end{equation}
\end{lemma}

\begin{proof}
Use $W_i$ as a proper region with seed $V(H_i)$. Its exterior vertex
represents all outside incidences. Equivalently, subdivide $e_0$ by
a new vertex before taking the quotient, so that even a single
component is proper. The two new arcs have unit flow and zero toll.
The cut bounds survive subdivision. For a cut splitting the original
vertices this follows by placing the subdivision vertex on either
side, since the subdivided route contributes at least the old crossing
when its endpoints are separated. The only other cut isolates the new
vertex. Each $W_i$ has one unit entering and one leaving. It may
therefore serve as the retained whole real set in
Section~\ref{sec:setup}, with no price of its own.

Build the open networks of these regions and their descendants at
scale two. Use the maximum-coverage rule of Section~\ref{simple}.
At the exterior ports of $W_i$ there are now two copies, in measure,
of each boundary distribution. More explicitly, for an arc of
original amount $x_e$ the two portions at its port each have amount
$x_e$. Separate the portions at conservation nodes specific to this
label. Figure~\ref{fig:componentreturn} shows the two
connections.
\begin{enumerate}
\item Keep one portion on each side of an intercomponent arc and
join them by the actual arc of amount $x_e$. At the two terminal
ports keep one artificial closing arc $e_0$ with bounds $[1,1]$.
\item In each $W_i$, send the second portions of all outgoing ports
into one gate and distribute its output to the second portions of
all incoming ports. Its central arc has bounds $[1,1]$. Each side
has fractional amount one. If its integral choice uses exit tail
$u$ and entry head $v$, realize the gate by a table path from $u$
to the start of $H_i$, then $H_i$, then a table path to $v$.
This walk stays inside $W_i$ and costs at most $2D_i+w(H_i)$.
\end{enumerate}
All internal port measures are therefore unchanged. The second
portions need no physical arc between components. In particular
there is only one copy of the closing arc after joining. Use
ceilings on the remaining network arcs and round as in
Section~\ref{sec:gates}. The central return gates and the closing arc
each carry one unit in every integral solution. Reversing the entire
construction uses the reversed $H_i$ and the reversed tables, so
the return allowances are unchanged.

For connectivity, the proof of Lemma~\ref{connect} joins every vertex of $W_i$ to its seed using only
internal realizations. The return gate contains the whole seed walk,
so the component is connected internally. This argument imposes no
condition on which external port is selected. Across a cut after
$W_i$ for $i<k$, the only backward arc is $e_0$ of value one. Balance
forces exactly one forward arc across that cut. Thus deleting $e_0$
leaves a connected spanning multigraph with the required divergence.
For $k=1$ internal connectivity already suffices. An Euler traversal
gives the walk.

The fractional toll on physical arcs is at most $2M$, because
internal arcs have amount $2x_e$ and intercomponent arcs have amount
$x_e$. In $W_i$ the total deletion coverage, including all its
descendant regions, is $M_i-A_i$ by \eqref{mass}. Averaging the
two orientations at scale two charges at most four times this amount
by Lemma~\ref{plain}. Add the return allowances and choose
the cheaper orientation before rounding. This proves~\eqref{eq:returncost}.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small,
    fn/.style={draw=ink,rounded corners=2pt,fill=ink!6,
               minimum width=3.8cm,minimum height=.85cm},
    pt/.style={circle,draw=ink,fill=white,inner sep=2pt},
    pathline/.style={->,ink,line width=.9pt}]
\draw[rounded corners,draw=ink!55] (-4.65,-2.14) rectangle (4.65,1.08);
\node[anchor=west,ink] at (-4.5,.72) {$W_i$};
\node[fn] (net) at (0,0) {open network in $W_i$};
\node[pt] (a) at (-3.82,0) {};
\node[pt] (b) at (3.82,0) {};
\node[fn] (h) at (0,-1.47) {return through $H_i$};
\draw[->,thick] (-6.5,0)--node[above]{one unit}(a);
\draw[pathline] (a)--node[above]{two units}(net);
\draw[pathline] (net)--node[above]{two units}(b);
\draw[->,thick] (b)--node[above]{one unit}(6.5,0);
\draw[pathline] (b) |- node[pos=.75,above]{one unit} (h);
\draw[pathline] (h) -| node[pos=.25,above]{one unit} (a);
\node[anchor=north,font=\footnotesize] at (-3.82,-.24) {\hspace{1.15cm}heads};
\node[anchor=north,font=\footnotesize] at (3.82,-.24) {\hspace{-1.15cm}tails};
\end{tikzpicture}
\caption{The flow through a component after scaling.
The circles summarize collections of separate conservation nodes,
one per original arc label. The return is the only new gate that
can change the location. The external unit comes from the previous
component or the closing arc and leaves for the next component or
the closing arc.}\label{fig:componentreturn}
\end{figure}

\subsection{Paying for the returns}

\begin{proposition}\label{prop:basepath}
The compulsory returns at scale two give a path of cost at most
$\tfrac{19}{2}P_{s,t}$ in polynomial time.
\end{proposition}
\begin{proof}
We use two choices of $H_i$. The comparison follows the two walks
of Hajiaghayi and Yun~\cite[Lemma 7.2]{HY}. Here both choices go
inside the compulsory returns.

First take a table path of coverage $D_i$. Its toll is at most $D_i$.
Lemma~\ref{lem:return} gives a toll bound of
\[
                    2M+3D+4(M-D)=6M-D .
\]
For the second choice take the section of $P_1$ in $W_i$, a table
path from its last vertex to the first vertex of the section of
$P_2$, and the section of $P_2$ in $W_i$. These sections exist
even for singleton components. Summed over the components the
sections cost at most $Z$, as we have omitted only nonnegative
intercomponent tolls. Their visited vertices still meet every
set credited in $Z$. Thus $\sum_i A_i\ge Z$ and
$\sum_i w(H_i)\le Z+D$. The second bound is
\[
                 2M+Z+3D+4(M-Z)=6M+3D-3Z .
\]
Take the cheaper solution. The minimum is at most three quarters
of the first bound plus one quarter of the second, namely
$6M-3Z/4$. For an $s$--$t$ walk the true cost is its toll minus $p$.
Using~\eqref{eq:zp} twice gives
\[
 \begin{aligned}
 c(\text{walk})&\le 6M-3Z/4-p\le 6M-5p/2,\\
 \tfrac{19}{2}(M-p)-(6M-5p/2)&=\tfrac72(M-2p)\ge0 .
 \end{aligned}
\]
No division by $p$ or $M$ is needed. The inequality includes
negative $p$, zero prices and a zero optimum. Shortcut the walk.

All additional operations are polynomial. The price
programs have polynomial size by the cut enumeration in
Section~\ref{sec:setup}.
The two-path flow has integral capacities at most two, and there
are only two seed choices to try for the entire instance. Each
uses two orientations, linear-size extra port constructions and a
single rounding for the selected orientation.
\end{proof}

\paragraph{Where the saving occurs.}
If the second unit were also sent between components, one could
obtain two traversals from $s$ to $t$. Joining them might require a
costly trip from $t$ back to $s$. The construction pays instead
for a return inside each strong component. The vertices on each
return form its seed, so their coverage is subtracted before the
remaining local gates are charged.

\section{Using the actual endpoints of the returns}\label{sec:ports}

The estimate $19/2$ allows every return to spend $D_i$ on each
of its two arms. There is a reason to expect a smaller cost. If the
arm from a typical exit to a vertex $v$ is expensive, we can try
that very path as the middle walk. We then need a new arm from an
exit to another exit. Both exits have the same distribution, which
allows us to bound this cost by the two lists of Section~\ref{sec:pivot}.
This is the step that uses the path LP beyond its normalization.

We will use two pairs of constants $(\mu,B)$. The first bounds the
mean scale, and the second bounds the cost of the local gates per
unit of coverage outside the initial walks. The choice $(2,4)$
will give the factor $37/4$. The second choice, justified in
Section~\ref{sec:lawpath}, is
\begin{equation}\label{eq:bpath}
             \mu=2.00391259,\qquad B=3.807 .
\end{equation}
All calculations in this section apply to either choice. Put $K=B-1$.

\subsection{The cost of connecting two exits}

Fix one component $W_i$. In this subsection omit the index $i$.
Draw a vertex $E$ from the heads of the entering ports and a vertex
$U$ from the tails of the leaving ports, with the original port
amounts as probabilities. Use the auxiliary arc at the two terminals.
All random draws here are independent unless we specify a joint
distribution. They describe finite averages only.

Let $d(v,z)$ be the minimum toll from $v$ to $z$ inside the component.
Let $h(v)$ be half the sum of the prices containing $v$, and define
\[
 I_i=\mathbb E[h(E)+h(U)],\quad F_i=\mathbb E d(E,U),\quad
 T_i^- =\mathbb E d(U,U'),\quad T_i^+=\mathbb E d(E',E),
\]
where primes denote independent copies. The names $I_i,F_i$ here
refer only to component costs. Write $I=\sum_i I_i$ and $F=\sum_i F_i$.

\begin{lemma}\label{lem:portbudget}
The two costs of joining ports on the same side satisfy
\[
     T_i^-,T_i^+\le M_i-I_i-F_i.
\]
Moreover $I+F\ge p$. Consequently
$\sum_i(T_i^-+T_i^+)\le 2(M-p)=2P_{s,t}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lists} inside $W_i$ through a fixed vertex $v$.
Both lists have weight one and the available port amounts on each
side sum to one. Thus every port is used to its full amount by the
appropriate list. Include in the length of each path the half-toll
at the real end of its port.

For a priced set missing $v$, the combined visit weight in the two
lists is at most one. Each visit uses at most two crossings, including
the port. For a set containing $v$, a prefix enters exactly once and
a suffix leaves exactly once. Hence the expected total length is
at most $M_i$. Replacing the two internal portions by cheapest paths
can only decrease that total. We obtain, for every $v$,
\begin{equation}\label{eq:vport}
          I_i+\mathbb E d(E,v)+\mathbb E d(v,U)\le M_i .
\end{equation}
Average first over $v=U'$ and then, separately, over $v=E'$.
This proves the two local bounds.

For the global inequality independently select one actual arc
across each boundary between consecutive components using its
$x$-amount. At the two terminals use the fixed locations $s$ and $t$.
In a given component the entrance and exit come from distinct
boundary choices, or one or both are fixed. Their joint distribution
is therefore the product used in $F_i$. Join them by cheapest internal
paths. Each selected intercomponent arc pays exactly the two endpoint
half-tolls, since every priced set lies inside one component.
The two terminal half-tolls vanish. The resulting support walk has
expected toll $I+F$. Its original cost is nonnegative in every
outcome and equals the toll minus $p$. This proves $I+F\ge p$,
also when there is just one component.
\end{proof}

\subsection{Selecting the middle of a compulsory return}

Use the original simple path table $J(v,z)$ in each component and
write $A(H)$ for the coverage of a walk there. Every table path
satisfies
\[
        d(v,z)\le w(J(v,z))\le A(J(v,z))\le D_i .
\]
Here and below the letter $w$ in $w(J)$ denotes the toll function.
For a proposed start $a$ and end $b$ let
\[
        f(a)=\mathbb E d(U,a),\qquad g(b)=\mathbb E d(b,E).
\]
We price the arm leading into the return gate at the actual exit tail,
and the arm leaving the gate at the actual entry head. The central
arc pays $w(H)$. Thus $w(H)+f(a)+g(b)$ is the fractional cost,
and the integral choice pays its true toll whatever pair is selected.
No independence between the two selected integral ports is used.

The candidate walks are all table paths and the concatenation of the
two sections of $P_1,P_2$ with the table connector used in
Section~\ref{sec:direct}. Choose one maximizing
\[
        S_i=\max_{H:a\leadsto b}\{ B A(H)-w(H)-f(a)-g(b)\}.
\]
All the quantities on the right can be computed before choosing
the scale or building the internal networks. Put $S=\sum_i S_i$.

\begin{lemma}\label{lem:rootgain}
The resulting saving satisfies
\begin{equation}\label{eq:rootgain}
   B S\ \ge\ (K-1)\max\{KD,\ KZ-D\}-2(M-p).
\end{equation}
\end{lemma}
\begin{proof}
Write $f_* =\max_v f(v)$ and $g_* =\max_v g(v)$ within this component.
Choose $v$ with $f(v)=f_*$. For each possible value $u$ of $U'$
consider the table path $J(u,v)$. Its reward before subtracting the
arm costs is at least $K d(u,v)$, since $A\ge w\ge d$.
The maximum is at least the average of these candidates. Hence
\[
       S_i\ge K f_* - T_i^- - g_*.
\]
Indeed, averaging $f(U')$ gives $T_i^-$, and $g(v)\le g_*$.
Using $J(v,E')$ at a maximizer of $g$ gives
$S_i\ge K g_* - f_* - T_i^+$. Adding gives
\[
       (K-1)(f_*+g_*)\le 2S_i+T_i^-+T_i^+ .
\]
Let $L$ be the sum of $f_*+g_*$ over the components. By
Lemma~\ref{lem:portbudget},
\[
               (K-1)L\le 2S+2(M-p).
\]
The maximum-coverage table paths show $S\ge KD-L$.
The concatenations have total coverage at least $Z$ and total toll
at most $Z+D$, giving $S\ge KZ-D-L$. Substitute the upper bound
on $L$ into the better of these inequalities. The coefficient of
$S$ on the left becomes $(K-1)+2=B$.
\end{proof}

\subsection{Combining the bounds}

For a scale $\sigma\in[2,3]$ keep one unit between components
and one on the compulsory return, exactly as in
Lemma~\ref{lem:return}. Each port still has a further amount
$(\sigma-2)x_e$ to be connected. In each component, join the
extra output portions to the extra input portions by one optional
gate of throughput $\sigma-2$ with integral bounds $[0,1]$.
Charge $D_i$ for a visit and realize it by the table path from the
chosen exit tail to the chosen entry head. Omit this gate when
$\sigma=2$. All ports now have their prescribed amount $\sigma x_e$.
Every new connection is internal. The proof of internal connectivity
uses the compulsory return and is unaffected by the optional one.

Suppose the mean scale is at most $\mu$ and the mean internal gate
cost over the two orientations and the scale law is at most
$B\sum_i(M_i-A(H_i))$. Physical arcs then cost at most $\mu M$
on average. Subtracting $p$ from the tolls gives the following
bound on the cost in the input metric,
\begin{equation}\label{eq:rootcharge}
          (\mu+B)M-S+(\mu-2)D-p .
\end{equation}
The choice of middle walks is fixed throughout this comparison.
Define
\[
       b=\frac K B\left(\frac{(K-1)K}{B}-(\mu-2)\right).
\]
For both parameter pairs $b>0$. By~\eqref{eq:rootgain},
\begin{equation}\label{eq:rootbalance}
    S-(\mu-2)D\ge b Z-\frac{2}{B}(M-p).
\end{equation}
To check the minimum over $D$, the two terms in the maximum
agree at $D=KZ/B$. Below that point the lower bound decreases
with $D$ and above it the slope is $(K-1)K/B-(\mu-2)>0$.
This proves~\eqref{eq:rootbalance}.

Since $Z\ge 2p$ and $p\le M-p$, substituting into
\eqref{eq:rootcharge} gives
\begin{align*}
 c(\text{walk})
 &\le (\mu+B+2/B)(M-p)+(\mu+B-1-2b)p\\
 &\le \big(2(\mu+B)+2/B-1-2b\big)P_{s,t}.
\end{align*}
The coefficient of $p$ in the first line is positive for both
choices. In particular this reasoning also covers negative $p$.

\begin{proposition}\label{prop:quarter}
The construction at scale two gives a polynomial
$37/4$-approximation against the path LP.
\end{proposition}
\begin{proof}
Take $\mu=2$ and $B=4$ using Lemma~\ref{plain}.
Then $K=3$ and $b=9/8$. The displayed factor is
$12+1/2-1-9/4=37/4$.
\end{proof}

\subsection{A scale distribution for the path problem}\label{sec:lawpath}

The first pair $(\mu,B)=(2,4)$ came from Lemma~\ref{plain}.
For the sharper pair we use an atom at scale two and a short
continuous range above two. The local argument in
Appendices~\ref{sec:savings}--\ref{app:extra} uses
\[
  \Lambda=47/50,\qquad \theta=1,\qquad B=3807/1000,\qquad
  \eta=3/40 .
\]
Put mass $\Lambda$ at $2$ and density $\Lambda/\sigma$ from $2$
to $2\exp(3/47)$. This interval lies below $3$ and the total mass
is $\Lambda(1+3/47)=1$. For any $t>2$,
\[
  \frac{\mathbb E[\sigma\mathbf1_{\{\sigma<t\}}]}{t}
       =\Lambda\frac{\min\{t,2\exp(3/47)\}}{t}
       \le\Lambda .
\]
This expression is at most $\Pr(\sigma<t)$, as required for
$\theta=1$. The mean is $2\Lambda\exp(3/47)<2.00391259$.
For a rational check, write $z=3/47$ and use
$\exp(z)\le\sum_{j=0}^6z^j/j!+z^7/(7!(1-z/8))$.
The expected internal gate bound is proved in~\eqref{eq:average}.

\begin{proposition}\label{prop:unbiased}
Equal portions on each boundary arc give a deterministic 
polynomial path algorithm of cost at most $9.188194\,P_{s,t}$.
\end{proposition}
\begin{proof}
Using~\eqref{eq:bpath} in the preceding factor gives
\[
 2(\mu+B)+2/B-1-2b
 =\frac{3329169327603991}{362331225000000}
 <9.188194 .
\]
For determinism add the compulsory return prices, the linear
optional term $(\sigma-2)D$ and the physical bound $\sigma M$
to the internal gate bound of~\eqref{eq:average}, which excludes
physical arcs. Between successive thresholds this
expression is nondecreasing. As in Section~\ref{sec:choose}, it is
enough to test $2$ and the thresholds $1/e_T$ in $(2,3]$.
At a minimizing scale take the cheaper fractional orientation and
round once. All new averages are polynomial sums of rational
numbers and no exponential evaluation is used by the algorithm.
The internal connectivity argument and the single closing arc
give an Euler walk. Shortcutting completes the proof.
\end{proof}

\section{Choosing the portions at a boundary}\label{sec:coupling}

The two units at a boundary need not be divided equally on
\emph{each arc}. One unit must continue across the boundary, and
the other must feed the returns on its two sides. This freedom lets
us reduce the same-side costs in Lemma~\ref{lem:portbudget}.

The proof has three main steps. We first keep the exterior vertex
when simplifying a fractional circulation. This lets us measure
three internal connections in original costs. We then choose the
portions by sorting, working backwards so each boundary is settled
once. Finally, the median of the sorted costs connects these choices
to the three internal connections. The samples used to prove this
estimate will never be needed by the algorithm.

\subsection{A fractional assignment with one exterior vertex}

For this section define
\[
   P_i=\sum_{uv\in G[W_i]} c_{uv}x_{uv}
       = M_i-I_i + \mathbb E\psi_U-\mathbb E\psi_E .
\]
The equality follows by summing the potential differences over
the internal arcs. At each vertex its internal inflow minus outflow
is the amount at its exit ports minus the amount at its entry ports.
The original costs are nonnegative, so $\sum_i P_i\le P_{s,t}$.

\begin{lemma}\label{lem:threeassign}
For any three vertices $v_1,v_2,v_3$ of $W_i$, possibly with
repetition, there is a distribution on the following objects.
\begin{enumerate}
\item A permutation without fixed points of the four symbols
$o,1,2,3$.
\item An entry label with location $E$ and an exit label with
location $U$, having the original marginals.
\end{enumerate}
Realize a transition $j\to h$ by an internal walk from $v_j$ to
$v_h$, a transition $o\to h$ by a walk from $E$ to $v_h$,
and a transition $j\to o$ by a walk from $v_j$ to $U$.
The expected total original cost of the walks is at most $P_i$.
No independence of the permutation and labels is asserted.
\end{lemma}

\begin{proof}
Identify the exterior of $W_i$ to one vertex $o$, using the separate
terminal incidences as in Lemma~\ref{lem:return}. Give the arcs
at $o$ zero cost and the other arcs their original costs.
The circulation costs $P_i$. Add a distinct new vertex for
each index $j$, with a unit in each direction joining it to $v_j$
at zero cost. Every nontrivial cut still has one unit or more
in each direction. Indeed a cut splitting an added pair has this
property from that pair alone. Retain the three new vertices and
$o$. Eliminate all original vertices of $W_i$.

\paragraph{Removing one other vertex.}
Clear denominators by a factor $N$ and remove loops. When eliminating
a vertex $z$, maintain entering value at least $N$ on every nonempty
proper subset of the other vertices. We can replace a unit entering
$z$ from $a$ and a unit leaving $z$ for $b$ by the concatenated
route from $a$ to $b$. Delete the route if it is a loop. The only
cuts in our requirement that lose a unit are sets containing
both $a$ and $b$. Thus such a pair is allowed if no set with
entering value exactly $N$ contains both.

Fix a remaining input $az$. Among the tight sets of other vertices
containing $a$ there is at most one inclusion-maximal set.
To see this, write $q(X)$ for the entering value, equal to half
the total across the cut by balance. Two incomparable maximal
sets $A,B$ would have nonempty differences. Counting the arcs gives
\[
 q(A)+q(B)=q(A\setminus B)+q(B\setminus A)
   +x'(A\cap B,\overline{A\cup B})+x'(\overline{A\cup B},A\cap B),
\]
where $x'$ denotes the current integer amounts.
The first two terms on the right are each at least $N$ and the
last two together count $az$. This contradicts $q(A)+q(B)=2N$.

If there is no such tight set, any output works. Otherwise call
the maximal set $A$. Some output of $z$ ends outside $A$.
Indeed, if all outputs ended in $A$, the entering value of
$A\cup\{z\}$ would be $N-x'(A,\{z\})<N$, using balance at $z$.
But its complement is a nonempty proper subset of the other vertices
and has the same cut value. Choosing an output outside $A$ therefore
permits the operation. Continuing removes $z$. This argument is
only for existence, so the number of operations in $N$ has no
bearing on the algorithm.

\paragraph{The final assignment.}
After division by $N$ each retained vertex has unit input and
output. Its original degree was one on either side, shortcutting
cannot increase the degree, and the singleton cut never drops
below one. In particular no passage at $o$ disappears.
More explicitly, a retained vertex cannot be internal to a route
formed by splitting, since only eliminated vertices are used as
internal vertices. Deleting a loop at $o$ would decrease its degree
below $N$ before rescaling, violating its protected singleton cut.
Thus all $N$ incoming copies and all $N$ outgoing copies keep
their original labels. This argument also covers repeated sampled
locations, since their indices have separate retained vertices.
The arcs now give a doubly stochastic matrix with zero diagonal.
Decompose it into permutations, retaining parallel labels by
choosing them in proportion to their amounts on each used pair.
This decomposition also follows by repeatedly taking a perfect
matching of positive entries and subtracting the smallest amount
on it. Such a matching exists by the equal row and column sums.
Drop the zero-cost ends of the resulting routes at the retained
vertices. We have kept at most the initial cost, because every
concatenation just adds costs and deletion discards nonnegative
cost. This proves the claim.
\end{proof}

\subsection{Choosing the walks from the last component backwards}
\label{sec:backwardchoice}

Across a boundary between $W_i$ and $W_{i+1}$ let $q_j=x_j$ be
the masses of the arcs with positive flow. We may prescribe any
vector $y$ with
\[
              0\le y_j\le2q_j,\qquad \sum_j y_j=1.
\]
Use $2q_j-y_j$ on the actual intercomponent arc, $y_j$ on the exit
side of the compulsory return of $W_i$, and the same $y_j$ on
the entry side of the compulsory return of $W_{i+1}$.
The other $(\sigma-2)q_j$ at each end still goes to its own
optional return. The equality
\[
  (2q_j-y_j)+y_j+(\sigma-2)q_j=\sigma q_j
\]
is an equality of fractional amounts at \emph{each} label.
The two return gates need not make corresponding choices after
rounding. The actual arc is a single network wire joining the
two locations, so it has the same integral multiplicity at both
ends. The cut argument of Lemma~\ref{lem:return} enforces exactly
one continuing arc per boundary in total.
For the artificial closing arc take $y_j=q_j=1$.
The physical toll remains at most $\sigma M$, since
$2q_j-y_j\le\sigma q_j$. The connectivity proof is unchanged.

As before let $K=B-1$. The saving realized by the choices of
compulsory walks and their arms is $B$ times the coverage of the
walks, less the tolls of the walks and the fractional tolls of
their arms. All these quantities are measured before rounding.
Use $f_{i,*}$ and $g_{i,*}$ for the two maxima in
Lemma~\ref{lem:rootgain} in component $i$, and put
\[
              F_* = \sum_i f_{i,*},\qquad G_* = \sum_i g_{i,*}.
\]
In particular $G_*$ bounds the sum of the mean tolls of all the
arms going back to the entry ports when $y=q$.

\paragraph{The local choice.}
Process the components in order $k,k-1,\ldots,1$.
At $W_i$, let $u_j$ be the exit location of label $j$ and,
for $i<k$, let $e_j$ be its entry location in $W_{i+1}$.
The end $v_{i+1}$ of the next walk has already been fixed.
Define
\[
    l_j=d_{i+1}(v_{i+1},e_j)-g_{i+1,*}\quad(i<k).
\]
Here $d_i$ denotes internal toll distance in $W_i$.
At $i=k$ take one label with location $t$, weight one and $l_j=0$.
In all cases $\sum_j q_j l_j\le0$.
For a trial start $u_h$, pay the least combined cost on this
boundary after subtracting the allowance $g_{i+1,*}$,
\begin{equation}\label{eq:boundaryvalue}
 m_h=\min_y\sum_j y_j\big(d_i(u_j,u_h)+l_j\big).
\end{equation}
The minimum is found by filling one unit in order of increasing
cost up to the bounds $2q_j$. It may be negative because of
the subtracted allowance.

Try every label $h$ and every vertex $v$ of $W_i$ as the end.
Select the pair attaining
\begin{equation}\label{eq:localscore}
 X_i=\max_{h,v}
       \big\{K d_i(u_h,v)+B\big(h_i(u_h)+h_i(v)\big)
                              -m_h-g_{i,*}\big\},
\end{equation}
where $h_i(v)$ denotes the earlier half-price function $h(v)$.
Fix its minimizing portions $y$ and take $J(u_h,v)$ as the walk.
We write $v_i=v$ and proceed to the preceding component.

\paragraph{Accounting for all boundaries.}
The table path $J$ from $u_h$ to $v$ satisfies
\[
 A(J)=w(J)+h_i(u_h)+h_i(v).
\]
Indeed each met price contributes half its value for each
endpoint inside its set and the remaining amount in toll. A set containing both endpoints is
visited throughout, and a set containing only one endpoint has
only one crossing. Thus its coverage times $B$ less its toll
is at least the first two terms in~\eqref{eq:localscore}.
Each $m_h$ pays for the arm into the chosen walk and, except at
the last component, for the arm from the next walk to its entry.
It also subtracts $g_{i+1,*}$. On summing the scores, all
subtracted allowances cancel against the charges $g_{i,*}$ except
$g_{1,*}$, which covers the arm to the fixed entry $s$.
In particular the actual saving is at least $X=\sum_i X_i$.
There is no later change to a fixed boundary.

Write $Y_i=\sum_h q_h m_h$, a mean over trials in the already
fixed context, and $Y=\sum_iY_i$. Testing a maximizer of $f_i$ as
the end for every trial and averaging over $h$ yields
\begin{equation}\label{eq:meanscore}
              Y\ge K F_*-G_*-X.
\end{equation}
Our task is to bound $Y$ from above while retaining information
about $X$.

\subsection{Three samples and a median}

In the remainder of this section take
\[
  a=\frac{72}{25},\qquad \eta_0=\frac{24}{125},\qquad
  \gamma=\frac7{25},\qquad \rho=\frac{77}{200}.
\]
These four numbers are independent of the scale distribution.

\begin{lemma}\label{lem:threemedian}
Let $r_i^-$ denote the range, maximum minus minimum, of
$\psi_{u_j}-h_i(u_j)$ over exit labels.
For each component there are numbers $H_i^0$ and $R_i^0\ge0$
such that
\begin{align}
  aY_i &\le P_i+\rho r_i^-+\eta_0 H_i^0+\gamma R_i^0,
                                                       \label{eq:medlocal}\\
  \sum_i H_i^0 &\le 2D-G_*,
       \qquad B\sum_i R_i^0\le X+2D.                  \label{eq:medglobal}
\end{align}
\end{lemma}
\begin{proof}
Fix $i$ and use $d_{jh}=d_i(u_j,u_h)$. For each column $h$ let $b_h$
be the lower weighted median of $d_{jh}+l_j$ under probabilities
$q_j$. It is the smallest threshold at which the cumulative weight is
at least $1/2$. Define
\[
    z_{jh}=\max\{0,b_h-l_j-d_{jh}\},\qquad w_j=\max\{0,b_j-l_j\} .
\]
The minimizing portions in~\eqref{eq:boundaryvalue} take all
available mass strictly below $b_h$ and fill the remainder at $b_h$.
Consequently
\begin{equation}\label{eq:medianidentity}
      m_h=b_h-2\sum_j q_j z_{jh}.
\end{equation}
By the triangle inequality, $d_{jh}+l_j\le d_{jr}+l_j+d_{rh}$
for every label $r$. Taking weighted medians gives
$b_h-b_r\le d_{rh}$. Hence
\[
    0\le z_{jh}\le w_j.
\]
Taking the positive part in $w_j$ handles rows
with $b_j<l_j$.

\paragraph{The range of the medians.}
Put $b'_j=b_j+h_i(u_j)$, let $H_i^0=\max_j b'_j$, and let $R_i^0$
be the range of $b'_j$. Recall
$d_{jh}\le D_i-h_i(u_j)-h_i(u_h)$ by the endpoint
coverage argument after~\eqref{eq:localscore}.
For $i<k$ every $l_j\le D_{i+1}-g_{i+1,*}$, so
\[
 H_i^0\le D_i+D_{i+1}-g_{i+1,*}\quad(i<k),\qquad H_k^0\le D_k .
\]
Summing and using $g_{1,*}\le D_1$ proves the first bound of
\eqref{eq:medglobal}.

Let $j$ minimize $b'_j$ and $h$ maximize it. The median inequality
gives
\[
    d_{jh}\ge R_i^0-h_i(u_h)+h_i(u_j).
\]
Try the path from $u_j$ to $u_h$ in~\eqref{eq:localscore}.
Its first two terms sum to at least $K R_i^0$, because $B=K+1$.
Since $m_j\le b_j\le H_i^0-R_i^0$, this yields
\[
              B R_i^0\le X_i+g_{i,*}+H_i^0 .
\]
Summing proves the second bound of~\eqref{eq:medglobal}.
This is the reason for trying every possible end of the walk.

\paragraph{Returning to original costs.}
Set $\beta_j=b_j+\psi_{u_j}=b'_j+(\psi_{u_j}-h_i(u_j))$.
Every internal support walk from $u_j$ to $u_h$ has original
cost at least
\begin{equation}\label{eq:adjust}
 d_{jh}+\psi_{u_h}-\psi_{u_j}
      \ge w_j-z_{jh}+\beta_h-\beta_j .
\end{equation}
Indeed, if $b_j\ge l_j$ use the definition of $z_{jh}$, and
otherwise use $d_{jh}\ge b_h-b_j$.

Take independent labels $J_1,J_2,J_3$ with law $q$. Apply
Lemma~\ref{lem:threeassign} at the three sampled locations.
Write $J_4$ for the actual exit label in its conclusion.
Choose one distribution from Lemma~\ref{lem:threeassign}
for each ordered triple of sampled labels. This is a finite
collection, so it defines a joint experiment. For every triple
of positive probability,
\[
 \Pr(J_4=l\mid J_1=i,J_2=j,J_3=k)=q_l,\qquad
 \Pr(J_1=i,J_2=j,J_3=k,J_4=l)=q_iq_jq_kq_l .
\]
Hence the four labels are independent, even when their locations
can coincide. The permutation may depend on all four. Let $F$ be the index following $o$.
Ignore the nonnegative cost of the first walk from the entry
location. Each index $r$ from one to three has a successor label
among the other three draws, taking $J_4$ as successor if it
goes to $o$. In the sum of~\eqref{eq:adjust} only the final
$\beta_{J_4}$ and initial $-\beta_{J_F}$ survive. Thus
\[
 P_i\ge
 \mathbb E\sum_{r=1}^3\left(w_{J_r}-\max_{1\le s\le4,\ s\ne r}
                 z_{J_rJ_s}\right)
 -\Delta(\beta),
\qquad
 \Delta(b)=\mathbb E\max_{1\le s\le3}b_{J_s}-\mathbb E b_{J_4}.
\]
Indeed the successor labels of indices $1,2,3$ consist of all
four labels, counted with their indices, except the index $F$.
Their $\beta$ sum less the sum at the three tails is exactly
$\beta_{J_4}-\beta_{J_F}$. This calculation also covers a
permutation with two cycles. The maximum in each row is taken
\emph{before} averaging, since the identity of the successor
can depend on every draw.

\paragraph{The three row contributions.}
For a fixed $J_r=j$ with $w_j>0$, the term in parentheses is
$w_j$ times the minimum of the other three numbers
$1-z_{jJ_s}/w_j$ in $[0,1]$. Their product is no larger.
By independence the conditional expectation is therefore at least
$w_j(1-C_j/w_j)^3$, where $C_j=\sum_h q_h z_{jh}$.
The tangent to $3(1-t)^3$ at $t=1/5$ is
$(a-\eta_0)-2at$. Consequently three times the conditional
mean is at least $(a-\eta_0)w_j-2a C_j$.
For $w_j=0$ the same assertion holds since all $z_{jh}$ vanish.
In both cases we can replace $w_j$ in this lower bound by
$b_j-l_j$, because $a-\eta_0>0$.

Write $\bar b=\sum_j q_j b_j$ and $\bar l=\sum_j q_j l_j\le0$.
By~\eqref{eq:medianidentity} the lower bound on the expected sum
is
\[
 (a-\eta_0)(\bar b-\bar l)-2a\sum_j q_j C_j
 = aY_i-\eta_0\bar b-(a-\eta_0)\bar l
 \ge aY_i-\eta_0\bar b.
\]

\paragraph{The loss at the first index.}
For any finite random variable with cumulative distribution function
$s(t)$, the expected maximum of three independent copies minus
the mean is the integral of $s(t)-s(t)^3$ between its extremes.
This follows by subtracting the two tail probabilities.
The elementary inequalities for $0\le s\le1$ are
\[
 s-s^3\le \rho,\qquad s-s^3\le \eta_0 s+\gamma .
\]
For the first use $4<27\rho^2$, and for the second
$4(1-\eta_0)^3<27\gamma^2$, by maximizing a cubic.
The maximum of a sum is at most the sum of the maxima. Applying
the first estimate to $\psi_{u_j}-h_i(u_j)$ and the second to
$b'_j$ gives
\[
 \Delta(\beta)\le \rho r_i^-+
       \eta_0\big(H_i^0-\mathbb E b'_{J_4}\big)+\gamma R_i^0.
\]
Here the integral of $s(t)$ is the upper endpoint minus the mean.
Since $\mathbb E b'_{J_4}\ge\bar b$, the two mean terms cancel
in the desired direction. This proves~\eqref{eq:medlocal}.
\end{proof}

\subsection{Summing the ranges across the boundaries}

Let $r_i^+$ denote the range of $\psi_e+h_i(e)$ over entry locations $e$.
\begin{lemma}\label{lem:ranges}
We have
\[
 \sum_i r_i^-\le D-p,\qquad \sum_i r_i^+\le D-p.
\]
\end{lemma}
\begin{proof}
Write $a_i,A_i$ for the minimum and maximum adjusted entry
values $\psi_e+h(e)$ and $b_i,B_i$ for the minimum and maximum
adjusted exit values $\psi_u-h(u)$. These local letters refer
only to the four extrema. Inside the component, a table path from
any $e$ to any $u$ has nonnegative original cost and toll at most
$D_i-h(e)-h(u)$. Thus $A_i-b_i\le D_i$.
On a physical boundary arc $ue$, nonnegativity of its original
cost gives $\psi_u-h(u)\le\psi_e+h(e)$. Every exit label there
is also an entry label on the other side, so
$B_i\le A_{i+1}$ and $b_i\le a_{i+1}$.
At the two terminal labels $A_1=a_1=\psi_s$ and $B_k=b_k=\psi_t$.
It follows that
\[
 \sum_i(A_i-b_i)
 = p+\sum_{i<k}(A_{i+1}-b_i)
 \ge p+\max\left\{\sum_i r_i^-,\sum_i r_i^+\right\}.
\]
The upper bound $D$ proves both range inequalities. 
\end{proof}

\subsection{Combining the two directions}

Take $S'$ to be the greatest actual saving among the following
three constructions. Use the best walks of Section~\ref{sec:ports}
with portions $y=q$, the backwards choice just described, or the
same backwards choice in the reversed instance. In the last case
reverse the answer back, using the tolls and the original costs
on the corresponding reversed arcs. Use the same path table in reverse by taking
$J^{\rm rev}(v,u)$ to be the reversal of $J(u,v)$, so that
$D_i$ is unchanged. The two orientations used to bound
internal gate costs are available for each of the three
constructions separately. In particular a backwards choice
and its counterpart on the reversed instance need not prescribe
the same $y$. We compare their total savings only after both
complete constructions are available.

\begin{lemma}\label{lem:coupledsaving}
Put
\[
 C=\frac{a(K-1)+\eta_0}{2},\qquad
 L=C+a+\gamma/B,\qquad J=2\eta_0+2\gamma/B+\rho.
\]
Then
\begin{equation}\label{eq:goldgain}
     (L-C) S' \ge C(F_*+G_*)-P_{s,t}+\rho p-JD.
\end{equation}
\end{lemma}
\begin{proof}
Sum~\eqref{eq:medlocal} and use~\eqref{eq:medglobal},
Lemma~\ref{lem:ranges} and $\sum_iP_i\le P_{s,t}$. This yields
\[
 a Y\le P_{s,t}+\rho(D-p)+\eta_0(2D-G_*)+
                      (\gamma/B)(X+2D).
\]
Substitute $Y\ge KF_*-G_*-X$ from~\eqref{eq:meanscore} and
use $S'\ge X$. We obtain
\[
 (a+\gamma/B)S'\ge aK F_*-(a-\eta_0)G_*
                         -P_{s,t}+\rho p-JD.
\]
In the reversed calculation negate the potentials and interchange
the terminals. The difference $p$ is unchanged. The exit range
on the reversed side is the range of the original adjusted entry
values. The maxima $F_*$ and $G_*$ exchange roles, and the same
estimate applies. Averaging proves~\eqref{eq:goldgain}.
\end{proof}

\subsection{The resulting path LP guarantee}

\begin{proof}[Proof of Theorem~\ref{pathlp}]
Write $t_0=\mu-2$. The compulsory return uses the chosen
portions. Optional returns cost at most $D_i$ per unit.
As before, the scale search uses the linear upper bound
$(\sigma-2)D$ for their fractional cost. Thus we can return a
walk of original cost at most
\[
             (\mu+B)M+t_0D-p-S' .
\]
The maximum-coverage table paths alone give $S'\ge KD-F_*-G_*$.
We also run the scale-two construction on the concatenations of
the two sections of $P_1,P_2$ with equal boundary portions.
Their full coverage is at least $Z$, and their total toll at most
$Z+D$. Charging their actual mean arm costs gives a bound of
$6M-3Z+D+F_*+G_*-p$. We use scale two here because this walk can
already cover all the prices.

Let $c_0$ be the cheaper cost, and write
$S=(\mu+B)M+t_0D-p-c_0$. These observations give $S\ge S'$ and
\[
 F_*+G_*\ge \max\{KD,\ (\mu+B-6)M+3Z+(t_0-1)D\}-S .
\]
Inserting this in~\eqref{eq:goldgain} gives
\[
 LS\ge C\max\{KD,\ (\mu+B-6)M+3Z+(t_0-1)D\}
                       -P_{s,t}+\rho p-JD .
\]
The two affine upper bounds on $c_0$ have opposite slopes in $D$.
The one from $KD$ has slope $-e$ where
\[
  e=\frac{CK-J}{L}-t_0>0,\qquad b=\frac{e}{B-t_0}>0.
\]
The other has slope $t_0+(J+C(1-t_0))/L>0$. Hence their minimum
is at most its value at the intersection
$D=((\mu+B-6)M+3Z)/(B-t_0)$, even if the intersection lies
outside the feasible interval. This gives
\[
 c_0\le A M+P_{s,t}/L-(1+\rho/L)p-3bZ,
 \qquad A=\mu+B-(\mu+B-6)b.
\]
Using $Z\ge2p$ and $M=P_{s,t}+p$ we get
\[
   c_0\le(A+1/L)P_{s,t}+(A-1-\rho/L-6b)p.
\]
The coefficient of $p$ is positive in both parameter choices.
Since $p\le P_{s,t}$, the factor is bounded by
\begin{equation}\label{eq:threefactor}
        2A-1+(1-\rho)/L-6b.
\end{equation}
At $(\mu,B)=(2,4)$ this is $107545/11852<9.073996$.
With~\eqref{eq:bpath} it is
\[
             \frac{1840095030286419051}{204565700178591124}
                            <8.995130 .
\]
The algorithm uses only path tables, comparisons and sorting in
addition to the earlier construction. The assignment and the
sampling are used for analysis alone. The scale search and
rounding from Section~\ref{sec:ports} apply with the chosen
portions fixed. This completes the proof for arbitrary directed
metrics.
\end{proof}

\subsection{Two improvement steps suffice}\label{twosteps}
There is a shorter implementation of Theorem~\ref{pathmain} when
the direct path algorithm is available. Set $\alpha=5.664071$,
choose a rational $0<\varepsilon\le1$ and put
\[
                  \delta=\frac{\varepsilon}{\alpha+1+2\varepsilon}.
\]
Start with the path $Q_0$ of Theorem~\ref{pathlp}. If its cost is
zero, return it. Otherwise $D=\OPT_{s,t}>0$ and $z_0=c(Q_0)/D\le8.995130$.
Use Lemma~\ref{improve} twice with this same $\delta$. Since
$10.5\le 2(\alpha+1+2\varepsilon)$, we get
\[
 \begin{aligned}
 z_1&\le\alpha+\delta(1+z_0)
       \le\alpha+10.5\delta\le\alpha+2\varepsilon,\\
 z_2&\le\alpha+\delta(1+z_1)
       \le\alpha+\delta(1+\alpha+2\varepsilon)=\alpha+\varepsilon .
 \end{aligned}
\]
Keep the cheapest of the three paths. This preserves the LP bound as
well. It also permits a larger error parameter in each improvement
step than the initialization in Section~\ref{pathinit}. The width
bound remains doubly exponential in $1/\varepsilon$.

\section{Two ways to pay for a low node}
\label{sec:savings}

This appendix supplies the internal cost estimate for
Section~\ref{sec:lawpath}. Here $s$ denotes the scale $\sigma$.
Use the split adjustment of Lemma~\ref{residual} in each deletion
forest. Only the two constructions in this appendix are needed here.
Neither of them reroutes the inside halves at the compulsory gate. Only a first potentially low node with $d>0$ and positive
diameter needs a new choice of walk. Both orientations reach such
a node as active for every scale in $[2,3]$. All its proper ancestors
have lower exit amounts at least $1/2$ in both orientations.

Write $M=M_T$ for the maximum coverage in the original simple path table.
In addition to those paths and the extensions of Section~\ref{sec:local},
allow every concatenation from
Lemma~\ref{lists}, for every $v\in\widehat T$, using the local priced
sets. Construct them on the original support with the complement of
$\widehat T$ identified as the exterior. In particular no projected
zero-cost identification of the endpoints of a contracted child is
permitted in the cost calculations. Let $\ell(x,y)$ be the least toll of
a directed path inside $\widehat T$ from $x$ to $y$. The original table
ensures $0\le \ell(x,y)\le M$ for all true vertices in this block.
For a fixed $T$, the notation $\ell$ only uses paths within
$\widehat T$. Internal paths project to local walks, so they cross
none of the retained sets. We may use these paths in place of table
paths for the two arms and optional connections. The connectivity
proof used only their endpoints and containment in the node.
For each true vertex let
\[
 I(v)=\max_x\ell(x,v),\qquad O(v)=\max_y\ell(v,y),\qquad
 L=\max_{x,y}\ell(x,y).
\]
All these quantities refer to a single node. The two eccentricities
need not coincide. The path table gives $L\le M$.

For a proposed middle walk $H$ with ends $a,b$, write $w=w(H)$,
$A=A(H)$. A gate used at locations $z,z'$ can take a least-toll path
from $z$ to $a$, follow $H$, then take a least-toll path from $b$ to
$z'$. Put $G(H)=I(a)+O(b)$ and abbreviate it to $G$.
The unconditional cost allowance is $w+G$. Both $G$ and $w$ are
unchanged when we reverse the network and the walk. In either orientation
the inside and outside fractional measures of a compulsory gate agree
at each location. For any distribution $\mu$ of its locations, we can
thus deduct the saving
\[
  S(\mu,H)=\mathbb E_{z\sim\mu}
                   [G-\ell(z,a)-\ell(b,z)]
\]
from this allowance in the fractional comparison. The integral arm prices
are put separately on the two wires, so the two realized labels need
not agree.

At most one orientation has lower exit amount $e<1/2$. Indeed the sum
of the two lower exit amounts is at least one. When such an orientation
exists, use it for all notation in the local calculation and reverse
the chosen walk for the other orientation. Write $d$ for its lower
input amount. If there is no such orientation or $d=0$, simply put $C(H)=X=r=0$ below. In the remaining
case $0<d\le e<1/2$, the following choices are made before any rounding.
\begin{itemize}
\item Select $d$ of the lower outputs and pair it in any way to the
lower inputs of total $d$. Divide the paired amounts by $d$ to obtain
a probability distribution on $(u,t)$, the true head of an input and
tail of an output. Put
\[
 D=\tfrac12\mathbb E[\ell(u,t)+\ell(t,u)],
 \qquad S_-(H)=\mathbb E[G-\ell(u,a)-\ell(b,t)].
\]
\item Let $S_+(H)$ be the maximum of $S(\mu,H)$ when $\mu$ is a
normalized half unit selected from the upper input heads or from the
upper output tails. Use only one side at a time. Both have total
amount at least $1/2$. Sorting suffices. For $\tau\le1/2$ multiply
the selected half unit by $2\tau$ to obtain an eligible gate of
amount $\tau$ with the same normalized measure.
\end{itemize}
When this node is actually processed as low, use one of the
following two constructions.
\subsection{Fixing the pairs}
Use the two optional passages as individual transitions for each
pair, with costs $\ell(u,t)$ outside and $\ell(t,u)$ privately.
Give each transition its own bounds $[0,1]$ when its
amount is positive. This is feasible because the scaled total
on either side is $sd<1$. Every private transition has ineligible
ends, exactly as in the low case of Section~\ref{sec:gates}. Their scaled
fractional cost is $2sdD$. Several transitions may be used in the integral solution, and each outside occurrence connects one lower arrival
to one lower departure. Choose the compulsory side and measure
attaining $S_+(H)$. The scaled comparison is at most
\begin{equation}\label{eq:first}
 w+G-S_+(H)+2sdD.
\end{equation}
In particular the full saving $S_+(H)$ applies even when $sd$ is small.

\subsection{Moving the middle walk}
Keep an optional outside gate and fixed private transitions of
individual integral bounds $[0,1]$ and a compulsory entering gate of value one. Put $w+G$ on
the compulsory gate and $L$ on each private transition. At the outside gate
charge $\ell(u,a)$ and $\ell(b,t)$ on its two incident wires and
$L-G$ on its central arc. All capacities are finite. A negative central
price is permitted by minimum-cost circulation.
\begin{itemize}
\item If the outside gate is unused, take the ordinary walk through
$H$ on the compulsory gate.
\item If the outside gate is used, pass through $H$ there, using the
two charged arms. Take a least-toll path directly between the two
chosen locations at the compulsory gate. Its toll is at most $L$.
Thus the combined cost is at most
$w+L+\ell(u,a)+\ell(b,t)$, exactly the combined charge.
\end{itemize}
Every private transition uses a least-toll path.
The chosen $u,t$ after rounding need not have been paired to each
other. The fractional arm total uses only the marginals, and the scaled
comparison is
\begin{equation}\label{eq:second}
             w+G+2sd\big(L-S_-(H)/2\big).
\end{equation}

For the private return one may use separate fixed transitions as
in Section~\ref{sec:gates} and charge $L$ per unit. Their total
fractional amount is $sd$ and each realization costs at most $L$.
Only the outside gate can take over the middle walk. Consequently
the moving-walk argument in Lemma~\ref{connect} applies without
requiring the two optional amounts to agree after rounding.

\subsection{The opposite orientation}
For a proposed walk from $a$ to $b$, let $P_{\rm in}$ and $P_{\rm out}$ be the
best normalized savings $S(\mu,H)$ on a half unit of upper inputs
and a half unit of upper outputs, respectively. Thus
$S_+=\max(P_{\rm in},P_{\rm out})$. Write
\[
 F(a)=\max_{\mu}\mathbb E_{z\sim\mu}[I(a)-\ell(z,a)],\quad
 J(b)=\max_{\nu}\mathbb E_{z\sim\nu}[O(b)-\ell(b,z)] .
\]
Here $\mu$ is a whole unit selected from all input heads and $\nu$
a whole unit selected from all output tails. These functions use
just one arm each. The two maximizations use the original port
capacities at the node, including both labels. They depend on one
endpoint each. Define
\[
 X=\min\{P_{\rm in},\ \max\{0,2F(a)-P_{\rm in},2J(b)-P_{\rm out}\}\}.
\]

\begin{lemma}\label{lem:reverse}
For a first potentially low node as above, the compulsory gate in the
opposite orientation can save at least $X$ from the allowance $w+G$.
\end{lemma}
\begin{proof}
Its lower exits are precisely the reversals of the upper inputs.
They have total amount at least $1-d>1/2$. This gate is high.
Select a half unit realizing $P_{\rm in}$ and multiply it by
$2/s$ to obtain $1/s$ before scaling. Reversal interchanges the
arms and keeps their total toll. The saving is $P_{\rm in}\ge X$.
All the quantities used to select the half unit are available
before rounding.
\end{proof}
\subsection{The coefficient of a saving}
Take the lower output portions of total $d$ proportionally from
all lower outputs of total $e$. Use the product of the two normalized
lower distributions for pairing, so that $u,t$ are independent.

Set $\Lambda=47/50$, $\theta=1$, $B=3.807$ and $\eta=3/40$.
Use $m_T=A(H_T)$ for the price covered at this node. Define
\[
  \Delta=2L-2D,\qquad
  m(H)=\min\{2L,\ \max\{\theta S_+(H)+\Delta,S_-(H)\}\},
  \qquad C(H)=L-m(H)/2.
\]
Here $m(H)$ measures the saving available on the optional
passages. It need not agree with the coverage $m_T$.
Set $r=\Lambda d/e$ and define
\[
 (\Phi,\Psi)=
 \begin{cases}
 (L-\Delta/2,\, S_+(H)/2) &\theta S_+(H)+\Delta\ge S_-(H),\\
 (L-S_-(H)/2,\,0) &\text{otherwise}.
 \end{cases}
\]
Use the fixed pairs in the first case and the moving walk in the
second case whenever the node is actually processed as low.
Then $\Phi,\Psi\ge0$ and $C(H)=\max\{0,\Phi-\theta\Psi\}$.
If there is no potentially low orientation or $d=0$, set
$X=C(H)=r=\Phi=\Psi=0$ and omit all terms involving $d,e$.

At the first potentially low node, for $se<1$, \eqref{eq:first} or \eqref{eq:second}
bounds the cost in this orientation by $w+G+2sd\Phi-2\Psi$.
For $se\ge1$ use the bound $w+G$. In every case
Lemma~\ref{lem:reverse} gives the deduction $X$ on the opposite side.
The mean charge over both orientations is thus at most
\begin{equation}\label{eq:uniform}
                w+G-X/2+\mathbf1_{se<1}(sd\Phi-\Psi).
\end{equation}
In particular the last summand is allowed to be negative.
We choose a walk before choosing the scale. Our goal at a first potentially low node is
\begin{equation}\label{eq:target}
                   w+G-X/2+rC(H)\le B A(H).
\end{equation}

\section{Using the overlap with two longer paths}\label{sec:local}

The right side of~\eqref{eq:target} pays for \emph{distinct} sets
met by the walk, whereas the left side charges each separate crossing.
Repeated visits may therefore be wasteful. To choose a walk, start
with the two lists through a vertex. If two typical paths overlap
too much, try replacing one by a long table path. If this also fails,
the long path must meet many of the same sets. The next argument
quantifies all four comparisons at once.

The list of candidates consists of all the table paths and, for each
vertex $v$, all concatenations of a prefix and a suffix from
Lemma~\ref{lists} at $v$ with their ports removed. Use that lemma
with $U=\widehat T$ and the priced sets in $\KK_T$.
Also, for each $v$, choose one table path starting at $v$ whose
endpoint distance equals $O(v)$ and one ending at $v$ whose
endpoint distance equals $I(v)$. Extend each prefix by appending
the first path and each suffix by prepending the second path.
Also concatenate the second path and the first path, in that order.
Include all these walks as candidates. In all list operations omit
the exterior ports. The list is closed under the change of orientation in the following
sense. Once a list has been constructed, the other run uses precisely
its reversals, with the two roles interchanged. All arguments below
apply to either choice of the initial orientation.

\begin{lemma}\label{lem:local}
At a first potentially low node at least one listed walk satisfies
\eqref{eq:target} with $B=3.807$.
\end{lemma}
\begin{proof}
If $L=0$, a one-vertex walk works. If $r=0$, use a table path
between two vertices at distance $L$. Its coverage is at least its
toll, which is at least $L$, and $G\le2L$. Otherwise divide all
prices by $L$. In what follows the diameter is one. Put
\[
 \lambda_*=\Lambda,\qquad K=B-1,\qquad
 h=2+\lambda_*-K,\qquad p=3B/4-1 .
\]
All terminating decimals in the proof are exact rationals.

We argue by contradiction. There are three steps.
First, a failed table path puts an upper bound on the endpoint
expression $U_{ij}$ defined below. Second, failure of the concatenated
walks gives inequalities at individual vertices. Third, the savings
give lower bounds on $U_{ij}$. A nonnegative weighted sum will show
that these three sets of inequalities are incompatible.

Assume that all candidates fail. Write $a_v=1-I(v)$ and
$b_v=1-O(v)$. These quantities are nonnegative. At any pair of
endpoints $i,j$ write
\[
 Z_{ij}=m(H)+X/\lambda_*,\qquad
 U_{ij}=a_i+b_j+\lambda_* Z_{ij}/2.
\]
In these formulas $H$ stands for any candidate with ends $i,j$.
Only the endpoints matter to these quantities. Since $r\le\lambda_*$
and $C(H)\ge0$, the non-walk part of the charge is at most
\[
  G-X/2+\lambda_* C(H)=2-a_i-b_j-X/2+\lambda_*(1-m(H)/2)
                         =2+\lambda_*-U_{ij}.
\]
Thus failure gives $BA-w<2+\lambda_*-U_{ij}$. On the
table path $A\ge w\ge \ell(i,j)$, so
\begin{equation}\label{eq:arc}
                  U_{ij}<h+K(1-\ell(i,j)).
\end{equation}
Define $h-\xi=\min_{i,j} U_{ij}$. A diameter pair proves
$0<\xi\le h$. Hence $BA-w<K+\xi$ on every candidate.

\paragraph{An inequality at a vertex.}
Choose a prefix $P$ and a suffix $Q$ through $v$ independently with
the weights of Lemma~\ref{lists}, always removing the ports.
For each local priced set $R$ missing $v$ let $x_R,y_R$ be the
expected tolls contributed by $R$ to $P,Q$, divided by $Y_R$.
For $R$ containing $v$ set $x_R=y_R=1/2$. This last convention is
an upper bound on the actual normalized tolls, since each path
visits $R$ in one interval ending or starting at $v$.
Put
\[
        U=\sum_R Y_R x_R,\qquad V'=\sum_R Y_R y_R.
\]
We have $x_R+y_R\le1$ by the list construction. Each list uses
one unit of the corresponding ports. Thus
\begin{equation}\label{pivlower}
 U\ge\mathbb E w(P)\ge 1-a_v-F_v,\qquad
 V'\ge\mathbb E w(Q)\ge 1-b_v-J_v,
 \qquad F_v=F(v),\quad J_v=J(v).
\end{equation}

Write $x=x_R$, $y=y_R$. If $v\notin R$ and $s,t$ are the respective
visit probabilities, then $x\le s,\ y\le t,\ s+t\le1$. Independence
gives
\[
 \Pr(R\text{ met by } P Q)=s+t-st
 \ge s+t-\frac{st}{s+t}
 \ge x+y-\frac{xy}{x+y}.
\]
The final expression is nondecreasing in each argument, with the
continuous extension at zero. For $v\in R$ the same lower bound
holds because coverage is certain. For any real number $z_R$,
\[
 x+y-\frac{xy}{x+y}
 =\frac34(x+y)+\frac{(x-y)^2}{4(x+y)}
 \ge \frac34(x+y)+\frac{2z_R(x-y)-z_R^2(x+y)}4 .
\]
This follows by completing a square. Uniform $z_R=z$ gives the
lower bound $f_z U+j_z V'$ on $\mathbb E[BA(PQ)-w(PQ)]$, where
\[
 f_z=p+\frac B4(2z-z^2),\qquad
 j_z=p+\frac B4(-2z-z^2).
\]

\paragraph{Additional information from the longer candidates.}
Let $H^+$ be the chosen table path starting at $v$ whose endpoints
have distance $O(v)=1-b_v$, and $H^-$ the corresponding path ending
at $v$ with endpoint distance $I(v)=1-a_v$.
A sum over $R\sim H$ means that the priced set $R$ meets $H$.
Outside $H^+$ the normalized toll $x_R$ is bounded by the
probability of a visit, since every set containing $v$ meets $H^+$.
Consequently
\[
 \mathbb E A(PH^+)\ge A(H^+)+U-\sum_{R\sim H^+}Y_R x_R.
\]
Recall $K=B-1$. The candidate $PH^+$ satisfies
$BA(PH^+)-w(PH^+)<K+\xi$ under the failure assumption.
Using $\mathbb E w(P)\le U$ and $w(H^+)\le A(H^+)$ gives
\begin{align}
 B\sum_{R\sim H^+}Y_R x_R
    &\ge K\big(U+A(H^+)-1\big)-\xi,\label{plusoverlap}\\
 B\sum_{R\sim H^-}Y_R y_R
    &\ge K\big(V'+A(H^-)-1\big)-\xi.\label{minusoverlap}
\end{align}
The second estimate uses $H^-Q$ in the same way. Now apply the
failure assumption also to $H^-H^+$. Its toll is at most
$A(H^-)+A(H^+)$ and its coverage equals this sum less the common
coverage, so
\begin{equation}\label{both}
 B\sum_{R\sim H^+,\,R\sim H^-}Y_R
 \ \ge\ K\big(A(H^-)+A(H^+)-1\big)-\xi
 \ \ge\ K(1-a_v-b_v)-\xi .
\end{equation}

Write $i_\pm=\mathbf1_{R\sim H^\pm}$. For $\gamma,\sigma\ge0$ use
the square inequality with $z_R=z+\gamma i_+-\sigma i_-$.
Put
\[
 L_+=K-\tfrac B2(1+z+\gamma/2),\qquad
 L_-=K-\tfrac B2(1-z+\sigma/2).
\]
We use only parameters with $f_z,j_z,L_+,L_-\ge0$ and $|z|\le1$.
Relative to uniform $z$, the increment for set $R$, before
multiplication by $Y_R$, is
\begin{align*}
 &B(\gamma i_+ x_R+\sigma i_- y_R)\\
 &\quad-\tfrac B2 (x_R+y_R)
     \left[(1+z)\gamma i_++(1-z)\sigma i_-
             +(\gamma i_+-\sigma i_-)^2/2\right].
\end{align*}
The bracket is nonnegative, so replacing $x_R+y_R$ by one
gives a lower bound. Now expand the square. After summing with
the prices, the part involving only the positive shift is at least
\[
 B\gamma\sum_{R\sim H^+} Y_R
     \left[x_R-\tfrac{1+z+\gamma/2}{2}\right]
 \ \ge\
 \gamma\big[K(U-1)+L_+(1-b_v)-\xi\big],
\]
by~\eqref{plusoverlap} and $A(H^+)\ge1-b_v$.
The negative shift similarly adds at least
$\sigma[K(V'-1)+L_-(1-a_v)-\xi]$. The remaining term
$B\gamma\sigma i_+i_-/2$ contributes at least
$\gamma\sigma[K(1-a_v-b_v)-\xi]/2$ by~\eqref{both}.

Write $\bar P_v=1-a_v-F_v$ and $\bar Q_v=1-b_v-J_v$.
Applying~\eqref{pivlower} to these estimates and using failure of
all $PQ$ gives the following affine inequality.
\begin{align}
 &f_z \bar P_v+j_z \bar Q_v-K-\xi
    +\gamma\big[K(\bar P_v-1)+L_+(1-b_v)-\xi\big]\notag\\
 &\quad+\sigma\big[K(\bar Q_v-1)+L_-(1-a_v)-\xi\big]
       +\frac{\gamma\sigma}{2}\big[K(1-a_v-b_v)-\xi\big]
       \le0 .\tag{$P(v,z,\gamma,\sigma)$}\label{piv}
\end{align}

\paragraph{A bound at an ordered pair.}
Write $\eta=0.075$, $\delta=\min\{\eta,\Delta\}$ and
\[
  f_i^-=\mathbb E_u[I(i)-\ell(u,i)],\qquad
  g_j^-=\mathbb E_t[O(j)-\ell(j,t)].
\]
Abbreviate these by $f,g$ and write $F=F_i$, $J=J_j$, $m=m(H)$.
Then $f+g=S_-(H)\le m$ because $f,g\le1$, and $m\ge\delta$.
For $m<2$ we have $P_{\rm in},P_{\rm out}\le(m-\delta)/\theta\le m-\delta$.
Here $P_{\rm in}$ denotes the half-unit input saving, with subscript
indicating the side. If the inner maximum in the definition of $X$ is
the selected branch, then
\begin{equation}\label{eq:sym}
                   2F,2J\le X+m-\delta.
\end{equation}
Indeed $2F-X\le P_{\rm in}$ and $2J-X\le P_{\rm out}$ in this case.
Otherwise $X=P_{\rm in}$, in which case
\begin{equation}\label{eq:asym}
       F\le X+f/2,\qquad J\le q+(1-q)g/2,\qquad
       q=\min\{1,(m-\delta)/\theta\}.
\end{equation}
In fact, at least half the unit used for $F$ is upper. Its upper
average saving cannot exceed the best upper half, which allows both
arms. The lower contribution is at most $df\le f/2$. For $J$, let
$l$ be the lower mass in a maximizing unit. The upper contribution
is at most $(1-l)q$ by the same reasoning, using the bound one on
each separate saving. The lower contribution is at most
$\min(l,eg)\le ql+(1-q)eg$. Now use $e\le1/2$.

Let $0<x,y\le1/2$ with $x+y+\lambda_*\eta/2\le\lambda_*$. Define
\begin{align*}
 C^*_{xy}(s)=\min\Big\{&
 \lambda_*s/2,\quad
 (\lambda_*-x)s/2+\min\{0,(\lambda_*-x)\theta/2-y\},\\[-2pt]
 &(\lambda_*-y)s/2-\frac{(2y+(y-\lambda_*)\theta-ys)_+^2}{8y\theta}\Big\},
 \qquad t_+=\max\{0,t\},\\
 C_{xy}(s)&=(1-s/\eta)C^*_{xy}(0)+(s/\eta)C^*_{xy}(\eta).
\end{align*}
These functions are used only for the endpoint estimate and are
distinct from the earlier $C(H)$. We claim
\begin{equation}\label{eq:pairnew}
       U_{ij}\ge a_i+b_j+xF_i+yJ_j+C_{xy}(\delta).
\end{equation}
To see this, bound $Q=(\lambda_*m+X)/2-xF-yJ$ from below.
For $m=2$, $Q\ge\lambda_*-x-y\ge\lambda_*\delta/2$. Under
\eqref{eq:sym} the same conclusion follows from
\[
  2Q\ge (1-x-y)X+(\lambda_*-x-y)(m-\delta)+\lambda_*\delta.
\]
Under \eqref{eq:asym}, $x\le1/2$, $f+g\le m$ and $m\ge\theta q+\delta$ give
\[
 Q\ge (\lambda_*-\max\{x,y(1-q)\})(\theta q+\delta)/2-yq .
\]
For the branch $x$ minimize the affine expression over $0\le q\le1$.
For $y(1-q)$ minimize the quadratic
\[
  (\lambda_*-y)\delta/2+
  ((\lambda_*-y)\theta-2y+y\delta)q/2+y\theta q^2/2
\]
over $q\ge0$. These two minima are exactly the last two entries in
$C^*_{xy}(\delta)$. The minimum of concave functions is concave, and
the square of the positive part is convex. Thus the chord $C_{xy}$
lies below $C^*_{xy}$ on $[0,\eta]$, proving~\eqref{eq:pairnew}.

\paragraph{Minima at the two ends.}
Let $(x_0,y_0)$ denote any pair minimizing $U_{ij}$. For a positive
integer $k$ used below write $x_k$ for a vertex minimizing
$a_v+(k/1000)F_v$ and $y_k$ for a vertex minimizing
$b_v+(k/1000)J_v$. Thus the subscript $0$ has a separate meaning.
For positive coefficients $x,y$ in the certificate put
\[
 M_x=a_{x_{1000x}}+xF_{x_{1000x}},\qquad
 N_y=b_{y_{1000y}}+yJ_{y_{1000y}}.
\]
In particular, at every vertex $v$,
\begin{equation}
 M_x-a_v-xF_v\le0 .\tag{$M(v,x)$}\label{minrow}
\end{equation}
Use~\eqref{eq:pairnew} at the minimizing pair to obtain
\begin{equation}
 a_{x_0}+xF_{x_0}+b_{y_0}+yJ_{y_0}+C_{xy}(\delta)
                  +\xi-h\le0 .\tag{$S(x,y)$}\label{minimum}
\end{equation}
For an arbitrary $v$ apply~\eqref{eq:arc} and~\eqref{eq:pairnew}
to a farthest path into $v$ and a farthest path out of $v$,
respectively. This gives
\begin{align}
 M_x+b_v+yJ_v+C_{xy}(\delta)-h-Ka_v&\le0,
                                  \tag{$I(v,x,y)$}\label{inrow}\\
 N_y+a_v+xF_v+C_{xy}(\delta)-h-Kb_v&\le0.
                                  \tag{$O(v,x,y)$}\label{outrow}
\end{align}

\paragraph{The two lower endpoints.}
When $\Delta<\eta$ we use two additional inequalities.
For independent lower endpoints $u,t$ let
\[
 D_1=1-\mathbb E\ell(u,t),\qquad D_2=1-\mathbb E\ell(t,u).
\]
Both are nonnegative and $\delta=\Delta=D_1+D_2$.
The order of the endpoints is important. The forward distance is
from the head of a lower input to the tail of a lower output.
The reverse distance goes back from that tail to the input head. In rows involving
$u,t$ we use $a_u,b_u,F_u,J_u$ and their counterparts at $t$
for their expectations. Rows $P,I,O$ applied to these endpoints
are averaged with the corresponding distributions.
The forward pair in~\eqref{eq:arc} and~\eqref{eq:pairnew} gives
\begin{equation}
 a_u+b_t+x F_u+yJ_t+C_{xy}(\delta)-h-KD_1\le0 .
                                  \tag{$A(x,y)$}\label{forwardrow}
\end{equation}
For the reverse pair use~\eqref{eq:sym} or~\eqref{eq:asym} to see,
before averaging, that
\[
 F(t)+J(u)\le Z_{tu}-\delta+(f_t^-+g_u^-)/2+
                         \delta\mathbf1_{m=2}.
\]
For $m<2$, adding the symmetric bounds gives $F+J\le X+m-\delta$.
Adding the asymmetric bounds gives $F+J\le X+q+(f+g)/2$,
where $q\le m-\delta$. Both imply the display since
$Z_{tu}=m+X/\lambda_*\ge m+X$. For $m=2$ use $F(t),J(u)\le1$.
For the first arm at the random endpoint $t$, the head
in the inner average is a fresh independent copy $u'$ of $u$.
Consequently
\[
 \mathbb E_t f_t^-=1-a_t-\mathbb E_{u',t}\ell(u',t)=D_1-a_t.
\]
The second arm uses a fresh tail $t'$ and gives
$\mathbb E_u g_u^-=1-b_u-\mathbb E_{u,t'}\ell(u,t')=D_1-b_u$.
Thus both savings involve $D_1$, even though we are bounding the
reverse pair.
Since $\mathbf1_{m=2}\le Z_{tu}/2$, it follows that
\[
 F_t+J_u+D_2+(a_t+b_u)/2\le (1+\eta/2)\mathbb E Z_{tu}.
\]
Applying~\eqref{eq:arc} to the reverse pair gives
\begin{equation}
 a_t+b_u+\frac{\lambda_*}{2+\eta}
    \left(F_t+J_u+D_2+\frac{a_t+b_u}{2}\right)-h-KD_2\le0 .
                                         \tag{R}\label{revrow}
\end{equation}

\paragraph{Rational certificates.}

Appendix~\ref{app:extra} gives two nonnegative linear
combinations of the preceding inequalities.
In the first column substitute $\delta=D_1+D_2$. In the second use
$\delta=\eta$. In each case let $W$ denote the weighted sum of the
left sides, so $W\le0$. This is an affine function of $\xi$ and
the variables $a_v,b_v,F_v,J_v$ for the named vertices, together
with $D_1,D_2$ in the first case. Treat different names as different
formal variables even if two minimizing vertices happen to coincide.
Every variable is between zero and one. For each variable $i$ put
$c_i=W(\mathbf e_i)-W(\mathbf 0)$ using its unit coordinate vector.

The minimum of an affine form on the unit cube is
\[
  W_{\min}=W(\mathbf 0)+\sum_i\min\{0,c_i\}.
\]
Indeed each negative coefficient takes its minimum contribution
at coordinate one, and every other coefficient at zero.
Substitution of the displayed weights gives
$\lfloor W_{\min}\rfloor=7215$ in the first case and $17775$
in the second. Both contradict $W\le0$. Thus at least one of the
listed walks succeeds.
\end{proof}

\subsection{From one node to the internal bound}
Use the law of $\sigma$ in Section~\ref{sec:lawpath}. Write
$\mathcal F$ for the first potentially low nodes with positive
diameter and $d>0$, and $\mathcal D$ for all strict descendants
of first potentially low nodes in their respective deletion forests.
Let $\mathcal O$ consist of all remaining nodes. At $T\in\mathcal F$
choose a successful walk in Lemma~\ref{lem:local}. Restore the
diameter factor after normalization. Elsewhere use the ordinary
diameter path. For a fixed scale the internal charge averaged over
orientations is bounded by
\begin{equation}\label{eq:average}
\begin{aligned}
 U(\sigma)={}&3\sum_{T\in\mathcal O}m_T
   +(3+\mathbf1_{\sigma>2})\sum_{T\in\mathcal D}m_T\\
 &+\sum_{T\in\mathcal F}
 \left[w+G-X/2+\mathbf1_{\sigma e<1}(\sigma d\Phi-\Psi)\right]_T .
\end{aligned}
\end{equation}
The bracket means evaluation with the parameters of node $T$.
The first two terms follow from the reasoning in~\eqref{ordinary},
since the direction opposite to the first low direction stays high.
The third follows from~\eqref{eq:uniform}. Write
$\rho_e=e\,\mathbb E[\sigma\mathbf1_{\sigma e<1}]$.
Then $\rho_e\le\Lambda$ by the scale law and
$\rho_e\le\Pr(\sigma e<1)$ pointwise before averaging.
Since $\Psi\ge0$ and $0<d/e\le1$,
\[
 \mathbb E[\mathbf1_{\sigma e<1}(\sigma d\Phi-\Psi)]
 \le (d/e)\rho_e(\Phi-\Psi)
 \le (d/e)\Lambda\max\{0,\Phi-\Psi\}=rC(H).
\]
Thus~\eqref{eq:target} bounds the mean for $T\in\mathcal F$
by $Bm_T$. A descendant costs at most $(4-\Lambda)m_T=3.06m_T$
in expectation. Summing and using~\eqref{mass} proves
$\mathbb E U(\sigma)\le B\sum_i(M_i-A_i)$.
Between thresholds $U$ is affine with nonnegative slope. At a
threshold strictly above two its value agrees with the formula
immediately to the right. At two we evaluate the atom itself,
whose descendant term is no larger than the right limit. These
facts justify the finite scale search in the path algorithm.
\section{Weights for the path scale distribution}\label{app:extra}

Use the definitions of Section~\ref{sec:local} with
$(\Lambda,\theta,B,\eta)=(0.94,1,3.807,0.075)$.
An empty entry denotes zero. Numerical arguments and subscripts
are in thousandths. For example $I(y_{220},220,220)$ uses
the vertex $y_{220}$ minimizing $b_v+0.220J_v$ and two
parameters equal to $0.220$.
The two weighted sums have the following
integer parts, computed before normalizing the multipliers.
\[
 \begin{array}{c|rr}
 &\lfloor W(\mathbf0)\rfloor&\lfloor W_{\min}\rfloor\\\hline
 \Delta<\eta &7226 & 7215\\
 \Delta\ge\eta &17778 & 17775
 \end{array}
\]
The affine calculation uses $\delta=D_1+D_2$ in the first
column and $\delta=\eta$ in the second. Both lower bounds are
positive. Hence the failure inequalities cannot hold simultaneously.
The checker supplied with the paper recomputes all coefficients
and the sign restrictions using rational arithmetic.
\begin{center}\footnotesize
\begin{tabular}{@{}lrr@{}}
\toprule
Inequality & $\Delta<\eta$ & $\Delta\ge\eta$\\
\midrule
$S(220,220)$ & 2749021 & 4552750\\
$S(300,300)$ & 14790 & \\
$R$ & 1014491 & \\
$A(290,330)$ & 326772 & \\
$A(500,220)$ & 523994 & \\
$P(x_{0},200,200,0)$ & 197942 & 303961\\
$I(x_{0},270,330)$ & 861634 & \\
$O(x_{0},220,220)$ & 200974 & \\
$P(y_{0},-50,0,300)$ & 218348 & 376648\\
$O(y_{0},500,220)$ & 767577 & 1324066\\
$P(x_{200},200,200,0)$ & 36642 & 34972\\
$I(x_{200},200,330)$ & 159503 & \\
$O(x_{200},220,220)$ & 37204 & 35508\\
$P(x_{220},200,200,0)$ & 528 & 28535\\
$I(x_{220},220,330)$ & 2298 & \\
$P(x_{270},200,200,0)$ & 100256 & \\
$I(x_{270},270,330)$ & 436410 & \\
$P(y_{220},-50,0,300)$ & 167790 & 170881\\
$I(y_{220},200,300)$ & 11365 & 11575\\
$O(y_{220},500,220)$ & 589847 & 600714\\
$P(y_{300},-100,0,300)$ & 10309 & \\
$I(y_{300},220,220)$ & 5609 & \\
$O(y_{300},500,220)$ & 34132 & \\
$P(u,50,300,400)$ & 182872 & \\
$I(u,270,330)$ & 203591 & \\
$O(u,500,220)$ & 306957 & \\
$P(t,100,300,0)$ & 202711 & \\
$I(t,200,330)$ & 340760 & \\
$O(t,300,300)$ & 119872 & \\
$O(t,500,220)$ & 175802 & \\
$I(x_{0},240,330)$ &  & 1323134\\
$I(y_{0},200,300)$ &  & 25513\\
$I(y_{0},220,220)$ &  & 189293\\
$I(x_{200},220,330)$ &  & 152233\\
$I(x_{220},240,330)$ &  & 124214\\
$P(x_{240},200,200,0)$ &  & 103658\\
$I(x_{240},200,330)$ &  & 451219\\
$O(x_{240},220,220)$ &  & 105246\\
$I(y_{220},220,220)$ &  & 85880\\
\bottomrule
\end{tabular}
\end{center}

\section{Reproducing the numerical proof}\label{reproduce}
Computer search was used to select the scale distribution, the
band endpoints and the multipliers. These choices provide sufficient
inequalities. No assumption about the optimality of the search, or
the accuracy of a floating-point solver, enters the proof. Only the
scale parameters are needed to run the tour algorithm. The
multipliers certify its analysis.

The folder \texttt{tour} accompanies this article. Its
\texttt{data.json} contains, in order, $B$, the scale rows, the
case multipliers in scale-major order, and the pivot combinations.
The checksums in the archive identify the inputs and programs.
Run the following commands next to the \LaTeX{} source with Python
3.10 or later, with assertions enabled.
\begin{verbatim}
python3 tour/check.py
python3 tour/path.py ATSP-Checked-3012.tex
\end{verbatim}
The second command reads the path table in Appendix~\ref{app:extra}.
It checks the two pivot sums and the final rational comparisons
for the path relaxation. For a second implementation of the tour
calculation use a C++17 compiler and GMP.
\begin{verbatim}
g++ -std=c++17 -O2 tour/audit.cpp -lgmpxx -lgmp -o audit
python3 tour/stream.py | ./audit
\end{verbatim}
The helper \texttt{stream.py} converts JSON decimals to rational
tokens and checks for duplicate keys. It supplies no inequalities.
The Python verifier interpolates the quadratic on each interval.
The C++ verifier instead expands the polynomial coefficients and
tests the vertex of each convex quadratic directly. It reconstructs
the pair rows from the table entries and evaluates them by exact
rational arithmetic. Set the environment variable
\texttt{ATSP\_EXACT=1} for both tour checks to write every rational
minimum to standard error in the same order.

Both implementations check the finite implications in
Proposition~\ref{scope}. They do not prove the graph invariants,
the feasibility of the passages or the derivation of the input
rows. Those parts of the proof are in Sections~\ref{sec:gates}--%
\ref{sec:cost} and Appendices~\ref{sec:pivot}--\ref{dictionary}.

\section*{Use of computational tools}
OpenAI's ChatGPT assisted in developing the arguments, drafting the
text and preparing computational checks.
\raggedright

\begin{thebibliography}{99}

\bibitem{AGM} A. Asadpour, M. X. Goemans, A. M\k{a}dry, S. Oveis Gharan and A. Saberi.
An $O(\log n/\log\log n)$-approximation algorithm for the asymmetric
traveling salesman problem. \emph{Operations Research} 65(4),
1043--1061, 2017.

\bibitem{CGK} M. Charikar, M. X. Goemans and H. Karloff.
On the integrality ratio for the asymmetric traveling salesman problem.
\emph{Mathematics of Operations Research} 31(2), 245--252, 2006.
\href{https://doi.org/10.1287/moor.1060.0191}{doi:10.1287/moor.1060.0191}.

\bibitem{FGM} A. M. Frieze, G. Galbiati and F. Maffioli.
On the worst-case performance of some algorithms for the asymmetric
traveling salesman problem. \emph{Networks} 12, 23--39, 1982.
\href{https://doi.org/10.1002/net.3230120103}{doi:10.1002/net.3230120103}.

\bibitem{FS} U. Feige and M. Singh. Improved approximation ratios for traveling
salesperson tours and paths in directed graphs.
\emph{APPROX/RANDOM}, LNCS 4627, 104--118, 2007.
\href{https://www.microsoft.com/en-us/research/wp-content/uploads/2007/08/atsp.pdf}{Authors' version}.

\bibitem{HY} M. Hajiaghayi and C. Yun.
A common improved bound for asymmetric TSP and path TSP.
Preprint, 2026. \href{https://arxiv.org/abs/2611.18498}{arXiv:2611.18498}.

\bibitem{KTV} A. K\"ohne, V. Traub and J. Vygen.
The asymmetric traveling salesman path LP has constant integrality
ratio. \emph{Mathematical Programming} 183, 379--395, 2020.
\href{https://arxiv.org/abs/1808.06542}{arXiv:1808.06542}.

\bibitem{Li} H. Li. Reducing asymmetric path TSP to asymmetric TSP.
Preprint, 2026. \href{https://arxiv.org/abs/2611.21453}{arXiv:2611.21453}.

\bibitem{STV} O. Svensson, J. Tarnawski and L. A. V\'egh.
A constant-factor approximation algorithm for the asymmetric traveling salesman problem.
\emph{Journal of the ACM} 67(6), Article 37, 2020.
\href{https://doi.org/10.1145/3424306}{doi:10.1145/3424306}.

\bibitem{Sve} O. Svensson. Approximating ATSP by relaxing connectivity.
\emph{FOCS}, 1--19, 2015.
\href{https://arxiv.org/abs/1502.02051}{arXiv:1502.02051}.

\bibitem{TV} V. Traub and J. Vygen.
An improved approximation algorithm for the asymmetric traveling salesman problem.
\emph{SIAM Journal on Computing} 51(1), 139--173, 2022.
\href{https://doi.org/10.1137/20M1339313}{doi:10.1137/20M1339313}.

\bibitem{TVZ} V. Traub, J. Vygen and R. Zenklusen.
Reducing Path TSP to TSP. \emph{STOC}, 2020.
\href{https://doi.org/10.1145/3357713.3384256}{doi:10.1145/3357713.3384256}.

\bibitem{TVbook} V. Traub and J. Vygen.
\emph{Approximation Algorithms for Traveling Salesman Problems}.
Cambridge University Press, Cambridge, 2025.
\href{https://doi.org/10.1017/9781009445436}{doi:10.1017/9781009445436}.

\bibitem{Vy} J. Vygen.
Better approximation guarantee for Asymmetric TSP.
Preprint, 2026. \href{https://arxiv.org/abs/2603.14334}{arXiv:2603.14334}.
\end{thebibliography}
\end{document}